\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,booktabs,microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage[margin=31mm,top=29mm,bottom=30mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,70,102}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Depth, Weight, and Algebraic Independence of Multiple Polylogarithm Values},
 pdfsubject={Conditional results from a period orbit bound and an etale realization lemma},
 pdfauthor={Hao Liang}]{hyperref}
\usepackage{bookmark}
\makeatletter
\newcommand{\resultbookmark}[1]{\bookmark[level=3,dest=\@currentHref]{#1}}
\makeatother
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\CC}{\mathcal C}
\newcommand{\uu}{\mathfrak u}
\newcommand{\mot}{\mathrm{mot}}
\newcommand{\ab}{\mathrm{ab}}

\newcommand{\B}{\mathrm B}
\newcommand{\bs}{\mathbf s}
\newcommand{\ba}{\mathbf a}
\newcommand{\bz}{\mathbf z}
\newcommand{\tang}{\overrightarrow{1}_0}
\newcommand{\rep}[2]{\{#1\}^{#2}}
\newcommand{\dd}{\mathrm d}
\newcommand{\abq}{\overline{\Q}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Cor}{Cor}
\DeclareMathOperator{\QLi}{QLi}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\trdeg}{trdeg}
\newtheorem{mainthm}{Theorem}
\renewcommand{\themainthm}{\Alph{mainthm}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\proofpage}[1]{\unskip\hspace{.6em}\textup{\small
  \hyperref[proof#1]{\mbox{Proof on p.~\pageref*{proof#1}.}}}}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{notation}[theorem]{Notation}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\title[Depth and Weight of Multiple Polylogarithm Values]{Depth, Weight, and Algebraic Independence\\
of Multiple Polylogarithm Values}
\author{Hao Liang}
\renewcommand{\date}[1]{\dedicatory{\normalfont #1}}
\date{13 December 2026}
\subjclass[2020]{Primary 11J85, Secondary 11M32, 14C15}
\keywords{Multiple polylogarithms, multiple zeta values, depth filtration, mixed Tate motives, Ihara bracket}
\begin{document}
\begin{abstract}
We prove that, under a period orbit bound (M) and an \'etale
realization lemma (Z), the algebra of multiple polylogarithm values
at algebraic arguments is freely generated over
$L=\abq(\pi,\log\alpha\mid\alpha\in\abq^\times)$ by a family of
absolutely convergent series values. For positive integer indices
$(s_1,\ldots,s_d)$ the depth is $d$ and the weight is
$n=s_1+\cdots+s_d$. Let $\mathcal A_{r,m}$ be the $L$-algebra
generated by values with $d\le r$ and $n\le m$, including all
branches and tangential regularizations. There are sets
$\mathcal P_{d,n}$ of generators of depth $d$ and weight $n$
that satisfy the following identities simultaneously for all
$r,m\ge0$, allowing either bound to be infinite.
\[
 \mathcal A_{r,m}=L[\mathcal P_{d,n}\mid d\le r,\ n\le m],
 \qquad
 |\mathcal P_{d,n}|=
 \begin{cases}
 0&n<2d,\\
 \aleph_0&n\ge2d .
 \end{cases}
\]

Write $F_r$ and $W_m$ for the fields of fractions of
$\mathcal A_{r,\infty}$ and $\mathcal A_{\infty,m}$, respectively.
We prove unconditionally that $W_{2d-1}\subseteq F_{d-1}$ for
$d\ge1$ and that all ordinary multiple zeta values of weight
below $3d+2$ lie in $F_{d-1}$ for $d\ge2$.

The remaining assertions assume (M) and (Z). For $d\ge2$ the
ordinary multiple zeta values of weight $3d+2$ have transcendence
degree one over $F_{d-1}$. Write $\rep{a}{k}$ for $k$ copies of $a$.
A transcendence basis is $\{\zeta(2d+2,2,\rep{1}{d-2})\}$.
For every $n\ge3$ and $r,j\ge0$, adjoining all weight-$n$
ordinary multiple zeta values to $F_rW_j$ gives a purely
transcendental extension whose transcendence degree we compute.

For each $d\ge1$ there is a dense set $\mathcal D_d$ of rational
points in $(0,1)^d$ with the following property.
For every $n\ge2d$ the multiple polylogarithm values at all
points of $\mathcal D_d$ for all positive compositions of $n$ into
$d$ parts are jointly algebraically independent over $F_{d-1}W_{n-1}$.
In particular, $\trdeg_{F_{d-1}}(F_{d-1}W_{2d})=\aleph_0$.

As a corollary, we can choose the sets $\mathcal D_d$ so that
the following family is jointly algebraically independent over $\abq$.
Take one logarithm of each member $\alpha$ of any family of nonzero
algebraic numbers multiplicatively independent modulo roots of unity,
for instance all primes. Allow every primitive Dirichlet character
$\chi$ of any conductor and every $n\ge2$ with $\chi(-1)=(-1)^{n-1}$.
For each $\bz=(z_1,\ldots,z_d)\in\mathcal D_d$ take all positive indices
$\bs=(s_1,\ldots,s_d)$ with $s_1+\cdots+s_d\ge2d$.
\[
\begin{gathered}
 \pi,\qquad \log\alpha,\qquad L(n,\chi),\qquad
 \Li_{s_1,\ldots,s_d}(z_1,\ldots,z_d),\\
 \zeta(2d+2j,2,\rep{1}{d-2})\quad(d\ge2,\ j\ge1),\qquad
 \beta(q,\rep{2}{d-1})\quad(d\ge2,\ q\ge3,\ q+d\text{ odd}).
\end{gathered}
\]
Conductors one and four give $\zeta(2j+1)$ and $\beta(2j)$ for
$j\ge1$. In decreasing summation order $m_1>\cdots>m_d\ge1$,
$\beta(\bs)$ weights each multiple zeta summand by $\sin(\pi m_1/2)$.
For every $N\ge2$, the series values of weight at least $N$ in
this display are jointly algebraically independent over $W_{N-1}$,
where $L(n,\chi)$ has weight $n$.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Fix $d\ge1$. Let $F_{d-1}$ be the field generated over $L$ by
all multiple polylogarithm values of depth less than $d$ at
algebraic arguments. We seek the least weight of a value transcendental
over $F_{d-1}$. We then restrict the search to ordinary multiple
zeta values, keeping the same base field.

Under OpenAI's period orbit bound \textup{(M)} and \'etale
realization lemma \textup{(Z)} (Section~\ref{inputs}),
Theorems~\ref{sharp} and~\ref{ordsharp} give the two thresholds.

At the first weight we adjoin all values in the indicated family
to $F_{d-1}$. The last column gives the transcendence degree of
the resulting extension.
\nopagebreak
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Family & First weight & Transcendence degree \\
\midrule
Multiple polylogarithms at algebraic arguments ($d\ge1$) & $2d$ & $\aleph_0$ \\
Ordinary multiple zeta values ($d\ge2$) & $3d+2$ & $1$ \\
\bottomrule
\end{tabular}
\end{center}
\noindent
Below each threshold every value in the corresponding family
belongs to $F_{d-1}$ unconditionally. In the first row, rational
arguments alone already attain the stated transcendence degree
under \textup{(M)} and \textup{(Z)}.

\subsection{Series, paths and the depth and weight fields}
For indices $\bs=(s_1,\ldots,s_d)\in\Z_{>0}^d$ of depth $d$
and weight $|\bs|=\sum_j s_j$, the multiple polylogarithm at
$\bz=(z_1,\ldots,z_d)\in\C^d$ is given on its domain of convergence by
\begin{equation}\label{series}
 \Li_{\bs}(\bz)=
 \sum_{m_1>\cdots>m_d\ge1}
 \frac{z_1^{m_1}\cdots z_d^{m_d}}{m_1^{s_1}\cdots m_d^{s_d}}.
\end{equation}
We take the limit of finite sums with $m_1\le M$ as $M\to\infty$.
At $\bz=(1,\ldots,1)$ and $s_1\ge2$
this is the ordinary multiple zeta value $\zeta(\bs)$, with
$\rep{a}{j}$ denoting $j$ consecutive copies of $a$ in an index.
The first index may equal one in a convergent series at other
arguments. In increasing order one reverses the summation tuple,
the indices and the arguments, keeping the cutoff on the largest
summation variable.

Put $k=\abq\subset\C$ and $L=k(\pi,\log\alpha\mid\alpha\in k^\times)$
with all choices of logarithm.
Products of fields denote composita in $\C$. Algebraic independence
of a family means independence of every finite subfamily with distinct indices.

Paths allow us to treat all branches and tangential regularizations
together. Lemma~\ref{words} recovers the series \eqref{series}.

\begin{definition}[Path coefficients]\label{paths}
For finite $S\subset k^\times$ put $Y_S=\Gm\setminus S$, where $\Gm$
is the affine line with zero removed. Use letters
\[
 X\longleftrightarrow\frac{\dd t}{t},\qquad
 Y_a\longleftrightarrow\frac{\dd t}{t-a}\quad(a\in S).
\]
A word coefficient is the iterated integral of its forms along a
path, with the outermost letter first. Paths start at the unit
tangent $\tang$ at zero and end at an ordinary algebraic point of
$Y_S$ or a nonzero algebraic tangent at a finite puncture.
All homotopy classes are allowed, with the value at a tangent of
scalar $v$ at $a$ given by the constant term in $\log((t-a)/v)$.
The weight and depth of a word are its length and its number of
$Y_a$-letters, respectively. The \emph{path series} is the
formal sum of the words multiplied by these coefficients, with
constant term one. Products of words are concatenations.
For integers $r,j\ge0$ set
\[
 \begin{aligned}
 F_r&=L\bigl(\text{all path coefficients of depth at most }r\bigr),\\
 W_j&=L\bigl(\text{all path coefficients of weight at most }j\bigr).
 \end{aligned}
\]
\end{definition}

Length-one integrals are logarithms and pure $X$ words give their
divided powers. Thus $F_0=W_0=W_1=L$.

\begin{lemma}[From words to series]\label{words}
Let $b,a_1,\ldots,a_d\in k^\times$ with $|b/a_j|\le1$.
On the radial path to $b$ with the set of $a_j$ as nonzero
punctures, the coefficient of
\begin{equation}\label{code}
 X^{s_1-1}Y_{a_1}\cdots X^{s_d-1}Y_{a_d}
\end{equation}
is $(-1)^d\Li_{\bs}(b/a_1,a_1/a_2,\ldots,a_{d-1}/a_d)$ whenever
the series converges. The list of letters may have repetitions.
\end{lemma}
The proof in Section~\ref{reduction} covers boundary convergence and tangential endpoints.

For $\bz\in k^d$ with $|z_1\cdots z_j|\le1$ for every $j$, every
convergent series \eqref{series} belongs to $F_d\cap W_{|\bs|}$. For
nonzero arguments the choice $b=1$, $a_j=(z_1\cdots z_j)^{-1}$ gives the
claim by Lemma~\ref{words}.
A zero argument gives the zero series. Away from the singularities
analytic continuation corresponds to transport of the path.

Conversely, Proposition~\ref{absolute} expresses every path
coefficient as a polynomial over $L$ in absolutely convergent
series, with neither bound increased.

\subsection{Independence at one depth and across depths}
To isolate the contribution of depth $d$ and weight $n$, we
adjoin all smaller weights to $F_{d-1}$. The resulting base field
is $F_{d-1}W_{n-1}$.

\begin{mainthm}[Weight threshold]\label{sharp}
\resultbookmark{Theorem \themainthm. Weight threshold}
For every $d\ge1$ the inclusion $W_{2d-1}\subseteq F_{d-1}$
holds unconditionally.
Assume \textup{(M)} and \textup{(Z)}. There are countable dense sets
$\mathcal D_d\subset\Q^d\cap(0,1)^d$ such that, for every $n\ge2d$,
the entire family
\begin{equation}\label{allcomps}
 \Li_{\bs}(\bz),\qquad \bz\in\mathcal D_d,\quad
          \bs\in\Z_{>0}^d,\quad |\bs|=n,
\end{equation}
is algebraically independent over $F_{d-1}W_{n-1}$.
For $d\ge2$ independence persists after adjoining to the base
all coefficients on curves $Y_S$ with $|S|\le1$, in all weights
and depths.

For $d,n\ge1$ let $E_{d,n}$
be obtained from $F_{d-1}W_{n-1}$ by adjoining all path coefficients
of depth $d$ and weight $n$. Then
\[
 \trdeg_{F_{d-1}W_{n-1}} E_{d,n}=
 \begin{cases}
 0 & n<2d,\\
 \aleph_0 & n\ge2d .
 \end{cases}
\]
\proofpage{sharp}
\end{mainthm}

Theorem~\ref{together} gives one choice of the sets $\mathcal D_d$
that works across depths and weights. The same independence
statement includes ordinary multiple zeta values, two families
at roots of unity and a second family at rational arguments.

\begin{mainthm}[Simultaneous families]\label{together}
\resultbookmark{Theorem \themainthm. Simultaneous families}
Assume \textup{(M)} and \textup{(Z)}. The sets $\mathcal D_d$ in
Theorem~\ref{sharp} can be chosen so that for every $r\ge0$ and $N\ge2$
all entries of depth $d>r$ and weight $n\ge N$ in the following
four families are jointly algebraically independent over $F_rW_{N-1}$.
\begin{enumerate}
\item Take $\zeta(m)$ for odd $m\ge3$ in depth one and, for $d\ge2$,
\begin{equation}\label{ordinary}
 Z_{d,m}=\zeta(m+2d-3,2,\rep{1}{d-2})\qquad(m\ge5\text{ odd}).
\end{equation}
\item For $d\ge2$, take the following two series, where
$\xi=\exp(\pi i/4)$, $q\ge3$ is an integer and both sums use $m_1>\cdots>m_d\ge1$,
\begin{equation}\label{roots}
 \sum\frac{i^{m_1}}{m_1^q m_2^2\cdots m_d^2},
 \qquad
 \sum\frac{\xi^{m_1}(-1)^{m_2}}{m_1^2m_2^2\cdots m_d^2}.
\end{equation}
\item For $d\ge2$, $n\ge2d$ and every prime $p\equiv1\bmod3$, take
\begin{equation}\label{prime}
 \Li_{n-2d+2,\rep{2}{d-1}}
 \left(\tfrac14,\rep{1}{d-2},\tfrac4{p+1}\right).
\end{equation}
\item Take all values in \eqref{allcomps} for $d\ge1$ and $n\ge2d$.
\end{enumerate}
\proofpage{together}
\end{mainthm}

The two series in \eqref{roots} have weights $q+2d-2$ and $2d$,
respectively. Together the two families cover every weight $n\ge2d$
in depth $d\ge2$. Theorem~\ref{jointcharacters} gives the joint
independence statement in the abstract, including primitive
Dirichlet values of every conductor.

\subsection{Polynomial generators for simultaneous depth and weight bounds}
Let $\mathcal A_{r,m}$ be the $L$-algebra generated by path
coefficients of depth at most $r$ and weight at most $m$, allowing
either bound to be infinite. Brown \cite[\S4.2, p.~543]{Brown}
discusses polynomiality of the depth-graded algebra of motivic
multiple zeta values. Here the generators are series values and
the same generators serve for all $\mathcal A_{r,m}$.

The bounds $r,m$ in $\mathcal A_{r,m}$ apply to each generator
separately. A product of two depth-one values still belongs to
$\mathcal A_{1,\infty}$, although the two factors contribute a
total depth of two. The second part of Theorem~\ref{structure}
controls the least total depth needed to express a number.

To track these totals we work in the $k$-algebra $\mathcal R$
generated by all path coefficients, $\pi$ and the logarithms of
nonzero algebraic numbers. We add weights and depths over the
factors of a monomial, counting $\pi$ and each logarithm with
weight one and depth zero.
Write $\mu_\infty$ for the roots of unity and choose representatives
$A_1$ of a $\Q$-basis of the divisible torsion-free group
$k^\times/\mu_\infty$. Choose one logarithm per representative and put
$\mathcal L_1=\{\pi\}\cup\{\log\alpha\mid\alpha\in A_1\}$.

\begin{mainthm}[Polynomial generators]\label{structure}
\resultbookmark{Theorem \themainthm. Polynomial generators}
Assume \textup{(M)} and \textup{(Z)}. There are pairwise disjoint
sets $\mathcal P_{d,n}$ of absolutely convergent values
\eqref{series} of depth $d\ge1$ and weight $n\ge1$ at algebraic
arguments with all $|z_1\cdots z_j|\le1$ such that their union
is algebraically independent over $L$ and
\[
 \mathcal A_{r,m}=L[\mathcal P_{d,n}\mid d\le r,\ n\le m],\qquad
 |\mathcal P_{d,n}|=
 \begin{cases}
 0&n<2d,\\
 \aleph_0&n\ge2d .
 \end{cases}
\]
One may require all first indices to be at least two. Alternatively
one may prescribe all the values in Theorem~\ref{together} with
$r=0,N=2$ and require first indices at least two for every added
generator.

Write $\mathcal P=\bigcup_{d,n}\mathcal P_{d,n}$. Then
$\mathcal R=k[\mathcal L_1,\mathcal P]$ is a polynomial algebra.
For each $n,d\ge0$, the $k$-span of products of total weight $n$
and total depth at most $d$ equals the span of the monomials in
these generators with those bounds. In particular every relation
over $k$ splits by total weight. If $\delta(x)$ is the least total
depth bound for a polynomial expression of $x$ in path coefficients,
$\pi$ and logarithms, then
$\delta(xy)=\delta(x)+\delta(y)$ for nonzero $x,y\in\mathcal R$.\proofpage{structure}
\end{mainthm}

\subsection{Relative transcendence degree of ordinary multiple zeta values}
Let $\mathcal V_n$ be the set of all ordinary multiple zeta values
of weight $n$, in all depths. We call the transcendence degree
obtained by adjoining a set of numbers to a field its \emph{rank}
over that field. The base $F_rW_j$ allows arbitrary algebraic
arguments at depth at most $r$ or weight at most $j$.
Let $c_{m,h}$ count cyclic classes of strings of $h$ odd integers
at least three with sum $m$ and no nontrivial rotational symmetry.

\begin{mainthm}[Ordinary weight threshold and rank]\label{ordsharp}
\resultbookmark{Theorem \themainthm. Ordinary weight threshold and rank}
For $d\ge2$, if $n<3d+2$ or $n=3d+3$, then
$\mathcal V_n\subset F_{d-1}$ without either hypothesis.

Assume \textup{(M)} and \textup{(Z)}. For $n\ge3$ and $r,j\ge0$
put $B=F_rW_j$. Then $B(\mathcal V_n)/B$ is purely transcendental and
\begin{equation}\label{ordinaryrank}
 \trdeg_B B(\mathcal V_n)
 =\sum_{\substack{3\le m\le n\\m>j,\ m\ne n-1}}\ \sum_{h>r}c_{m,h}.
\end{equation}
For $j=n-1$ the rank is $\sum_{h>r}c_{n,h}$, while $j=0$ gives
the rank over $F_r$ alone. In both cases, for $r=d-1$ and $d\ge2$,
the first nonzero rank is one at $n=3d+2$, with transcendence
basis $\{\zeta(2d+2,2,\rep{1}{d-2})\}$.
\textup{\small
\hyperref[proofordsharp]{Threshold proof on p.~\pageref*{proofordsharp}.}
\hyperref[proofordinaryrank]{Proof of the rank formula on p.~\pageref*{proofordinaryrank}.}}
\end{mainthm}

At this first weight the displayed value also generates the
extension over $F_{d-1}$. The term $m=n-1$ is absent from
\eqref{ordinaryrank} because the ordinary algebra has no factor
of weight one.

In Theorem~\ref{ordsharp}, $r$ bounds the depth of the generators
of $F_r$, while $\mathcal V_n$ includes indices of every depth.
Corollary~\ref{ordpairs} fixes the depth of the index itself.
That additional restriction introduces a parity condition on $n$.

For $j=n-1$ the drop in rank as $r$ increases from $h-1$ to $h$
is $c_{n,h}$. These are the numbers $M_{n,h}$ proposed by
Broadhurst and Kreimer \cite[(5)--(6)]{BK} for reducing ordinary
values to Euler sums. Indeed, unique factorization of words into
nonincreasing Lyndon words on $3,5,7,\ldots$ gives
\[
 \prod_{n\ge3,\,h\ge1}(1-x^ny^h)^{c_{n,h}}
 =1-\frac{x^3y}{1-x^2}.
\]
See Broadhurst \cite[Q2, (2) and (7)]{BroCount} and
Bl\"umlein, Broadhurst and Vermaseren \cite[(3.6)]{BBV}.
Here the base allows all algebraic arguments. For depth measured
using ordinary values alone the conjectural series is different
\cite[(3.5)]{BBV}.

In weight twelve, Broadhurst \cite[\S4]{Broadhurst}
found numerical evidence for the reduction of $\zeta(4,4,2,2)$
using alternating double sums. Bl\"umlein, Broadhurst and Vermaseren
\cite[(10.1)]{BBV} give an explicit reduction of
$Z_{6,4,1,1}$ in their notation.
Theorem~\ref{ordsharp} puts every ordinary value of weight twelve
in $F_2$ unconditionally. Corollary~\ref{firstgap} compares the
depth required at algebraic arguments with the depth required
for an expression in ordinary values alone.

\subsection{Relation to earlier work}
Goncharov \cite[Conjecture~7.6]{GonMP} relates the depth filtration
to the motivic Lie algebra.
Rudenko \cite[Theorem~1.1 and the paragraph following it]{Rud}
reduces multiple polylogarithms of weight $n\ge2$ to depth
at most $\lfloor n/2\rfloor$ modulo products and explains the
optimality of this bound for general functions. To obtain the
numerical inclusion in Theorem~\ref{sharp}, Section~\ref{reduction}
verifies the specialization rule of Charlton, Matveiakin, Radchenko
and Rudenko \cite[(40)]{CMRR} for the required tuples. The argument covers coincident
algebraic labels and tangential endpoints and keeps the labels
in lower-weight products algebraic. For $n\ge2d$ the conditional part
of Theorem~\ref{sharp} gives numerical independence over $F_{d-1}W_{n-1}$
at a dense set of rational points for all compositions of $n$ into
$d$ parts.

In depth two, Charlton, Gangl, Radchenko and Rudenko
\cite[Theorem~2]{CGRR} reduce the functions to $\Li_{1,n-1}$ at
transformed arguments and products of classical polylogarithms.
Their $\Li_{n-1,1}(x,y)$ in increasing order is our
$\Li_{1,n-1}(y,x)$. They also prove surjectivity of the iterated
truncated cobracket over quadratically closed fields
\cite[Theorem~5]{CGRR}. For the depth criterion in weight six see
Matveiakin and Rudenko \cite[Theorem~1.4]{MR} and Charlton
\cite[Corollary~1.4]{Charlton}. S.~Liang \cite[Theorems~A and C]{SLiang}
studies the kernel in weight $2d$ for formal multiple polylogarithms.
Theorem~\ref{sharp} concerns the numerical values after specialization.

OpenAI \cite[Theorems~1.1--1.2 and Corollary~5.2]{Odd} gives the
independence of $\pi$ and the odd single zeta values, the Hoffman
basis and the period isomorphism for ordinary multiple zeta values.
OpenAI \cite{OAIMath} also gives homogeneous polynomial
generators for the ordinary algebra. Theorem~\ref{ordtower} chooses
ordinary values that generate for every pair of depth and weight
bounds. Theorem~\ref{structure} treats arbitrary algebraic arguments.
The double zeta calculation in
Section~\ref{doubles} uses the linear relations of Gangl, Kaneko and
Zagier \cite[(20), (25)]{GKZ} and Brown's motivic calculation
\cite[Example~6.9 and \S7.3]{Brown}.
Theorem~\ref{ordsharp} uses the faithful action in
\cite[Theorem~1.1 and (2.9)]{Brown} and the level-two depth
filtration of Deligne \cite[Corollary~4.11(i)]{D}.

Under (M) and (Z), Peng \cite[Theorem~1.2]{Peng} proves joint
algebraic independence of $\pi$, all prime logarithms and the
primitive Dirichlet values in the abstract. Goel
\cite[Theorem~1.1]{GoelC} includes this family under his hypotheses.
Peng \cite[Theorem~1.4]{PengPoly} also obtains joint independence
over $L$ of $\Li_n(1/p)$ for odd primes $p$ and $n\ge2$ together
with the odd zeta and even beta values. Theorem~\ref{jointcharacters}
uses Peng's depth-one translations to combine the primitive values
with the dense rational specializations and the higher-depth families
over $W_{N-1}$.

The two series in \eqref{roots} belong to Deligne's families at
levels four and eight \cite[Theorem~6.1]{D}. Goel
\cite[Theorem~1.3 and Table~2]{GoelC} gives weight separation at
every cyclotomic level and numerical linear bases at these two
levels. The level-four independence result in \cite{TruthMines}
includes the first series over $k$, since $(q,2,\ldots,2)$ is
Lyndon for the order $\cdots\prec3\prec2\prec1$.
Theorem~\ref{together} treats the two series jointly with the
ordinary and rational families over $F_rW_{N-1}$.
Panzer \cite[Corollary~1.4]{Panzer} proved the
parity relation used to pass to real values. We give a direct proof
for the indices needed here.

For the path from zero to one defining ordinary multiple zeta
values, the argument of \cite[\S\S3--4 and Proposition~5.1]{Odd}
shows that polynomial relations persist as one varies the comparison
between the algebraic and topological realizations.
Appendix~\ref{finite} extends this argument to finitely many paths
on different punctured lines over one number field.
Goel \cite[Theorem~1.1(2)]{Goel} gives the corresponding orbit
statement for the full mixed Tate category using additional
universality results. See also his disjointness theorems for
period fields \cite[Theorems~1.1--1.2]{GoelA}.

\subsection{Proof outline for the two thresholds and the generators}
Proposition~\ref{upper} in Section~\ref{reduction} reduces weight-$n$
values to depth at most $\lfloor n/2\rfloor$ modulo products.
Lemma~\ref{hopf} ensures that each factor of smaller weight has
algebraic arguments. Induction on weight now gives the unconditional
inclusion $W_{2d-1}\subseteq F_{d-1}$ in Theorem~\ref{sharp}.

\smallskip
\noindent\textit{Independence from weight $2d$ onwards.}
Clear denominators in a proposed relation over
$F_{d-1}W_{n-1}$. Only finitely many path coefficients occur.
Under \textup{(M)} and \textup{(Z)}, Proposition~\ref{orbit} lets
us vary all their comparison matrices together. An infinitesimal
variation that raises word length by $n$ fixes the smaller weights.
If the variation also raises depth by at least $d$, it fixes the
smaller depths in every weight. Lemma~\ref{criterion} thus reduces
independence to finding enough such variations to give an invertible
derivative matrix on the chosen values.

Sections~\ref{ordered} and~\ref{binary} build the directions from
valuations of differences between the poles and endpoints.
Combining $d$ operations of weight two gives the first matrix
at weight $2d$. Further operations of weight one give all the
higher weights.
Sections~\ref{zeta} and~\ref{combine} handle roots of unity and
combine the families of Theorem~\ref{together}. Section~\ref{doubles}
applies the test to double zeta values.

\smallskip
\noindent\textit{Common polynomial generators.}
Section~\ref{algebras} separates a linear term at weight $n$ from
products of lower weights, preserving the depth bound. The linear
criterion then gives the polynomial generators in
Theorem~\ref{structure}. Appendix~\ref{analytic} supplies absolutely
convergent representatives.

\smallskip
\noindent\textit{The ordinary threshold $3d+2$.}
Allowing signs in the summands can lower the depth needed to
express an ordinary multiple zeta value.
Lemma~\ref{realcoords} gives both expressions for a common set of
generators. We group the generators by the length $h$ of the
strings counted by $c_{n,h}$. The expression with signs puts
each generator of length $h$ in $F_h$ unconditionally.
Proposition~\ref{ordvariables}
uses the two inputs to show that generators of length greater
than $r$ remain algebraically independent over $F_r$.

In length $d\ge2$ the string of threes is fixed by
rotation. Replacing one three by a five gives the first class
counted, at weight $3d+2$. The next weight $3d+3$ has the wrong
parity for length $d$, and the ordinary algebra has no factor of weight
one to complement a generator of weight $3d+2$.

\smallskip
\noindent\textit{Further results.}
Section~\ref{consequences} collects the corollaries.
Section~\ref{corproofs} proves the results on polynomial generators
and special values. Appendix~\ref{baseproofs} proves the
general rank formula in Theorem~\ref{ordsharp} and the two
corollaries on ordinary values over different base fields.
Appendix~\ref{labelbounds} treats additional coefficient fields
defined by restrictions on the path labels.

\section{Corollaries}\label{consequences}

\subsection{Depth fields and polynomial algebras}
Let $M_s$ be the field over $k$ generated by ordinary multiple
zeta values of depth at most $s$, and $K_s$ the field over $L$
generated by convergent series \eqref{series} of depth at most $s$
at algebraic arguments with $|z_1\cdots z_j|\le1$ for every $j$.
The depth-zero fields are $M_0=k$ and $K_0=L$.

\begin{corollary}[Pure transcendence at every increase in depth]\label{tower}
\resultbookmark{Corollary \thecorollary. Pure transcendence at every increase in depth}
Under \textup{(M)} and \textup{(Z)}, for every $0\le a<b$ the
extensions $M_b/M_a$, $K_b/K_a$ and $F_b/F_a$ are purely
transcendental and satisfy
\[
 \trdeg_{M_a}M_b=\trdeg_{K_a}K_b=\trdeg_{F_a}F_b=\aleph_0 .
\]
\end{corollary}
By Theorem~\ref{structure} and Proposition~\ref{absolute}, the
sets $\mathcal P_{d,n}$ with $a<d\le b$ in all weights together
give a generating transcendence basis for both $F_b/F_a$ and
$K_b/K_a$. For $M_b/M_a$ use Theorem~\ref{ordtower}.

\begin{corollary}[Intersections and inclusions of depth and weight fields]\label{intersection}
\resultbookmark{Corollary \thecorollary. Intersections and inclusions of depth and weight fields}
Assume \textup{(M)} and \textup{(Z)}. For $r,m\ge0$,
\[
 F_r\cap W_m=\operatorname{Frac}\mathcal A_{r,m},
 \qquad F_r,\ W_m\ \text{are linearly disjoint over this field}.
\]
For nonnegative integers $a,b,j,\ell$ the inclusion criterion is
\[
 F_aW_j\subseteq F_bW_\ell
 \quad\Longleftrightarrow\quad
 a\le b\quad\text{and}\quad j\le\max(\ell,2b+1).
\]
\proofpage{intersection}
\end{corollary}

\subsection{Ordinary indices and double zeta values}

The opposite-parity reduction in Corollary~\ref{ordpairs} follows
already from the classical parity theorem \cite[Theorem~1.1]{Panzer}.
In depth three Borwein and Girgensohn \cite[Main Theorem, p.~3]{BG}
reduce every triple zeta value of even weight or weight at most ten
to products of single and double values.

\begin{corollary}[Transcendence at a prescribed ordinary depth and weight]\label{ordpairs}
\resultbookmark{Corollary \thecorollary. Transcendence at a prescribed ordinary depth and weight}
Let $d\ge2$ and $n\ge d+1$. If $n<3d+2$ or $n\not\equiv d\bmod2$,
every ordinary multiple zeta value of depth exactly $d$ and weight
$n$ belongs to $F_{d-1}$ unconditionally.
If $n\ge3d+2$ and $n\equiv d\bmod2$, then under \textup{(M)} and
\textup{(Z)} the value $\zeta(n-d,2,\rep{1}{d-2})$ is transcendental
over $F_{d-1}W_{n-1}$. At $n=3d+2$ the family of all ordinary
values of depth exactly $d$ and weight $n$ has rank one over
this field.\proofpage{ordpairs}
\end{corollary}

\begin{corollary}[Permutations of ordinary indices]\label{growth}
\resultbookmark{Corollary \thecorollary. Permutations of ordinary indices}
Assume \textup{(M)} and \textup{(Z)}. For integers $u\ge1$ and $v,t\ge0$
let $d=2u+v$ and $n=8u+3v+2t$. The symbol $\mu$ denotes the M\"obius
function. Among ordinary zeta values with first index
$n-d-u+1$, followed in some order by $u$ twos and $u+v-1$ ones,
one can choose
\begin{equation}\label{mob}
 P(u,v)=\frac{1}{u+v}\sum_{e\mid\gcd(u,v)}
                    \mu(e)\binom{(u+v)/e}{u/e}
\end{equation}
values algebraically independent over $F_{d-1}W_{n-1}$.
The count follows from Proposition~\ref{ordprop} and the calculation
following its proof.
\end{corollary}

Borwein, Bradley and Broadhurst \cite[\S4, (75) and the next sentence]{BBB}
conjectured that for $r>s>1$ of even total weight the only
reducible double zeta value is $\zeta(4,2)$. The following
corollary gives this conclusion under (M) and (Z), with
transcendence over $F_1W_{n-1}$ in the irreducible cases.

\begin{corollary}[Individual double zeta values]\label{class}
\resultbookmark{Corollary \thecorollary. Individual double zeta values}
Let $r\ge2$, $s\ge1$ and $n=r+s$. If $n$ is odd, $n<8$, $r=s$
or $s=1$, then $\zeta(r,s)\in M_1$ unconditionally.
In all other cases, under \textup{(M)} and \textup{(Z)},
$\zeta(r,s)$ is transcendental over $F_1W_{n-1}$.
More generally, under the same hypotheses, for every $N\ge2$
any selection of at most one such nonexceptional double zeta value
per even weight $n\ge\max(8,N)$ is algebraically independent
over $F_1W_{N-1}$.\proofpage{class}
\end{corollary}

\subsection{Real values at roots of unity}
For $s_1\ge2$ the multiple beta value has the series
\begin{equation}\label{betadef}
 \beta(\bs)=\sum_{m_1>\cdots>m_d\ge1}
       \frac{\chi_{-4}(m_1)}{m_1^{s_1}\cdots m_d^{s_d}},
 \qquad \chi_{-4}(m)=\sin(\pi m/2).
\end{equation}
Thus in depth one $\beta$ is Dirichlet's beta function and $\beta(2)$ is Catalan's constant.

\begin{corollary}[Joint independence of real values]\label{real}
\resultbookmark{Corollary \thecorollary. Joint independence of real values}
Assume \textup{(M)} and \textup{(Z)}. In Theorem~\ref{together}
each cyclotomic sum $z$ in \eqref{roots} of weight $n$ and
depth $d$ may be replaced by
\[
 \operatorname{Im}z\quad(n-d\text{ odd}),\qquad
 \operatorname{Re}z\quad(n-d\text{ even}).
\]
The enlarged family may also include the even single beta values
under the same depth and weight restrictions. The real family
therefore includes $\beta(q,\rep{2}{d-1})$ for $d\ge2$, $q\ge3$
and $q+d$ odd, together with the ordinary values and both rational
families. The replacement rule holds for the full list of fourth-
and eighth-root sums in Theorem~\ref{full}.\proofpage{real}
\end{corollary}

\subsection{All orders of rational poles}\label{polecor}
For each rational prime $\ell$, $v_\ell$ denotes a chosen extension
to $k$ of the valuation with $v_\ell(\ell)=1$. For an infinite set
$\Lambda$ of odd primes, the vector of valuations of $x\in k^\times$
is $\nu(x)=(v_\ell(x))_{\ell\in\Lambda}$.

Let $b>0$ be rational and let $A$ be a set of rational poles
greater than $b$. The required condition is linear independence
over $\Q$ of the vectors
\begin{equation}\label{val}
 \nu\bigl(|x-y|/b\bigr),\quad
 \{x,y\}\subseteq\{0,b\}\cup A,\quad
 x\ne y,\quad \{x,y\}\ne\{0,b\},
\end{equation}
indexed by unordered pairs. Each finite nonempty subset $I$ of
$A$ has a chosen first pole $p(I)$. For every ordering $\ba=(a_1,\ldots,a_d)$ of $I$, define
\begin{equation}\label{ratios}
 \bz(b;\ba)=(b/a_1,a_1/a_2,\ldots,a_{d-1}/a_d),\qquad
 R_{\bs}(b;\ba)=\Li_{\bs}(\bz(b;\ba)).
\end{equation}
The prefix products are $b/a_j<1$. In \eqref{series} the numerator
equals $\prod_j(b/a_j)^{m_j-m_{j+1}}$ with $m_{d+1}=0$.
Geometric summation over the gaps proves absolute convergence
even when an individual argument exceeds one.

\begin{samepage}
\begin{corollary}[All orders of a finite set of poles]\leavevmode\label{perms}
\resultbookmark{Corollary \thecorollary. All orders of a finite set of poles}
Assume \textup{(M)}, \textup{(Z)} and \eqref{val}. Let $A$ consist of
$m$ poles, with $1\le d\le m$ and $2d\le N\le M$. The upper bound $M$
may be infinite.
Over $F_{d-1}W_{N-1}$ the values \eqref{ratios} with $d$ distinct
poles from $A$, in all orders and with $N\le|\bs|\le M$, generate
a polynomial algebra. The orders beginning with $p(I)$ for each
$d$-element subset $I$ give free generators. For $M<\infty$ the
transcendence degree equals
\[
 \binom md(d-1)!\left(\binom Md-\binom{N-1}d\right).
\]
The assertions hold over every intermediate field up to the
base of Theorem~\ref{orderedthm} for $r=d-1$, also for a selection
of $m$ poles from a larger list. If the base contains all path
coefficients using only $0,b$ and at most $d-1$ poles of the list
as finite punctures and endpoints, pole repetitions leave the
algebra unchanged.\proofpage{perms}
\end{corollary}
\end{samepage}
The single-weight rank over $F_{d-1}W_{n-1}$ is therefore
$\binom md(d-1)!\binom{n-1}{d-1}$ for $n\ge2d$.
Theorem~\ref{sharp} gives rank zero for $n<2d$.

\subsection{Ordinary values over different base fields}\label{ordinarycor}
For $s\ge1$ and $m\ge2$ let $M_{s,m}$ be the field over $k$
generated by ordinary values of depth at most $s$ and weight
at most $m$. Infinite bounds give unions, so that
$M_{s,\infty}=M_s$ and $M_\infty=\bigcup_s M_s$.
The intersection $H_r=M_\infty\cap F_r$ allows rational expressions
over $L$ in path coefficients at arbitrary algebraic arguments
through depth $r$. The field $M_r$ requires a rational expression
over $k$ in ordinary values through depth $r$.
Lemma~\ref{words} gives $M_r\subseteq H_r$.

\begin{corollary}[The first difference in weight twelve]\label{firstgap}
\resultbookmark{Corollary \thecorollary. The first difference in weight twelve}
The value $z=\zeta(2,8,1,1)$ belongs to $F_2$ unconditionally.
More precisely, $z$ is a rational polynomial in $\pi^2$ and
convergent sums \eqref{series} with arguments $\pm1$, depth at
most two and weight at most twelve.
Assume \textup{(M)} and \textup{(Z)} for the remaining assertions.
The fields $H_1$ and $M_1$ coincide. For $m\ge2$ the extension
$(M_{\infty,m}\cap F_2)/M_{2,m}$ is purely
transcendental of transcendence degree
\begin{equation}\label{difference}
 \sum_{\substack{6\le n\le m\\ n\ \mathrm{even}}}
 \left(\left\lfloor\frac{n-4}{4}\right\rfloor
       -\left\lfloor\frac{n-2}{6}\right\rfloor\right).
\end{equation}
The first positive summand occurs at $n=12$.
The value $z$ is transcendental over $M_3W_{11}$
and
\begin{align*}
 M_{\infty,12}\cap F_2&=M_{2,12}(z),\\
 M_{\infty,12}&=M_{2,12}\bigl(\zeta(8,2,1),z\bigr).
\end{align*}
Over $F_1W_{11}$ the algebra of all ordinary values of weight
twelve is freely generated by $\zeta(10,2)$ and $z$.\proofpage{firstgap}
\end{corollary}

\begin{corollary}[Infinite transcendence degree between the two depth fields]\label{allgaps}
\resultbookmark{Corollary \thecorollary. Infinite transcendence degree between the two depth fields}
Assume \textup{(M)} and \textup{(Z)}. For $r\ge2$ let $b_r=2r$ for even
$r$ and $b_r=2r-1$ for odd $r$. The transcendence degrees satisfy
\[
 \trdeg_{F_{r-1}M_{b_r-1}} F_{r-1}M_{b_r-1}H_r
     =\trdeg_{M_r}H_r=\aleph_0 .
\]
Both extensions are purely transcendental.\proofpage{allgaps}
\end{corollary}

\section{Comparison and a criterion for independence}\label{action}

A polynomial relation among path coefficients involves only
finitely many paths, even when the base field allows all depths
or all weights. Proposition~\ref{orbit} lets us vary these paths
together. Lemma~\ref{criterion} turns the variation into a test
for independence by keeping the coefficients of the polynomial
fixed while varying its arguments.

\subsection{The period orbit bound and the realization lemma}\label{inputs}
For a number field $E\subset k$ write $\MT(E)$ for the category
of rational mixed Tate motives over $E$. The weight-graded pieces of
each object are sums of Tate objects $\Q(j)$ of weight $-2j$. Our
convention
is $\Q(-1)=H^1(\Gm)$, with period $2\pi i$. A fiber functor
assigns vector spaces to these objects, preserving the tensor
operations and exact sequences \cite[\S\S1.1 and 2.1]{DG}.

\smallskip
\noindent\textbf{(M) Period orbit bound} \cite[Theorem~7.3, p.~41]{Orbit}.
At a number field point, the presentations of
\cite[\S8.1, pp.~42--43]{Orbit} use subquotients of finite sums
of tensor products of Tate objects and cohomology of smooth
quasi-projective varieties or pairs with smooth divisor. The
subobjects must correspond under comparison in the rational
mixed Hodge, filtered algebraic de Rham and arithmetic $2$-adic
realizations. For such a compatibly presented system let $c$ be
comparison from Betti to de Rham, in rational Betti and algebraic
de Rham bases. In the Betti marking the connected component of the
Zariski closure of the $2$-adic Galois image descends to a rational
group $G$. A polynomial over $k$ vanishing at $c^{-1}$ vanishes on
$G(\C)c^{-1}$.

\smallskip
\noindent\textbf{(Z) \'Etale realization and integral extensions}
\cite[Lemma~3.1, p.~7]{Odd}.
Over a number field the $p$-adic realization on rational mixed Tate
motives is an exact tensor functor to continuous Galois representations
with underlying fiber functor the scalar extension of Betti realization.
For finite diagrams of cochains of smooth separated schemes of finite
type, comparison agrees with that on singular and \'etale cochains
before totalization. An extension of $\Q(0)$ by $\Q(n)$, $n\ge1$,
from an integral class in motivic cohomology
$H^1_{\mot}(E,\Z(n))$ has an integral realized lift compatible
with reduction of that class modulo every $p^a$, with the standard
Betti Tate generator giving a $p$-adic basis. We use $p=2$.

\subsection{The comparison orbit for finitely many paths}
After clearing denominators, take one number field $E\subset k$
containing $i$ and all algebraic data in the proposed relation.
Let $Y$ be an affine line over $E$ minus a finite nonempty
set of $E$-points. The unipotent path torsor $\Pi_{y,x}(Y)$
encodes parallel transport from $x$ to $y$ for unipotent
connections \cite[Theorem~4.4]{DG}. For $j\ge0$ put
\[
 V_j(Y;x,y)=W^{\mathrm{mot}}_{2j}\OO(\Pi_{y,x}(Y)).
\]
The space $V_j$ consists of functions through length $j$. The
superscript distinguishes the weight filtration from the numerical
fields $W_j$. We use the graded rational fiber functor $\omega$ on
$\MT(E)$, obtained by taking the multiplicity spaces of the Tate
graded pieces, and the Betti functor $\omega_{\B}$. By
\cite[Proposition~2.10]{DG}, extending scalars from $\Q$ to $E$
identifies $\omega$ with the de Rham functor. A tensor isomorphism
between two fiber functors is a natural isomorphism compatible
with tensor products and the unit. The scheme of all such
isomorphisms is a torsor, with the automorphism group of either
functor acting simply transitively on its side after a point is
chosen \cite[Theorem~3.2]{DM}.

\begin{proposition}[Injectivity of evaluation at comparison]\label{orbit}
Assume \textup{(M)} and \textup{(Z)}. Take a finite direct sum $V$ of
$\Q(-1)$ and spaces $V_j$ on affine lines with finitely many
$E$-rational points removed. Allow ordinary $E$-points and nonzero
$E$-tangents at finite punctures, including two tangents. Let $\CC$
be the full tensor subcategory generated by $V$, closed under duals
and subquotients. Let $T=\Isom^\otimes(\omega|_{\CC},\omega_{\B}|_{\CC})$
and write $k[T]$ for its ring of regular functions over $k$.
Evaluation at the comparison point $P\in T(\C)$ gives an injection
\[
 k[T]\hookrightarrow\C,\qquad f\longmapsto f(P).
\]
In particular every relation over $k$ among the specified coefficients
holds at $Pu$ for every $u\in\Aut^\otimes(\omega|_{\CC})(\C)$.
\end{proposition}

The proof in Appendix~\ref{finite} treats the common number field,
the two tangents and the $2$-adic comparison for arbitrary independent
lists of extension classes. The finite direct sum in the proposition
will always include both the targets and the coefficient data of a
putative relation. The length bounds on the latter can be arbitrarily
large.

\subsection{The action on path series and the independence criterion}
Let $\uu$ be the graded Lie algebra of the kernel of the action of
$\Aut^\otimes(\omega)$ on the Tate line. The kernel acts trivially on
all weight-graded pieces and equals the unipotent radical in every
finite tensor quotient containing the Tate line.
We can work with a finite set of places
inverted, enlarged to contain all objects under consideration
\cite[\S\S1.7--1.9 and 2.5]{DG}. We use Lie elements in finite quotients. The grading torus is the
copy of $\Gm$ acting by the Tate grading on $\omega$. We take
$\Q(1)$ to have degree one, so each residue letter has degree one.

We recall the path model for arbitrary $S$. The canonical logarithmic
extension to $\PP^1$ of a unipotent connection is an iterated
extension of trivial bundles, hence trivial since
$H^1(\PP^1,\OO)=0$. Global sections identify its fibers, also at
tangents. In this trivialization the connection matrix is a sum
of the indicated logarithmic forms with constant strictly triangular
matrices. Conversely every such choice is integrable on a curve.
Thus the free series model has one generator for each finite
puncture, with residue at infinity minus their sum
\cite[\S\S12.4--12.16 and 15.29--15.53]{D89}.

We need the word functions themselves to be homogeneous.
The normalized length-$j$ quotient is $H^1(Y_S)^{\otimes j}$ because
each factor contributes reduced cohomology concentrated in degree one
\cite[\S\S3.11--3.13]{DG}. A word of length $j$ lifts its
tensor of logarithmic forms to $F^j_{\rm Hod}\cap W_{2j}^{\rm mot}$
in de Rham realization. Indeed each form has Hodge filtration
one, and Deligne's logarithmic model gives the same filtrations
at a tangent \cite[\S12.11 and \S15]{D89}. The two filtrations
are opposite \cite[\S2.9 and Proposition~2.10]{DG}, so this
lift is unique. The residue at each labeled puncture gives a
rational Tate coordinate. Thus the words of length $j$ form a
rational basis of the degree $-j$ functions in $\omega$.
Call the dual of the functions through a given length the
\emph{path module}. In its series coordinates a word of length $j$
has degree $j$. The constant series $1$ is the unique path fixed
by the grading torus.

Comparison on a topological path gives a series with the iterated
integrals as coefficients. In the completed associative algebra use the
coproduct for which each letter $A$ is primitive, meaning
$\Delta A=A\otimes1+1\otimes A$. For a word $w$ write $[w]x$ for its coefficient in a series $x$.
The series of a path is group-like,
meaning $\Delta x=x\otimes x$. Indeed the product of two
coefficients is the sum over all order-preserving interleavings
of their words, counted with multiplicity. This shuffle identity
partitions the product of the integration simplices. Regularization
preserves the identity since the constant term of a product of
polynomials in endpoint logarithms is the product of their
constant terms. Factoring off the local residue exponential
at a puncture gives the stated regularization.

For $u$ in the unipotent group let $g_c$ be the image of the
canonical path from $\tang$ to $c$. Use unit tangents at the
nonzero punctures for the auxiliary paths. Composition is from
right to left. The action on a path series $x$ to $b$ is
\begin{equation}\label{groupaction}
 x\longmapsto g_b A_u(x),\qquad
 A_u(X)=X,\qquad A_u(Y_a)=g_a^{-1}Y_a g_a.
\end{equation}
Indeed, factor the path as the canonical path times a source loop
on the right. Local inertia at each tangent is a Tate line and is
fixed by $u$. Transport of local inertia to the source gives the
conjugation in \eqref{groupaction}. Composition and transport are
motivic operations by \cite[Theorem~4.4 and (4.4.1)--(4.4.4)]{DG}.
Changing the tangent at $a$ changes $g_a$ on the left by a
local transport in the one-parameter group generated by $Y_a$.
The local transport commutes with $Y_a$ and leaves the conjugation unchanged.
A path coefficient is a matrix entry of comparison paired with
a rational Betti functional. Replacing $P$ by $Pu$ acts on the
series point by $u^{-1}$. We may invert the group parameters and
use \eqref{groupaction}.

For a homogeneous $D\in\uu_n$, $n>0$, denote by $b_c(D)$ the
derivative of $g_c$ at the identity. Differentiating gives a linear
operator on the path module,
\begin{equation}\label{lie}
 L_D=M_{b_b(D)}+\delta_D,\qquad
 \delta_D X=0,\qquad \delta_D Y_a=[Y_a,b_a(D)],
\end{equation}
where $M_f$ means left multiplication by $f$, $\delta_D$ is a
derivation and $[f,g]=fg-gf$. The element $b_c(D)$ is primitive by group-likeness and
homogeneous of length $n$ by the grading torus. Thus $L_D$ raises
length by $n$. Sending every $Y_a$ to zero gives a primitive in
one letter, necessarily zero in degree $n\ge2$ by the binomial
formula for the coproduct.

Write $J^j$ for the span of words of depth at least $j$, completed
by length. We have proved
\begin{equation}\label{depth}
 L_D J^j\subseteq
 \begin{cases}
  J^j& n=1,\\
  J^{j+1}& n\ge2 .
 \end{cases}
\end{equation}
Since the action is a representation, a Lie bracket acts by the
commutator of the operators. A bracket with $d$ disjoint subbrackets
of degree at least two raises depth by at least $d$, even in the
presence of other degree-one factors. Each term in the expansion of the
outer commutators retains all $d$ designated subbrackets.

\begin{lemma}[Independence criterion]\label{criterion}
Assume \textup{(M)} and \textup{(Z)}. Fix $r\ge0$ and $N\ge2$.
Each target is a $k$-linear combination of word coefficients with
a common weight $n\ge N$ and a common depth $d>r$. The pair
$(d,n)$ may depend on the target. For each finite selection and
any finite list of proposed coefficient data suppose that in one
ambient $\uu$ there are as many homogeneous directions as targets.
For a target $(d,n)$ let its direction have degree $n$ and raise
depth by at least $d$ on every path. For a target
$z=\sum_\alpha c_\alpha[w_\alpha]x_\alpha$
define its motion on the constant series by
\[
  \ell_z(D)=\sum_\alpha c_\alpha[w_\alpha]L_{D,\alpha}(1),
\]
where the subscript $\alpha$ specifies the path module. At each
fixed $(d,n)$ require the square matrix $(\ell_z(D))_{z,D}$
of targets and directions for that pair to be invertible. Then the
targets are algebraically independent over $F_rW_{N-1}$. One may
also include extra path coefficients in the base if, for every
finite selection including those data, the chosen directions
annihilate the extra coefficient functionals on the full path
modules.
\end{lemma}
\begin{proof}
Clear denominators in any proposed relation, using expressions
whose denominators are nonzero at the actual numbers. At least
one numerical coefficient remains nonzero. Put all the resulting
data, including logarithms on $\Gm$ and the Tate period, in
Proposition~\ref{orbit}. The relation persists on applying
$\exp(\sum_\lambda t_\lambda D_\lambda)$ to the path series.
The action factors through the corresponding finite tensor category
and is polynomial in the parameters since positive degrees increase
length. To check constancy of the coefficients, note that every
$D_\lambda$ raises length by at least $N$ and depth by at least
$r+1$. The first bound fixes words of length $<N$. The second
fixes all words of depth $\le r$, however long. Any nonconstant
term of the exponential has a first operator and retains these
bounds. The directions also fix logarithms and the Tate period.
Thus the cleared coefficients stay at their numerical values.

The matrix uses increasing weight, then increasing depth, on both axes.
A direction of degree $n$ cannot
change a shorter word. In length $n$ only the input constant contributes
to the derivative. Every comparison path has constant term one. A
direction raising depth by $d$ vanishes through depth $d-1$.
Thus the Jacobian at the origin is block triangular with the
specified diagonal blocks. By the inverse function theorem the
target values range over a complex open set while the numerical
coefficients stay fixed. A nonzero polynomial cannot vanish there.
\end{proof}
\section{The weight threshold and rational arguments}\label{ordered}
\subsection{Series and specialization of the half-weight bound}\label{reduction}
The following arguments use neither (M) nor (Z).

\begin{proof}[Proof of Lemma~\ref{words}]
For a path $\gamma$ followed by $\eta$, splitting the integration
simplex at the joining point gives the product of the series of $\eta$
and $\gamma$ in that order. The same formula
holds for regularized paths by taking constant terms. A change of
initial tangent at zero contributes on the right an exponential
in $X$, since only $\dd t/t$ has nonzero residue there. Such a
factor does not affect a word ending in a $Y$-letter.

On the radial segment ending at $\rho b$ for $0<\rho<1$, the bound
$|t/a_j|\le\rho$ gives the expansion
\[
 \frac{\dd t}{t-a_j}=-\sum_{h\ge1}\frac{t^{h-1}\dd t}{a_j^h}.
\]
With $m_{d+1}=0$ the positive exponents $h_j=m_j-m_{j+1}$
give the factor $(\rho b)^{m_1}\prod_j a_j^{-h_j}$.
Integration from the innermost letter out gives $m_j^{-s_j}$ at
block $j$. The sum of the absolute integrals is bounded by
$\prod_{j=1}^d\sum_{h\ge1}\rho^h$, justifying termwise
integration. Abel's theorem for the outer sum gives the limit as
$\rho$ tends to one. At a puncture take tangent $-b$. The
endpoint expansion is a polynomial in $\log(1-\rho)$ up to a
term tending to zero, by successive integration of the simple pole
and the regular forms. A finite limit forces the polynomial to be
constant, so the limit agrees with the regularization. See also \cite[(5.16.1), Proposition~5.17]{DG}.
\end{proof}

To induct on weight we need algebraic arguments at two stages.
Lemma~\ref{spec} treats the terms of weight $n$ produced by the
depth reduction. Lemma~\ref{hopf} treats the factors of smaller
weight that appear when we evaluate the identity.

\begin{proposition}[Depth reduction modulo smaller weights]\label{upper}
For $n\ge2$ every weight-$n$ coefficient in the definition of $W_n$
is, modulo the additive group of $W_{n-1}$, a rational linear
combination of weight-$n$ coefficients at algebraic labels of depth
at most $\lfloor n/2\rfloor$.
\end{proposition}

\subsubsection*{Specializing the correlators}
The proof uses the framed Hodge--Tate formalism of \cite[\S\S2.2--2.3]{Rud}.
A rational mixed Hodge--Tate structure has graded pieces that are
sums of Tate structures $\Q(-j)$ of weight $2j$ and type $(j,j)$.
A degree-$n$ frame specifies a vector in weight $2n$ and a covector
in weight zero on the associated graded. The matrix coefficients of the
frames form a connected graded commutative Hopf algebra $\HH$.
Write $\HH_+$ for its positive part and
$\LL=\HH_+/\HH_+^2$ for the space of indecomposables, the
quotient by products of positive degrees.

Let $I^\LL(x_0;x_1,\ldots,x_n;x_{n+1})$ be the class in $\LL$ of
the framed iterated integral from $x_0$ to $x_{n+1}$. In this
subsection the labels run from the innermost form to the outermost,
as in \cite[\S2.3]{Rud}. We use the Hodge correlator $\Cor$
based at infinity. The recursion starts with value zero on constant tuples and uses the identity
\cite[(2.11)]{Rud}
\begin{equation}\label{cor}
 (-1)^{n+1} I^\LL(x_0;x_1,\ldots,x_n;x_{n+1})
 =\Cor(x_1,\ldots,x_{n+1})-\Cor(x_0,\ldots,x_n).
\end{equation}
Indeed, for a given $(x_1,\ldots,x_{n+1})$ take $x_0=x_1$.
The second tuple has one more copy of the first entry at the
front unless all its entries are already equal. Iterating reaches
a constant tuple. We also use cyclic invariance \cite[(2.12)]{Rud}.
We work in weight $n\ge2$ and put
$h=\lfloor n/2\rfloor$.

\begin{lemma}[Specialization of correlators at algebraic labels]\label{spec}
Every $\Cor(c_0,\ldots,c_n)$ with $c_i\in k$ is a rational linear
combination of weight-$n$ correlators on $k$ having at most $h+1$
nonzero entries.
\end{lemma}
\begin{proof}
A constant tuple gives zero. Otherwise we use a finite difference
as in \cite[Proposition~5.10]{Rud}, separating the rates at which
the auxiliary points go to infinity.

Use Rudenko's quadrangular polylogarithm $\QLi_{h,n-h}$
on $2h+2$ ordered vertices \cite[Definition~5.2]{Rud}.
The quadrangular polylogarithm is a signed sum of correlators on weakly increasing lists of
$n+1$ vertex indices meeting each pair $\{2j,2j+1\}$, $0\le j\le h$,
with even indices occurring at most once. In each of the first
$n+1$ vertex slots take the difference between the two choices
\begin{equation}\label{poles}
 c_i+\alpha_i t,\qquad \beta_i t^{-i-1}\qquad(0\le i\le n).
\end{equation}
For even $n$ keep one more vertex fixed. Choose nonzero rational
parameters and a generic algebraic extra vertex when needed so
that all the formulas below apply over a common open subset of the
$t$-line. Such choices exist because at $t=1$ the slots can be
varied independently in Zariski dense sets, and there are only
finitely many open conditions.

A selection of $s$ second choices has sign $(-1)^s$.
In the resulting sum every correlator missing any of the first
$n+1$ slots cancels. The unique surviving term before differencing the arguments uses the indices
$0,\ldots,n$ once each in order, meets every required pair of
indices, and has coefficient $\pm1$.

Before specializing, use the span assertion of
\cite[Theorem~5.8 and Corollary~5.9]{Rud}. Only the span matters,
so an overall sign in the normalization of weight-$n$ correlators
has no effect. Each quadrangular polylogarithm is a rational linear
combination of generalized multiple polylogarithms of depth at most
$h$, with arguments in $k(t)$ obtained from cross-ratios. In the
integral for each summand \cite[(2.14) and the formula following it]{Rud}
the initial point is zero and at most $h$ of the $n$ inner labels
are nonzero. After \eqref{cor} there are at most $h+1$ nonzero
entries per tuple, and at least one entry is zero.

We verify the specialization rule of \cite[\S2.2 and \S5.1,
(39)--(40)]{CMRR} over $\Q$ for the tuples just obtained. On the
finite-difference side the surviving vertex functions are distinct.
On the other side only the zero function can repeat, after imposing
finitely many more open conditions. Indeed the quasi-shuffles and
mergers in \cite[(4.1), (4.3) and Definition~4.5]{Rud} partition
the quadrangles of a quadrangulation into nonempty blocks. Each
argument is the product of the cross-ratios in one block. No
nonempty subset of quadrangles has product identically one in
the free vertex coordinates. A boundary edge of the subset gives
a difference of two vertices with exponent $1$ or $-1$ in exactly
one selected quadrangle. Thus we can require every nonempty
consecutive product of arguments to differ from one at $t=1$.
The nonzero labels in the integral, namely one and successive
partial products, are then distinct as functions of $t$.

Specialization at the unit tangent of the $t$-line is a tensor
functor on unipotent variations \cite[\S4]{GonPM}, so it descends
to the quotient by products. For a tuple with at least two distinct
functions, translate and rescale by a power of $t$ to make the
entries regular with at least two distinct residues. For a tuple
containing zero simply divide by $t^m$ for the least order $m$ of
a nonzero entry.

This affine change preserves the class in $\LL$. Indeed, apply
\eqref{cor} recursively and split each path at a fresh ordinary
point by \cite[Lemma~6.6, (161)--(162)]{GonMP}. Modulo products
this leaves two integrals, each with at most one singular end.
Shuffle the block of letters equal to that endpoint with the
rest of the word. Unless the block is the whole word, the
concatenation occurs once and every other shuffle shortens the
block. A pure word is a divided power, hence decomposable for
$n>1$. The remaining integrals have no endpoint singularity in
the adjacent form, so affine substitution preserves them. This
argument allows both original tangents to change.

Replace each original function occurring once, in turn, by a fresh algebraic constant
outside all current and original residues. By cyclic symmetry and
\eqref{cor}, replacing $a(t)$ by $b$ changes the correlator by
$(-1)^{n+1}I^\LL(a(t);x_1(t),\ldots,x_n(t);b)$, where the $x_j$
are the remaining labels in cyclic order. Both endpoints avoid
every inner label for small $t\ne0$. At zero the initial block of
labels with residue $a(0)$ is proper, since the tuple still has
at least two residues. If the block is nonempty, shuffle it with
the remaining suffix \cite[Lemma~6.6]{GonMP}. The product vanishes
in $\LL$, the concatenation occurs once and every other shuffle
shortens the block. Iteration leaves integrals with first residue
different from $a(0)$ and last residue different from $b$.
This gives condition (98) at zero, and avoidance of all inner
labels away from zero gives (105). Theorem~6.4 of \cite{GonPM}
now specializes the framed classes to those of the limiting
forms and endpoints. To identify these with regularized integrals,
apply Corollary~6.5 there with the limiting forms fixed and both
endpoints displaced along nonzero tangents as in (106). This
second displacement is independent of the original family.
Reversing the shuffle calculation at zero gives the change of the
correlator of the residues, including regularized terms. After all
replacements the tuple is constant in $t$, since any repeated
entry was the zero function and remained zero under rescaling.
Specialization fixes that class. Undoing the replacements proves
the rule.

On the finite-difference side any selection containing a pole in
\eqref{poles} has a unique pole of largest order. Its specialized
tuple has one nonzero entry, so the correlator vanishes by cyclic
symmetry and \cite[Example~2.5]{Rud}. The term with no poles gives
$\Cor(c_0,\ldots,c_n)$ since the $c_i$ are not all equal. On the
quadrangulation side rescaling and reducing preserve every zero
entry, giving the required bound. Constant tuples contribute zero.
\end{proof}

Apply \eqref{cor} to the original integral with standard tangents,
then Lemma~\ref{spec} to both correlators. In each nonzero output
put a nonzero entry last by cyclic symmetry. Using \eqref{cor}
again with initial point zero gives one integral with at most
$h$ nonzero letters and one correlator with one fewer nonzero
entry. Iteration stops at the zero tuple. All the resulting
integrals start at zero. We keep the standard tangents throughout
this calculation and change them only after passing to numbers.

\subsubsection*{Controlling the products}
Let $A$ be the subalgebra of $\HH$ generated by the Hodge iterated
integrals with finite algebraic labels and standard tangents.
The cut coproduct \cite[(2.5)]{Rud} makes $A$ a connected graded
Hopf subalgebra. Here the cuts may start at arbitrary algebraic
points. The formula includes repeated labels and their specified
tangents \cite[Theorem~6.4, (151)]{GonMP}. Write $A_+$ for the
positive part of $A$.

\begin{lemma}[Products at algebraic labels]\label{hopf}
Inside $\HH$ we have
\begin{equation}\label{prod}
 A_+\cap\HH_+^2=A_+^2 .
\end{equation}
\end{lemma}
\begin{proof}
Let $\eta,\epsilon$ denote the unit and counit, and let $\star$
denote convolution, obtained by applying the coproduct, the two
given maps and then multiplication. On a connected graded
commutative Hopf algebra the convolution logarithm
\[
 e=\sum_{m\ge1}\frac{(-1)^{m-1}}m
       (\mathrm{id}-\eta\epsilon)^{\star m}
\]
is natural, annihilates products of positive degrees and agrees with
the identity on the augmentation ideal modulo its square. To see the
second assertion, expand $\mathrm{id}^{\star t}$ by the binomial
polynomial in each degree. Multiplicativity at every nonnegative integer
$t$ gives a polynomial identity. The derivative at zero is $e$, so
$e(xy)=\epsilon(x)e(y)+e(x)\epsilon(y)$. The last
assertion follows by looking at $m\ge2$. Applying $e$ inside both
algebras shows that an element of $A_+\cap\HH_+^2$ has zero
image under $e$ in $A$, hence is in $A_+^2$. The reverse
inclusion follows from $A\subseteq\HH$.
\end{proof}

By Lemma~\ref{hopf} the decomposable
difference in Lemma~\ref{spec} and \eqref{cor}, once written in terms
of integrals, uses products of algebraic-label integrals of lower
weights.

\begin{proof}[Proof of Proposition~\ref{upper}]
We explain the passage from framed objects to the chosen branches.
For each fixed weight we need a multiplicative evaluation on only
finitely many framed objects.
On the tensor subcategory generated by the finitely many Hodge
objects in the equality just obtained, take a rational tensor
splitting $s_{\B}$ of the Betti weight filtration inducing the
identity on the graded pieces. A Levi lift of the weight torus gives
such a splitting \cite[\S\S25.48--25.49]{Milne}. Include the Tate
line so that the quotient by the unipotent radical is the full
weight torus. The framed Hopf
algebra of this full subcategory closed under subquotients injects
into $\HH$ by Tannaka duality \cite[Proposition~2.21]{DM}.

For a Hodge--Tate structure $V$, the subspace
$F^j_{\mathrm{Hod}}V_\C\cap W_{2j}^{\rm Hod}V_\C$ maps isomorphically
to $\gr_{2j}^W V_\C$ by the types of its graded pieces. The
inverses give a canonical tensor splitting $s_F$ over $\C$. On
a frame $(V;v,f)$ evaluate by $f(s_{\B}^{-1}s_F v)$.
Both splittings respect morphisms and tensor products. The value
therefore respects the equivalence of frames and multiplication.
The evaluation depends on $s_{\B}$, as does a choice of
logarithm \cite[Example~2.2]{Rud}.
For a length-$j$ word the resulting entry is $(2\pi i)^{-j}$
times its integral against a rational Betti functional taking the
constant function to one. Indeed the graded frame uses the normalized
residues $\dd t/(2\pi i(t-a))$, the Hodge lift is the iterated
integral, and the bottom frame is extended by the rational splitting
\cite[\S\S2.9--2.12 and 3.11--3.13]{DG}, \cite[\S2.3]{Rud}.
The functional is a rational linear combination of path evaluations
with coefficients summing to one. Indeed path evaluations span
the dual of the space of Betti functions through length $j$
\cite[Proposition~3.4 and \S3.12]{DG}. The spanning assertion extends to
tangential endpoints, since composing with fixed paths to
ordinary points identifies the filtered path spaces.

We record the effect of changing a path, also for use in
Appendix~\ref{analytic}. A loop at the source is a product of
conjugates of small circles about finite punctures. The factors of the
loop have series $g^{-1}\exp(\pm2\pi i e_a)g$, where $g$ transports
to a tangent at $a$ and $e_a$ is the residue letter there.
A change of tangent inserts $\exp(\ell e_a)$ at that endpoint,
where $\ell$ is a logarithm of the ratio of tangent scalars in
the order of transport. In the difference between the two path
series, expand the product by subtracting one factor at a time.
Each summand contains an exponential minus its constant term,
which uses at least one letter. Thus for a word of
length $j$ and depth $s$ the difference is a polynomial over $L$
in coefficients of length $<j$ whose depths sum to at most $s$
in each product. Inversion reverses a word of length $l$ with
sign $(-1)^l$ by reversal of the integration simplex,
so the same bounds hold for $g^{-1}$. In particular the difference
belongs to $W_{j-1}$.

For each lower-weight integral in a cut, translation moves the starting
point to zero. At an ordinary starting point the original forms are
regular. Removing the point as an extra puncture, using a unit tangent
and moving the path interior off the point leaves the integral
unchanged. The translated integral therefore belongs to the
corresponding weight field.

After evaluation and multiplication by $(2\pi i)^n$, every product
lies in $W_{n-1}$ and every weight-$n$ term agrees with its chosen
branch modulo $W_{n-1}$.
\end{proof}

Induction from $W_1=L$ now gives $W_n\subseteq
F_{\lfloor n/2\rfloor}$ for all $n\ge1$.

\subsection{The choice of poles and the coefficient fields}

\begin{definition}[Several lists of poles]\label{list}
A list consists of $b$, a finite or countable set $A$ of poles,
and the distinguished poles $p(I)$ as in Section~\ref{polecor}.
For finitely or countably many lists the independence requirement
on \eqref{val} applies to all unordered pairs in all lists together.
The same set $\Lambda$ of primes serves for every list.
\end{definition}

To prove Theorem~\ref{together} we vary the values attached to
distinct rational poles while fixing the ordinary, cyclotomic
and two-pole families. The following fields let us separate these families in
Section~\ref{combine}. The field $U_r$ also accounts for paths
that use only a subset of the poles in Corollary~\ref{perms}.

\begin{notation}[Additional coefficient fields]\label{additional}
All the following fields are generated over $L$. A standard
cyclotomic path of level $m$ goes from $\tang$ to the tangent $-1$
at one on $\Gm\setminus\mu_m$, where $\mu_m$ denotes the $m$th
roots of unity. We allow all path classes.
\begin{itemize}
\item $F_{\mathrm{one}}$ uses all coefficients on curves $Y_S$ with $|S|\le1$,
in all depths and weights. The field $F_{\mathrm{one}}$ contains all ordinary multiple
zeta values by Lemma~\ref{words}.
\item $C_j$ uses standard cyclotomic paths at every level through
depth $j$ in all weights. $T(\Lambda)$ uses these paths in all
depths and weights at levels divisible by no prime of $\Lambda$.
\item The finite positions of a path are zero, its nonzero punctures
and its endpoint. The field $U_r$ uses all paths whose finite
positions lie in $\{0,b\}$ together with at most $r$ poles of a
single list, allowing all lists, weights and depths.
\item $J_\Lambda$ uses paths for which the vectors $\nu(x)$ span a
space of dimension at most two as $x$ runs over all nonzero
differences of finite positions and all tangent scalars.
\end{itemize}
\end{notation}

\begin{theorem}[All orders with prescribed first pole]\label{orderedthm}
Assume \textup{(M)}, \textup{(Z)} and \eqref{val}.
Let $r\ge0$ and $N\ge2$. For each subset $I$ in Definition~\ref{list}
of size $d>r$, take every order starting with $p(I)$ and every
positive composition $\bs$ of $n\ge\max(2d,N)$ into $d$ parts.
All the resulting values $R_{\bs}(b;\ba)$ together are
algebraically independent over
\[
 F_rW_{N-1} C_{N-1} T(\Lambda) U_r .
\]
For $r\ge1$ one may further adjoin $F_{\mathrm{one}}J_\Lambda$.
\end{theorem}

\subsection{The action of valuations on path series}
Only finitely many positions occur in a putative relation. Divide
each list by its own $b$. Scaling preserves the logarithmic forms
after relabeling the poles. The change of source tangent multiplies
a path on the right by an exponential in $X$, which does not
affect \eqref{code}. In $U_r$ we may use unit tangents after scaling.
Changes of tangent use only products of shorter coefficients on
the same positions and logarithms in $L$, by the local exponential
formula of Section~\ref{action}. Thus we take $b=1$ below and
use $a_i$ for the scaled poles.

A rational functional $\lambda$ on $E^\times\otimes_\Z\Q$ gives a
degree-one element of $\uu$. The degree-one abelianization is dual
to the Kummer extension space, and there are no degree-one
commutators \cite[\S1.7, (2.1.3) and (A.13.1)]{DG}. With finitely
many places inverted we restrict to the corresponding unit space.
Normalize the sign by translation of the Kummer logarithm.
For a path to $c$ the linear term in \eqref{lie} is
\begin{equation}\label{kummer}
 b_c(\lambda)=\lambda(c)X+
       \sum_{a\in S}\bigl(\lambda(c-a)-\lambda(a)\bigr)Y_a .
\end{equation}
Replace a vanishing difference by the tangent scalar at that point.
The projections to $\Gm$ given by $t$ and $t-a$ have endpoint ratios
$c$ and $(c-a)/(-a)$, with the indicated tangent rule
\cite[\S4.8 and \S5.4]{DG}. A sign inside $\lambda$ is immaterial.

Retain all poles needed in the relation, including those from
$U_r$, and all differences in each resulting finite list.
The vectors in \eqref{val} have finite support. On the union of
these supports the matrix with these vectors as columns has full
column rank, so a rational left inverse gives linear combinations
of the $v_\ell$ dual to all the retained differences at once.
Use the same combinations on $E$. In one list denote
by $H_i$ the direction dual to $a_i$ and by $T_{ij}$ that dual
to $|a_i-a_j|$, allowing $a_*=1$ in the latter notation.
Write $Y_i=Y_{a_i}$ within this list. Define $H_*$ to be minus
the sum of all the $H_i$ and all the $T_{ij}$ for this finite list,
including pairs with $*$ and counting each pair once.

On the path to one, $L_{T_{*i}}=M_{Y_i}$. Formula~\eqref{kummer}
gives $b_1(H_*)=0$ and $b_{a_i}(H_*)=-X+Y_i$. Thus $L_{H_*}$
is the inner derivation $[X,-]$. It follows that
\begin{equation}\label{blockP}
 P_i=[H_*,T_{*i}]\quad\text{acts by}\quad M_{[X,Y_i]} .
\end{equation}
For two distinct poles put $Q_{ij}=[H_i,T_{ij}]$. The operator
$L_{T_{ij}}$ is a derivation sending $Y_i$ to $[Y_i,Y_j]$ and
$Y_j$ to $[Y_j,Y_i]$. The part of $L_{H_i}$ preserving depth is
the derivation sending $Y_i$ to $[Y_i,X]$ and killing all other
generators. By Jacobi the part of $L_{Q_{ij}}$ increasing depth
by exactly one is a derivation with
\begin{equation}\label{insert}
  Y_i\longmapsto [[Y_i,X],Y_j]-[[Y_i,Y_j],X]
       =[Y_i,[X,Y_j]] .
\end{equation}
The derivation vanishes on generators outside $\{Y_i,Y_j\}$. The
insertion step uses polynomials containing $Y_i$ and lacking $Y_j$. All
omitted
terms of $L_{Q_{ij}}$ increase depth by at least two.

\subsection{Prescribing every coefficient with a given first pole}
We now work in the free associative algebra over $\Z$ on $X$ and
the distinct letters $Y_i$ indexed by a finite set $I$. Put
$E_i(h)=(\ad X)^hY_i$, where $(\ad X)f=[X,f]$.
In a product of operators, the depth increases add. A commutator
of multipliers is multiplication by a commutator. For a derivation
$\delta$ we have $[\delta,M_f]=M_{\delta f}$. Hence
\eqref{blockP} and \eqref{insert} give the following operations on
the terms of smallest possible depth.

\begin{lemma}[Multilinear brackets]\label{span}
Start on singletons with $E_i(1)$. Take brackets on disjoint
sets of indices, or insert a fresh index $j$ at an existing $i$
by applying the derivation $Y_i\mapsto[Y_i,E_j(1)]$ which kills
the other present generators. After reaching $d=|I|$ indices,
allow $s-d$ further operations for $s\ge d$, each applying the
derivation $Y_i\mapsto[X,Y_i]$ at a chosen $i$, zero on other
generators. The integral span contains every bracketing of
\[
  \bigl(E_i(h_i)\bigr)_{i\in I},\qquad h_i\ge0,\quad\sum_i h_i=s,
\]
with each index used once.
\end{lemma}
\begin{proof}
First take $s=d$. Induct on $d$ and, at fixed $d$, descend on the
number of positive $h_i$. Full support forces every $h_i=1$ and
requires only brackets. The singleton case needs no brackets.

Otherwise split the inputs into two classes according as $h_i=0$
or $h_i>0$. Every bracketing is an integral sum of bracketings
in which some two inputs of different classes are bracketed directly.
To see this, work first with formal inputs. Modulo the ideal generated
by all such mixed pairs the two generated Lie subalgebras commute
by Jacobi. Every mixed bracketing therefore lies in the ideal.
The multilinear part of the ideal is spanned by iterated brackets containing
one mixed pair, as required.

Orient that pair as $[Y_i,E_j(h)]$ with $h>0$, up to sign.
Collapsing the pair to $E_i(h-1)$ removes $j$. Both the sum of the
exponents and the number of indices decrease by one. Apply the
induction hypothesis and insert $j$ at $i$. Only the collapsed
input changes, to
\[
 (\ad X)^{h-1}[Y_i,E_j(1)]
   =\sum_{a=0}^{h-1}\binom{h-1}{a}[E_i(a),E_j(h-a)].
\]
At $a=0$ the required pair occurs with coefficient one. Every other term
has one more positive exponent and belongs to the span by descending
induction. Subtraction gives the required term for $s=d$.
For $s>d$, decrease the exponents to nonnegative integers of
sum $d$. Each final derivation raises only its own exponent by
one, restoring the original list.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{orderedthm}]
Fix $d,n$ and a subset $I$ of size $d$. We first compute the
rank for $I$, then separate the subsets and check the coefficient
fields.

\noindent\textbf{Step 1. Prescribe the selected words.}
Implement Lemma~\ref{span} with $s=n-d$ using $P_i$ on singletons,
$D\mapsto[Q_{ij},D]$ for insertion and $D\mapsto[-H_i,D]$ for the
final derivations. The resulting directions have $d$ intact
degree-two brackets and $n-2d$ further degree-one factors. By
\eqref{depth} their depth-$d$ motion on $1$ uses only the terms
retained in the lemma.

For each order $i_1,\ldots,i_d$ starting with the distinguished
index, use the left-nested bracket on $E_{i_j}(h_{i_j})$ in that
order. Among words whose first nonzero letter is $Y_{i_1}$ only
the forward product survives. A reversed multiplication at any
stage puts another nonzero letter first, and later stages cannot
restore $Y_{i_1}$ to the front. With $X$ the least letter, the
least word of the forward product is
\[
 X^{h_{i_1}}Y_{i_1}\cdots X^{h_{i_d}}Y_{i_d}
\]
with coefficient one. Every other term shortens the first changed
run of $X$'s. Restrict to words ending in a nonzero letter. We get
a unit triangular matrix for each order, with different orders
in separate blocks. The rank for the subset is
\[
 (d-1)!\binom{n-1}{d-1}.
\]
The weak compositions of $n-d$ give the indices in \eqref{code}
by adding one to each part. For a finite selection of rows take
the columns with the same indices. The resulting submatrix is
again unit triangular.

\smallskip
\noindent\textbf{Step 2. Separate the subsets of poles.}
Every index occurs in a factor $T_{*i}$ or $T_{ij}$. The
singleton operation contains $T_{*i}$, and every new index $j$
enters through a bracket containing $T_{ij}$. Subsequent brackets
retain these factors in every Lie monomial.
If any selected index is absent, that factor vanishes on the
entire path module by \eqref{kummer}, even when the remaining
positions are used in different roles as poles or endpoints.
The direction thus vanishes on every other subset of the same size, on all
other lists, and on $U_r$ when $d>r$.

\smallskip
\noindent\textbf{Step 3. Fix the remaining coefficient fields.}
On a standard cyclotomic path the $X$ components in \eqref{kummer}
vanish since all nonzero positions are roots of unity.
Every degree-one factor raises depth by at least one.
Expanding all $n$ factors thus fixes the coefficients through
depth $n-1$. At levels prime to $\ell$, distinct roots have
distinct reductions at $\ell$ by separability. Therefore the
chosen degree-one directions vanish on the modules defining
$T(\Lambda)$.

On a one-pole module all degree-one derivations are multiples
of $Y\mapsto[Y,X]$ and commute. The degree-two brackets therefore act by
left multiplication by multiples of $[X,Y]$. Such multipliers commute.
For $d\ge2$ the bracket of the $d$ blocks is consequently zero
there, as are all subsequent brackets with it. For zero poles
all multipliers are in $X$ alone. On a configuration defining
$J_\Lambda$, the degree-one operators used span dimension at most
two by \eqref{kummer}, so their pairwise brackets span at most
one dimension. The degree-two blocks again commute.
Lemma~\ref{criterion} now applies, using Lemma~\ref{words} for
the factor $(-1)^d$.
\end{proof}

Corollary~\ref{perms} counts the values obtained by allowing every
order of the poles. The proof uses the shuffle identity from
Section~\ref{action}.

\subsection{Dense rational arguments in every depth}
The joint construction uses the following set of primes.
\begin{equation}\label{lambda}
 \Lambda=\{\ell>2\mid \ell\text{ prime},\ \ell\equiv2\bmod3\}.
\end{equation}
The set $\Lambda$ is infinite. For the product $P$ of any proposed finite
list, some prime factor of $6P-1$ is congruent to two modulo three
and does not divide $6P$.

\begin{construction}[Dense rational poles]\label{dense}
Take $b=1$. Enumerate a countable basis of bounded open intervals in
$(1,\infty)$ and choose a rational pole in each successive interval.
At any stage let $V$ consist of $0,1$ and the earlier poles.
For each $v\in V$ pick a distinct prime $\ell_v\in\Lambda$
dividing no numerator or denominator of an old nonzero difference.
Put $P=\prod_v\ell_v$ and choose a large positive integer
$D\equiv1\bmod P$. Require $m\equiv Dv\bmod\ell_v$ for each $v$.
The denominators of the $v$ are units at all these primes.
By the Chinese remainder theorem the possible $m/D$ have spacing
$P/D$. Choose $D$ large enough to put such a pole in the interval.
The pole differs from every $v\in V$, since for $w\ne v$ in $V$
$m/D$ reduces to $w$, distinct from $v$, at $\ell_w$.
\end{construction}

\begin{proof}[Proof of Theorem~\ref{sharp}]\leavevmode\phantomsection\label{proofsharp}
At $\ell_v$ the difference $m/D-v$ has positive valuation.
Every other nonzero difference between the positions chosen so
far has valuation zero at $\ell_v$. In any finite
relation among the vectors in \eqref{val}, consider the last
pole used. The coordinates at its chosen primes force all its
coefficients to be zero. Descending in the construction proves
\eqref{val}. We choose the least pole first in each subset and
keep the increasing order. The map
\[
 (a_1,\ldots,a_d)\longmapsto(1/a_1,a_1/a_2,\ldots,a_{d-1}/a_d)
\]
is a homeomorphism from $1<a_1<\cdots<a_d$ onto $(0,1)^d$,
with inverse $a_j=(z_1\cdots z_j)^{-1}$. Increasing tuples of
poles from Construction~\ref{dense} are dense in its domain.
The images of the increasing tuples form $\mathcal D_d$ for every $d$.
Theorem~\ref{orderedthm} with $r=d-1$ and $N=n$ gives independence for
$n\ge2d$.
Below $2d$ we have $W_{2d-1}\subseteq F_{d-1}$ by
Proposition~\ref{upper} and induction from $W_1=L$. The inclusion gives
rank zero. From $2d$ onwards the independent family gives the
lower bound. The algebraic labels, tangents and words are
countable. For fixed endpoints the path classes are countable
because the fundamental group of a punctured line is finitely
generated. Countability gives the matching upper bound.
\end{proof}

\section{Two fixed poles for each prime}\label{binary}

The preceding proof uses a different pole at each position. We now allow
repetitions, keeping only two nonzero
poles for an arbitrarily large depth.

\begin{definition}[Lyndon words]\label{lyndon}
A nonempty word in a totally ordered alphabet is Lyndon if it is strictly
smaller in lexicographic order than every nonempty proper suffix,
with a proper prefix preceding its extension. We use its standard
bracketing. A single letter represents itself. In a longer word
split off the longest proper Lyndon suffix and bracket the
two factors recursively. Call two letters siblings when the
bracketing pairs them directly.
\end{definition}
In a split $w=uv$, both $u$ and $v$ are Lyndon and $uv<vu$.
Thus the least associative word in the bracket expansion is $w$
with coefficient one, by induction. See \cite[\S5.1]{Reut} and
\cite[\S\S2.1--2.2]{D}.

The set $\mathcal S=\{p\text{ prime}\mid p\equiv1\bmod3\}$ is infinite.
For $t$ a multiple of three and of any proposed finite
list, a prime factor of $t^2+t+1$ is new and $t$ has order three
modulo that prime. For $p\in\mathcal S$ use the alphabet $U<V$,
with $a_U=4$, $a_V=p+1$, and put
\begin{equation}\label{twopole}
 P(p,w,\bs)=\sum_{m_1>\cdots>m_d\ge1}
 \prod_{j=1}^d \frac{a_{c_j}^{-(m_j-m_{j+1})}}{m_j^{s_j}},
 \qquad w=c_1\cdots c_d,\quad m_{d+1}=0 .
\end{equation}
The arguments of \eqref{series} are
$1/a_{c_1},a_{c_1}/a_{c_2},\ldots,a_{c_{d-1}}/a_{c_d}$.
Some ratios can exceed one. The successive products are at most
$1/4$, so summing over positive gaps gives absolute convergence.

Let $F_{\mathrm{unit}}$ be generated over $L$ by all path coefficients whose finite
marked positions have pairwise nonzero differences that are units
at the chosen valuations above every $p\in\mathcal S$. Require the
same of all tangent scalars. Include zero among the
positions and ignore repeated positions.

\begin{theorem}[Independent values with two prescribed poles]\label{twothm}
Assume \textup{(M)} and \textup{(Z)}. Take every $p\in\mathcal S$
and every binary Lyndon word $w$ of length $d\ge2$.
The \emph{marked pair} is the leftmost pair of sibling leaves
in the standard bracketing and reads $UV$. All indices satisfy
$s_j\ge2$. When $p+1$ is a power of two, the index on the marked
$V$ must equal two. For $r\ge1$ and $N\ge2$ the values
\eqref{twopole} with $d>r$ and $|\bs|\ge N$ are jointly
algebraically independent over $F_{\mathrm{one}}F_r W_{N-1} C_{N-1}F_{\mathrm{unit}}$.
\end{theorem}
\begin{proof}
Write $u_\ell$ for the degree-one direction given by $v_\ell$,
and use the path to one with the two specified poles. Denote the
nonzero letters themselves by $U,V$. By \eqref{kummer},
\[
 L_{u_3}=M_U,\qquad L_{u_p}=M_V .
\]
Indeed the endpoint differences are $3,p$, while $4,p+1,p-3$ are
units at both three and $p$. Define
\[
 t_U=[u_3,u_2],\qquad t_V=[u_p,u_2],\qquad B_\ell(D)=[D,u_\ell].
\]
The commutator with a multiplier satisfies
\[
 [M_f,M_b+\delta]=M_{[f,b]-\delta f}.
\]
Since the endpoint is one, $b$ has no $X$ term. In lowest depth the
effect of $B_\ell$ on a pure multiplier is therefore the derivation
\begin{equation}\label{add}
 T_\ell(X)=0,\qquad T_\ell(c)=v_\ell(a_c)[X,c]\qquad(c=U,V).
\end{equation}
In particular $t_U,t_V$ act by pure multiplication with depth-one
parts $2[X,U]$ and $h[X,V]$, respectively, where $h=v_2(p+1)>0$.

Every binary Lyndon word of length at least two uses both letters.
A pair of sibling leaves exists and forms a length-two Lyndon
factor, necessarily $UV$. Let $i,i+1$ be the marked positions.
Set $r_j=s_j-2$. In the standard bracketing replace each unmarked
leaf by $B_2^{r_j}(t_{c_j})$. For the marked pair use
\begin{equation}\label{marked}
 B_2^{r_i} B_\ell^{r_{i+1}}([t_U,t_V]),
\end{equation}
where $\ell$ is an odd prime dividing $p+1$ if $r_{i+1}>0$.
Omit the inner operation for $r_{i+1}=0$.

The reason for marking the pair is that the intact bracket
$[t_U,t_V]$ kills every one-pole module, as in the proof of
Theorem~\ref{orderedthm}. Every further bracket preserves the vanishing.
There are $d$ degree-two blocks and $|\bs|-2d$
additional degree-one factors. The intact blocks give the required
depth increase by \eqref{depth}. Expanding into $|\bs|$ degree-one
factors gives the vanishing through cyclotomic depth $|\bs|-1$.
By \eqref{kummer}, $u_p$ acts by zero on every path module
satisfying the unit conditions defining $F_{\mathrm{unit}}$. It also acts by zero
on the module of each earlier prime $q<p$, since all positive
differences among $0,1,4,q+1$ are less than $p$. The full bracket
contains $u_p$, so it vanishes on all these modules. Since its
degree is $|\bs|\ge2$, the bracket also fixes $L$ and thus fixes $F_{\mathrm{unit}}$.

Project to depth $d$. Order monomials first by their color words, ignoring $X$, then
lexicographically with $X<U<V$ within each color order.
The operations \eqref{add} preserve the color order. By the Lyndon
factorization the least color order is $w$, and only the forward
product at each split contributes there. The decorations preserve the
color order because the two children of each split have fixed lengths in
colors. For an unmarked leaf the least word is $X^{s_j-1}c_j$
with nonzero coefficient. In \eqref{marked} the inner operation
acts only on $V$. In order $UV$ the least term puts all subsequent
applications of $T_2$ on the $U$, taking the initial $X$ at every
adjoint. The coefficient of the least term is
\[
 2h\,2^{r_i}v_\ell(p+1)^{r_{i+1}},
\]
where the last factor is one when the inner operation is omitted.
Indeed any other choice shortens the initial run or the run
before $V$. Thus the least full word is precisely
$X^{s_1-1}c_1\cdots X^{s_d-1}c_d$ with nonzero coefficient.
Sorting by weight, depth, prime, color order and word gives a
triangular matrix. Apply Lemma~\ref{criterion}.
\end{proof}

For $e\ge0$, $w=U^{d-1}V$ and $\bs=(e+2,\rep{2}{d-1})$ the coefficient just
computed is $2^{d-1+e}v_2(p+1)$ and the value is \eqref{prime}
with $n=2d+e$.

\section{Ordinary and cyclotomic specializations}\label{zeta}

We now construct directions in degrees greater than one directly.
For $l\ge1$ write $\uu^{(l)}$ for the graded Lie algebra of the unipotent
radical for $\MT(\OO_{\Q(\mu_l)}[1/l])$, with $\MT(\Z)$ at $l=1$.
Here $\OO_E$ denotes the ring of integers of $E$ and the category
with the indicated ring as base restricts ramification to the
inverted primes. The path torsors on $Y_{\mu_l}$ between
tangents with root-of-unity scalars at zero and the roots of
unity are defined in this category \cite[\S5.3]{DG}. Level one contains
the ordinary interval, and level two contains the interval with poles
$1,-1$.
Take the ambient field to contain $\xi=\exp(\pi i/4)$. Then
\begin{equation}\label{quot}
 \uu\longrightarrow\uu^{(8)}\longrightarrow\uu^{(1)}
\end{equation}
consists of surjections in each degree. Indeed change of number field is
fully faithful and its image is closed under subobjects
\cite[\S2.16]{DG}. Restricting allowed ramification has the same
properties by \cite[\S\S1.7--1.9]{DG}. Apply
\cite[Proposition~2.21]{DM} and the compatible grading tori.
All lifts below can be made in a single ambient Lie algebra for
each finite relation.

\subsection{The ordinary path and its first letters}
Take $Y=Y_1$ on the ordinary path from $\tang$ to the tangent $-1$
at one. A homogeneous direction is determined on this module by
its multiplier $f$. In fact the conjugation on $Y$ uses this same
path, since transport between tangents at one fixes local inertia.
By \eqref{lie} the commutator of two directions has multiplier
given by the \emph{Ihara bracket}
\begin{equation}\label{ihara}
 \{f,g\}=[f,g]+\partial_f g-\partial_g f,\qquad
 \partial_f X=0,\quad\partial_f Y=[Y,f],
\end{equation}
where $\partial_f$ is a derivation. See \cite[(3.4.4)--(3.4.5)]{D}.
For each odd $l\ge3$ choose a homogeneous lift $\sigma_l$ in $\uu$
whose motion in depth one is
$E_l=(\ad X)^{l-1}Y$. Such a normalization is possible by
\eqref{quot} and \cite[\S3.11, case $N=1$]{D}.
For a bracket of $d$ such lifts only their depth-one parts
contribute in depth $d$, since \eqref{ihara} adds depths.

\begin{lemma}[Longest initial run]\label{run}
Let every word of two polynomials $f,g$ contain $Y$. Suppose the
largest initial runs of $X$ have positive lengths $a,b$ respectively,
and the sums of terms at those runs are $X^a U$ and $X^b V$.
The initial run in $\{f,g\}$ has length at most $a+b$.
The terms at this bound sum to
\begin{equation}\label{leading}
 X^{a+b}[V,U].
\end{equation}
\end{lemma}
\begin{proof}
The products start with at most $\max(a,b)$ copies of $X$.
Only substitution at the first $Y$ can increase the run. To reach
$a+b$ one must insert the other word before that $Y$.
The terms of $\partial_f g$ and $-\partial_g f$ there are
$-X^{a+b}UV$ and $X^{a+b}VU$, respectively.
\end{proof}

\begin{example}[The ordinary indices of Theorem~\ref{together}]\label{basicihara}
Start with $D_{m,0}=E_m$ and set $D_{m,j+1}=\{D_{m,j},E_3\}$,
where $m\ge5$ is odd. At the first step \eqref{leading} is zero
since the two tails are $Y$. The next tails of $E_m$ and $E_3$
are $-(m-1)YX$ and $-2YX$. The same two substitutions at run $m$
give
\[
 [Y,-(m-1)YX]+[-2YX,Y]=-(m-3)Y[Y,X].
\]
Further steps apply \eqref{leading} without cancellation.
Using $[Y,YQ]=Y[Y,Q]$, the part of $D_{m,j}$ at its longest
initial run for $j\ge1$ is
\[
 -(m-3)X^{m+2j-2}Y(\ad Y)^jX .
\]
The coefficient of $X^{m+2j-2}YXY^j$ in $D_{m,j}$ is
$(-1)^{j-1}(m-3)$ by the binomial theorem. With $j=d-1$ this
is the word of \eqref{ordinary}.
\end{example}

\subsection{Alternating polynomials in depth two}
We use the depth-two Ihara formula and the surjectivity in
\cite[Example~6.9 and (7.8)]{Brown}. We include a polynomial proof
to identify the particular leading words needed in higher depth.
For a homogeneous depth-two polynomial encode the gaps by
\[
 X^{u_0}YX^{u_1}YX^{u_2}
  \longmapsto x_0^{u_0}x_1^{u_1}x_2^{u_2}.
\]
Write $A=x_0-x_1$, $B=x_1-x_2$, $C=x_2-x_0$ and put
\[
 p=AB+BC+CA,\qquad q=ABC,\qquad
 \Delta=(A-B)(B-C)(C-A).
\]
Here an alternating polynomial changes sign under each transposition
of $A,B,C$ on the plane $A+B+C=0$.

\begin{lemma}[All alternating polynomials]\label{alternants}
For even $n\ge4$ the brackets $\{E_{a+1},E_{b+1}\}$, where $a,b$
are positive even integers with $a+b=n-2$, span over $\Q$ the
alternating polynomials of degree $n-2$ on this plane. A basis is
\begin{equation}\label{altbasis}
 \Delta p^h q^{2j+1},\qquad h,j\ge0,\quad 2h+6j=n-8.
\end{equation}
For each $0\le j<\lfloor(n-2)/6\rfloor$ a linear combination of
these brackets has longest initial run $n-3-2j$, with terms there
equal to
\begin{equation}\label{depth2tail}
 X^{n-3-2j}Y(\ad X)^{2j+1}Y .
\end{equation}
\end{lemma}
\begin{proof}
The commutator contributes $A^aB^b-A^bB^a$. The term
$\partial_{E_{a+1}}E_{b+1}$ contributes
$(A+B)^b(B^a-A^a)$, since the outer adjoints multiply by
$x_0-x_2$ and the substitution is $YE_{a+1}-E_{a+1}Y$.
Subtracting the swapped term and using evenness gives
\begin{equation}\label{alt}
 A^aB^b+B^aC^b+C^aA^b-A^bB^a-B^bC^a-C^bA^a .
\end{equation}

Suppose a functional on the alternating subspace annihilates all
\eqref{alt}. Composition with signed averaging over the six permutations
gives an alternating functional $\lambda$ on
all binary forms of degree $D=n-2$ in $A,B$, with $C=-A-B$.
The functional $\lambda$ kills $A^aB^b$ for even $a,b>0$ with $a+b=D$. If either
exponent is zero, transposing the unused variables gives the same
conclusion. Thus $f(s,t)=\lambda((sA+tB)^D)$ is odd in each
variable. Transposing $B,C$ gives
\[
 f(s,t)=-f(s-t,-t)=f(s-t,t).
\]
A polynomial in $s$ over $\Q(t)$ invariant under translation by
$t$ is constant, by comparing the coefficients one degree below
the leading term. Oddness makes the constant zero. By the binomial
theorem $\lambda=0$, proving the span assertion.

Vanishing on the three reflection lines makes every alternating
polynomial divisible by $\Delta$. Averaging a lift of the symmetric
quotient over all permutations gives a symmetric polynomial in three
variables. Setting $A+B+C=0$ in the elementary symmetric expansion
leaves a polynomial in $p,q$ of odd degree, giving \eqref{altbasis}.
When $D<3$ the space is zero. The highest terms in $x_0$ of
$\Delta,p,q$ are $-2x_0^3,-x_0^2,-x_0^2B$. Thus the leading
term of \eqref{altbasis} in $x_0$ is
\[
  2(-1)^h x_0^{n-3-2j}(x_1-x_2)^{2j+1}.
\]
The exponents of $x_0$ are distinct, even after setting $x_2=0$.
This proves linear independence and gives \eqref{depth2tail}
after rescaling. Counting $j$ gives the asserted range.
\end{proof}

\subsection{Ordinary multiple zeta values with prescribed indices}
We combine the depth-two tails in \eqref{depth2tail} with the
single tail $Y$. Recall the definition of a Lyndon word in
Section~\ref{binary}.

\begin{definition}[Ordinary indices]\label{ordcode}
Use the ordered alphabet $\cdots\prec a_2\prec a_1\prec a_0\prec b$.
Assign a word in $X,Y$, a depth and a minimum weight to each letter
by the following rule.
\[
 \begin{array}{c@{\quad}ccc}
  \toprule
  \text{letter}&\text{word}&\text{depth}&\text{minimum weight}\\
  \midrule
  a_j\ (j\ge0)&YX^{2j+1}Y&2&8+6j\\
  b&Y&1&3\\
  \bottomrule
 \end{array}
\]
For a Lyndon word $w$ containing some $a_j$, concatenate the words
in the second column to form $c(w)$ and sum the last two columns
to form $d(w)$ and $m(w)$. For every $n\ge m(w)$ with
$n\equiv d(w)\bmod2$ define $Z(w,n)$ by
\[
 X^{n-|c(w)|}c(w)=X^{s_1-1}Y\cdots X^{s_d-1}Y,\qquad
 Z(w,n)=\zeta(s_1,\ldots,s_d),\qquad d=d(w).
\]
Here $|c(w)|$ is length in $X,Y$. Each letter's minimum weight
exceeds its word length, so $s_1\ge2$.
\end{definition}

For example, $w=a_j b^{d-2}$ gives
$\zeta(n-d-2j,2j+2,\rep{1}{d-2})$ for $n\ge3d+2+6j$ of the
same parity as $d$. Setting $j=0$ and $n=m+3d-3$ gives
\eqref{ordinary}.

\begin{proposition}[Ordinary families]\label{ordprop}
Assume \textup{(M)} and \textup{(Z)}. For $r\ge0$ and $N\ge2$
take all the $Z(w,n)$ of Definition~\ref{ordcode} and all odd
single zeta values $\zeta(l)$, $l\ge3$, retaining only depths
$d>r$ and weights $n\ge N$. The selected values are algebraically independent
over $F_rW_{N-1}$.
\end{proposition}
\begin{proof}
For $b$ use $\sigma_3$, whose depth-one motion has longest
initial run $X^2$ followed by $Y$. For $a_j$ take a rational
combination of brackets of two odd lifts of total weight
$l=8+6j+2t$, $t\ge0$, with leading part \eqref{depth2tail}
for $n=l$. Lemma~\ref{alternants} guarantees the required combination. Assign
all the excess $n-m(w)$ to the first occurrence of a letter
$a_j$ and use minimum weights elsewhere. Take the standard
Lyndon bracketing of these directions.

At the sum of the initial runs, namely $n-|c(w)|$,
Lemma~\ref{run} gives the ordinary Lie bracket of the tails up
to a sign. This assertion follows recursively even if an intermediate
coefficient vanishes. The bound on the run prevents any shorter
term from contributing to that sum. All the input runs are positive.

Order $X<Y$. The least word in each tail is its assigned word
with coefficient one. Every product of fixed tails has the
concatenation as its least word, since the lengths of its factors
are fixed. On permutations of the same letters the assignment
preserves lexicographic order. A longer positive $X$-run after $Y$
comes first. When $b$ competes with $a_j$ at the first discrepancy,
$b$ cannot be the last letter since the two permutations have
the same remaining multiset. The $Y$ coding $b$ is therefore followed by
$Y$, whereas the word for $a_j$ continues with $X$.
The Lyndon leading-term property \cite[(2.2.1)]{D} gives
$c(w)$ with coefficient $\pm1$. Terms with shorter initial runs
come later. Parsing the tail is unique. If the current $Y$ is
followed by $X$, read the whole $YX^{2j+1}Y$. Otherwise read $Y$.

At fixed $n,d$ the words are thus distinct and the matrix of
motions is triangular with nonzero diagonal. For single zeta
values the coefficient of $X^{l-1}Y$ in $E_l$ is one.
In every case the directions use $d$ factors of degrees at least
two with total degree $n$. Apply Lemma~\ref{criterion}.
\end{proof}

For Corollary~\ref{growth}, take $u$ copies of $a_0$ and $v$ of $b$.
The code has $d$ copies of $Y$ and $u$ internal copies of $X$,
giving first index $n-d-u+1$ and exactly $u$ subsequent twos.
The minimum weight is $8u+3v$. Every word is a power of a unique
primitive word, with exponent dividing $\gcd(u,v)$. M\"obius
inversion on the $\binom{u+v}{u}$ words gives the numerator
in \eqref{mob}. Each primitive rotation class has $u+v$ members
and one Lyndon representative \cite[\S5.1]{Reut}.

\subsection{Separating two cyclotomic families}
Order the integers $l\ge2$ by decreasing size. For colored letters
$(l,c)$ use this order first and $+\prec-$ at equal $l$. For $w=(s_j)$
and $v=((s_j,\epsilon_j))$, define
\begin{equation}\label{AB}
 A(w)=\sum\frac{i^{m_1}}{\prod_j m_j^{s_j}},\qquad
 B(v)=\sum\frac{\xi^{m_1}\prod_j\epsilon_j^{m_j-m_{j+1}}}
                         {\prod_j m_j^{s_j}},
\end{equation}
with the same summation range as in \eqref{twopole} and signs
interpreted as $\pm1$. The sums $A(w)$ and $B(v)$ are the radial series on the paths
to $i$ and $\xi$ with nonzero punctures $\{1\}$ and $\{1,-1\}$
respectively. Formula \eqref{code} gives the corresponding words. Scaling to a
path ending at one changes the initial tangent, contributing a
right factor in $X$ alone, which does not affect a word ending
in a nonzero letter. In the scaled curve one can restore all
the other eighth roots as punctures. None lies on the open
interval and the forms in these words are regular at one.
Thus the words occur on the standard level-eight path
\cite[\S\S5.4 and 5.16--5.17]{DG}.

\begin{theorem}[Ordinary and cyclotomic families]\label{cyclo}
Assume \textup{(M)} and \textup{(Z)}. For $r\ge0$, $N\ge2$,
one may adjoin the following families to the entire independent
list of Proposition~\ref{ordprop} while retaining algebraic
independence over $F_rW_{N-1}$.
\begin{itemize}
\item Take $A(w)$ for every Lyndon word containing an even entry.
\item Take $B(v)$ for every colored Lyndon word containing a minus sign.
\end{itemize}
Include words of length one. The same cutoffs $d>r$ and $n\ge N$
apply, with $d$ the word length in blocks and $n=\sum_j s_j$.
\end{theorem}
\begin{proof}
Use Deligne's projection from level eight to the curve with
punctures at $0,1,-1$ (his parameters $N=8,M=2$) in
\cite[\S\S4.2--4.6]{D}. In the resulting semidirect product the
first component translates the path to $\xi$ and the second controls
the source loops. Use the actual pole labels on the path to $\xi$.
With $E_{l,c}=(\ad X)^{l-1}Y_c$, $c=\pm1$, the two degree-$l$
classes for $l\ge2$ have depth-one pairs of the form
\begin{equation}\label{table}
 (c_l E_{l,+},S_l),\qquad (c_l E_{l,-},S_l),\qquad
 c_l=\begin{cases}1&l\text{ even},\\1-2^{l-1}&l\text{ odd}.\end{cases}
\end{equation}
We verify the projection and normalization for $N=8,M=2$ in
\cite[Lemma~4.3 and Table~4.8]{D}.
Before multiplication of labels by $\xi$ the first component
uses the coefficients at $\xi^{-1},-\xi^{-1}$, and the second
uses those at $1,-1$. Write $x_\eta$ for a depth-one coefficient
at $\eta\in\mu_8$ and $u=2^{l-1}$. The distribution relation
\cite[(3.10.5)]{D} gives
\[
 x_{\eta^{-1}}=(-1)^{l-1}x_\eta,\qquad
 x_\epsilon=u\sum_{\eta^2=\epsilon}x_\eta\quad(\epsilon\in\mu_4).
\]
Thus $S_l=0$ in even degree. In odd degree either choice
$(c_l,0)$ or $(0,c_l)$ on the first two labels gives
$x_i=x_{-i}=u c_l$, $x_{-1}=2u^2c_l$ and
$(1-u)x_1=u x_{-1}$. Since $c_l=1-u$, we obtain
$S_l=2u^2c_l E_{l,-}+2u^3 E_{l,+}$ in both cases.
In particular the two second components agree and are even.

Choose homogeneous ambient lifts $g_{l,+}$ of the first class and
$g_{l,-}$ of the second minus the first. Every minus lift and every
even plus lift can be made zero on the full ordinary path.
Indeed their images in $(\uu^{(1)})^{\ab}$ vanish. In odd degree this
follows by projecting the second component to the puncture one,
which detects the level-one abelianization by \cite[\S3.11]{D}.
In even degree this abelianization is zero. Subtract a homogeneous
lift of the unwanted image in $[\uu^{(1)},\uu^{(1)}]$ from $[\uu,\uu]$,
using \eqref{quot}. The correction leaves \eqref{table} unchanged at
depth one. Indeed degree one has no pure $X$ term on these paths by
\eqref{kummer}, since the nonzero positions are roots of unity.
Together with \eqref{depth} this makes every commutator raise
depth by at least two.

Use the Lyndon brackets on these lifts, taking plus labels for
uncolored words. Each selected bracket kills the ordinary path.
At depth $d$ only the depth-one components of the $d$ factors
matter. By the integral semidirect law of \cite[\S4.5 and
(4.10.1)--(4.10.3)]{D}, reduction modulo two leaves the ordinary
bracket in the first component on the letters
\begin{equation}\label{diff}
 E_{l,+},\qquad E_{l,-}-E_{l,+}.
\end{equation}
We reduce only this leading component. With $X<Y_+<Y_-$ the
least term of $E_{l,c}$ is $X^{l-1}Y_c$ with coefficient one.
The codes are prefix-free and preserve order. Thus on unmodified
letters $E_{l,c}$ the Lyndon bracket has least word the concatenated
code with coefficient one. Homogeneity fixes the word length in each factor at each split.

To retain the Gaussian values, use the exact identity
\begin{equation}\label{distribution}
 2^{d-n}A(w)=\sum_{\epsilon_1,\ldots,\epsilon_d=\pm1}
                     B((s_j,\epsilon_j)_j).
\end{equation}
Summing forces all the gaps to be even, hence every $m_j$ to be
even, proving the formula. Replacing the numerical target by this
sum before taking the orbit avoids any division in reduction
modulo two. The sum pairs a bracket with the word obtained by
identifying $Y_+$ and $Y_-$. Thus in \eqref{diff} every minus
column gives zero on these rows and the plus columns give an
ordinary triangular Lyndon matrix modulo two. Conversely the
plus columns are zero modulo two on the selected colored rows.
In the remaining block, expansion of the differences in \eqref{diff}
can only decrease the number of minus letters. At unchanged count
we recover the unmodified Lyndon matrix. Order by that count and
then lexicographically. The same triangular argument works for
each matching selection of rows and columns. Hence every such
determinant is odd for the
rescaled rows, proving invertibility over $\Q$.

Each direction has $d$ factors of degrees at least two with total
degree $n$. At each fixed depth and weight put the ordinary rows
first. The cyclotomic directions vanish on the ordinary rows. The preceding
calculation and Proposition~\ref{ordprop} give the two invertible
diagonal blocks required by Lemma~\ref{criterion}.
\end{proof}
\section{Joint independence and logarithms}\label{combine}

\begin{theorem}[The combined families]\label{full}
Assume \textup{(M)} and \textup{(Z)}. Use the list of
Construction~\ref{dense} with \eqref{lambda} and choose the least
pole first in each subset. For $r\ge0$, $N\ge2$ the union of the
families in Theorems~\ref{orderedthm}, \ref{twothm} and~\ref{cyclo},
restricted to $d>r$ and $n\ge N$, is algebraically independent
over $F_rW_{N-1}$. The family in Theorem~\ref{twothm} starts in
depth two, including when $r=0$.
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{together} and~\ref{full}]\leavevmode\phantomsection\label{prooftogether}
First identify the special cases in Theorem~\ref{together}.
The ordinary entries were identified after Definition~\ref{ordcode},
the two-pole entries after Theorem~\ref{twothm}, and the increasing
orders in the proof of Theorem~\ref{sharp}.
The uncolored word $(q,\rep{2}{d-1})$ for $q\ge3$ is Lyndon and
contains a two when $d\ge2$. The colored word with indices all two
and signs $+,-,\ldots,-$ is Lyndon, and the product of its signs
in \eqref{AB} gives $(-1)^{m_2}$. The two words give \eqref{roots}.

For $r\ge1$ we adjoin the ordinary and cyclotomic values first,
then the two-pole values, and finally the values from ordered
lists of distinct poles. At each stage the coefficient field
must contain the preceding families.

Let $T_6$ be generated over $L$ by the standard cyclotomic paths
of all levels with prime divisors among two and three, in
unrestricted depth and weight. Then $T_6\subseteq F_{\mathrm{unit}}\cap J_\Lambda$
by good reduction of these roots of unity at all the indicated
primes. Every value \eqref{twopole} belongs to $J_\Lambda$.
Indeed among the positive differences of $0,1,4,p+1$ only $p+1$
and $p-3$ can have nonzero valuation vectors on $\Lambda$.

For $r\ge1$ put $K=F_{\mathrm{one}}F_rW_{N-1} C_{N-1}T_6$.
Theorem~\ref{twothm} gives independence of the two-pole family
over $K$. Theorem~\ref{orderedthm} gives independence of the
ordered family even over $K$ with all these two-pole values
adjoined. Hence the two rational families together are independent
over $K$. The field $K$ contains the entire ordinary and cyclotomic
families, which are independent with the stated cutoffs over
$F_rW_{N-1}$ by Theorem~\ref{cyclo}.

For $r=0$ use Theorem~\ref{orderedthm} in depth one with the whole
level-eight field fixed. Together with Theorem~\ref{cyclo} this
settles all the depth-one rows over $F_0W_{N-1}$. All depth-one rows lie
in $F_1$, so the case $r=1$ covers the remaining rows.
In each step we used transitivity of algebraic independence,
viewing a polynomial as a polynomial in the last variables with
coefficients in the earlier ones.
\end{proof}

\subsection{Adjoining logarithms as independent variables}
The coefficient field $L$ already contains all logarithms of
nonzero algebraic numbers. To make logarithms themselves part
of an independent family, we work over $k$.

\begin{lemma}[Independent logarithms]\label{logs}
Let the nonzero algebraic numbers $\alpha_i$ be multiplicatively independent modulo roots of
unity. Then $\pi$ and one logarithm of each $\alpha_i$ are jointly
algebraically independent over $k$.
\end{lemma}
\begin{proof}
Choose finitely many logarithms $\ell_j$ with $\exp(\ell_j)=\alpha_j$.
Clear denominators in a rational linear relation among $2\pi i$
and the $\ell_j$. Exponentiation gives $\prod_j\alpha_j^{m_j}=1$,
so all the integer coefficients $m_j$ of the $\ell_j$ vanish.
The coefficient of $2\pi i$ then vanishes as well. These logarithms
of algebraic numbers are therefore linearly independent over $\Q$.
By OpenAI \cite[Corollary~1.3, p.~3]{Schanuel} they are algebraically
independent over $\Q$, hence over its algebraic extension $k$.
Replacing $2\pi i$ by $\pi$ scales one entry by a nonzero element
of $k$.
\end{proof}

\subsection{Primitive Dirichlet values of all conductors}
For a Dirichlet character $\chi$ put
$L(n,\chi)=\sum_{m\ge1}\chi(m)m^{-n}$ for $n\ge2$.
We include the trivial primitive character of conductor one.

For conductors one and four and the single logarithm $\log 2$,
the assertion over $k$ at $N=2$ contains the family
$\pi,\log 2,\zeta(2m+1),\beta(2m)$ for $m\ge1$.
The author's companion paper \cite[Theorem~1.1]{HLiang} proves
its independence by polylogarithm derivations under the three
hypotheses (K), (V) and (P) stated there. Other treatments of
this family include \cite{Dugongue} and \cite[Theorem~1]{Twin}.
For the odd zeta values with $\pi$ and all prime logarithms see
Zhang \cite[Theorem~3.1]{Zhang}.

OpenAI \cite{OAIMath} proves independence of
the indicated primitive values over the field of periods of
$1$-motives, which contains $L$. For nontrivial characters the
base may also include all ordinary multiple zeta values.
Here $F_1$ denotes the field of depth-one polylogarithm values
over $L$.

\begin{theorem}[The joint family with primitive Dirichlet values]\label{jointcharacters}
Assume \textup{(M)} and \textup{(Z)}. In Theorem~\ref{full} take
$r=0$ and $N\ge2$. Replace the ordinary and cyclotomic entries
of depth one by all
\[
 L(n,\chi),\qquad n\ge N,\quad \chi\ \text{primitive},\quad
 \chi(-1)=(-1)^{n-1}.
\]
Keep all rational entries and all entries of depth at least two,
allowing the real replacements of Corollary~\ref{real} in those
higher depths. The resulting family is algebraically independent
over $W_{N-1}$. For $N=2$ one may include $\pi$ and the logarithms
of Lemma~\ref{logs} and take $k$ as the base.
\end{theorem}
\begin{proof}
Following Peng \cite[\S5, proof of Theorem~1.2]{Peng}, for a finite
selection choose a common multiple $Q\ge3$ of the
conductors. The induced characters modulo $Q$ are distinct for
distinct primitive characters by uniqueness of the inducing
primitive character. If $\psi$ modulo $Q$ is induced by $\chi$ of
conductor $f$, then
\[
 L(n,\psi)=L(n,\chi)\prod_{p\mid Q,\ p\nmid f}(1-\chi(p)p^{-n}).
\]
The extra factor is nonzero and algebraic, so we may work with
the induced characters.

Fix a weight $n$ and set $\epsilon=(-1)^{n-1}$,
$\eta=\exp(2\pi i/Q)$ and $U=(\Z/Q\Z)^\times$. For $t\in U$ put
\[
 z(t)=\bigl(\Li_n(\eta^{-bt})\bigr)_{b\bmod Q},\qquad
 c_\psi(v)=\frac1Q\sum_{a,b\bmod Q}\psi(a)\eta^{ab}v_b .
\]
The coordinates of $z(1)$ are the negatives of the coefficients
of $X^{n-1}Y_{\eta^b}$ on the standard level-$Q$ path by
Lemma~\ref{words}. By Peng \cite[Lemma~4.1 and \S4.2]{Peng},
the complexification of the image of their degree-$n$ motion contains
$z(t)+\epsilon z(-t)$ for every $t\in U$.
Indeed, keeping the labels $b$ fixed and using the embedding
$\eta\mapsto\eta^t$, the depth-one projection in
\cite[(5.19.2), (6.7.1) and (6.10.2)]{DG} gives
$z(t)=w_t+(2\pi i)^n r_t$, where $w_t$ is in the complexified
image and $r_t$ is rational. The image is defined over $\Q$,
$z(-t)=\overline{z(t)}$ and $1+\epsilon(-1)^n=0$, so the
rational path contribution cancels. The depth-one image in weight
$n$ is the image of the homogeneous Lie directions, since the
target is a vector group and the map respects the grading.
These directions lift to a common field containing $\mu_Q$ and
all the selected data by the same restriction argument as in
\eqref{quot}.

Summing over $b$ selects $a\equiv tm\bmod Q$ in the series.
Thus $c_\psi(z(1))=L(n,\psi)$ and
\[
 c_\psi\bigl(z(t)+\epsilon z(-t)\bigr)=2\psi(t)L(n,\psi).
\]
The Euler product is nonzero for $n\ge2$. Character orthogonality
therefore gives full row rank as $t$ runs over $U$. Expand the
corresponding complex directions in a rational basis of the
degree-$n$ Lie algebra. Multilinearity of the determinant gives
a nonsingular minor on rational directions at each weight. Applying
Lemma~\ref{criterion} with $r=0$ proves joint independence of the
Dirichlet values over $W_{N-1}$.

The same Fourier formula puts all these values in
$C_1\subseteq C_{N-1}$ of Notation~\ref{additional}. Apply
Theorem~\ref{orderedthm} at $r=0$ to adjoin the rational entries
of depth one. All entries so far lie in $F_1$.
Theorem~\ref{full} at $r=1$ and Corollary~\ref{real} give the
remaining entries over $F_1W_{N-1}$. Transitivity gives the
assertion. For $N=2$ use $W_1=L$ and Lemma~\ref{logs}.
\end{proof}

\section{A basis for double zeta values}\label{doubles}

We now determine which double zeta values can be generated by
single zeta values. The upper bound comes from the two product
formulas of Gangl, Kaneko and Zagier \cite[(20), (24)--(25)]{GKZ}.
The count $t_n$ below agrees with the depth-two prediction in
\cite[p.~3]{BroCount} and \cite[discussion after (3.5)]{BBV}.
We give the coefficient argument to specify the boundary terms
and the generating set.

\begin{theorem}[A transcendence basis in depth two]\label{basis}
For $n\ge3$ let $\mathcal Z_{2,n}$ consist of the $\zeta(r,s)$ with
$r+s=n$, $r\ge2$ and $s\ge1$. Put
\[
 t_n=\begin{cases}
 0&n\text{ odd},\\
 \lfloor(n-2)/6\rfloor&n\text{ even},
 \end{cases}
 \qquad
 \mathcal B_n=\{\zeta(n-2-2j,2+2j)\mid 0\le j<t_n\}.
\]
Every member of $\mathcal Z_{2,n}$ is a rational linear combination
of elements of $\mathcal B_n$, $\zeta(n)$ and products
$\zeta(a)\zeta(n-a)$ with $2\le a\le n-2$.

Assume \textup{(M)} and \textup{(Z)}. For each $N\ge2$ the union
of the $\mathcal B_n$ for $n\ge\max(3,N)$ is algebraically independent
over $F_1W_{N-1}$. In particular $M_2$ is the rational function
field over $M_1$ on $\bigcup_{n\ge3}\mathcal B_n$ and
\[
 \trdeg_{F_1W_{n-1}} F_1W_{n-1}(\mathcal Z_{2,n})=t_n .
\]
\end{theorem}
\begin{proof}
Write brackets for classes modulo the rational span of $\zeta(n)$
and the indicated products. We first recover Euler's sum formula
\begin{equation}\label{euler}
 \sum_{s=1}^{n-2}\zeta(n-s,s)=\zeta(n).
\end{equation}
For $m>l\ge1$ sum the geometric progression
\[
 \sum_{r=2}^{n-1}m^{-r}l^{r-n}
 =\frac{1}{m(m-l)l^{n-2}}-\frac{1}{m^{n-1}(m-l)} .
\]
With $H_j=\sum_{i=1}^j 1/i$, summing the right side gives
$\sum_l H_l/l^{n-1}-\sum_m H_{m-1}/m^{n-1}$, proving \eqref{euler}.
For $r,s\ge2$, splitting the product of the two series gives
\begin{equation}\label{prod2}
 \zeta(r,s)+\zeta(s,r)=\zeta(r)\zeta(s)-\zeta(n).
\end{equation}
Hence $[\zeta(n-1,1)]=0$.

Put $f(x,y)=\sum_{r=2}^{n-1}[\zeta(r,n-r)]x^{r-1}y^{n-r-1}$.
We claim that
\begin{equation}\label{doubleeq}
 f(x,y)+f(y,x)=0,\qquad f(x+y,y)+f(x+y,x)=0 .
\end{equation}
The first identity is \eqref{prod2} with the boundary term just
computed. In the second, for $a,b\ge2$ with $a+b=n$, the coefficient
at $x^{a-1}y^{b-1}$ is the class of $\zeta(a)\zeta(b)$ by shuffling
the two integral words. If the first $Y$ comes from the word of
$\zeta(a)$, choose its $a-1$ initial $X$ positions among the
first $r-1$. The count is $\binom{r-1}{a-1}$ shuffles. The other
choice gives $\binom{r-1}{b-1}$. The boundary coefficients vanish
by \eqref{euler} and $[\zeta(n-1,1)]=0$.

Interchanging $x,y$ and replacing $y$ by $x-y$ both negate $f$.
The cube of their composite is simultaneous negation, so $f=0$
for odd $n$. In even weight, write $A=x-y$, $B=y$, $C=-x$.
The first transformation interchanges $B,C$ and negates all three,
and the second interchanges $A,B$. Hence $f$ is alternating.
Apply Lemma~\ref{alternants} with $x_0=x$, $x_1=y$, $x_2=0$,
coordinate by coordinate in the finite span of the coefficients.
The distinct leading terms of \eqref{altbasis} show by triangular
elimination that the coefficients at $x^{n-3-2j}y^{2j+1}$,
$0\le j<t_n$, determine $f$. The listed coefficients are exactly the
classes of $\mathcal B_n$, which proves the upper bound without either
hypothesis.

For the lower bound, the single letters $a_j$ of
Definition~\ref{ordcode} occur at even weight $n$ precisely
when $8+6j\le n$, or $0\le j<t_n$. Proposition~\ref{ordprop} with
$r=1$ gives the asserted independence. Since $M_1\subseteq F_1$,
the two assertions together give the field description.
\end{proof}

\section{Polynomial generators for all depth and weight bounds}\label{algebras}

The proof of Theorem~\ref{structure} reduces weight while controlling
depth in every factor. A linear criterion at each weight yields a common
family of generators for all bounds.

\begin{notation}[Word coefficients and the two bounds]\label{bounds}
For a word $w$, $[w]x_c$ denotes the coefficient in the path series
at $c$. The algebra $\mathcal A_{r,m}$ of Theorem~\ref{structure}
bounds the depth and weight of each generator. The total bounds in
the last part of the theorem apply to the sum over all factors.
\end{notation}

\subsection{The comparison logarithm}\label{logcomparison}
Tensor comparison separates a term of length $n$ from products of
shorter terms. The same expansion gives the unconditional reduction of
ordinary values in Section~\ref{ambdepth}.

Fix finitely many paths as in Definition~\ref{paths} and a length
bound $n$. On each curve include one path to an auxiliary tangent
at each nonzero puncture, with scalar $1$ or $-1$. Use the full
spaces of word functions through length $n$ at all these endpoints
and include the Tate line. We may include further finite comparison
data. Write $T$ for the torsor of tensor isomorphisms of
Proposition~\ref{orbit} and $P$ for the actual comparison.
The construction of $T$ and $P$ precedes the injectivity assertion
of that proposition.

Choose the rational Tate bases for which the entry of $P$ on
$\Q(-1)$ is $2\pi i$. There is a rational point of $T$ with Tate
entry one. The torsor $T$ has an algebraic point because $T$ has finite
type over $\Q$ and a complex point. Normalize its Tate entry
to one by the grading torus and call the result $P_0$.
Over a finite Galois extension $K/\Q$ containing
its entries, write $\sigma P_0=P_0c_\sigma$. The elements
$c_\sigma$ belong to the unipotent kernel $U$ of the Tate
character. Use its lower central series
$U^1=U$, $U^{a+1}=[U,U^a]$. If all $c_\sigma$ lie in $U^a$,
their images in the vector group $U^a/U^{a+1}$ satisfy
$b_{\sigma\tau}=b_\sigma+\sigma b_\tau$ in additive notation.
Averaging over $\tau$ gives $b_\sigma=t-\sigma t$, where $t$
is the average. Lift $t$ to a point $u\in U^a(K)$ by lifting in
the Lie algebra and exponentiating \cite[Theorem~14.37]{Milne}.
Replacing $P_0$ by $P_0u$ puts the cocycle in $U^{a+1}$.
Nilpotence gives a rational point after finitely many steps.

For an algebraic reference point $P_0$ with Tate entry one,
write $P_*$ for its translate by the grading element with Tate
entry $2\pi i$. By Section~\ref{action}, each length-$l$ word
function is a rational vector of type $\Q(-l)$ in the graded
fiber. Thus on a rational Betti path its coefficient at $P_*$
belongs to $k\cdot(2\pi i)^l$, and to $\Q\cdot(2\pi i)^l$ for
rational $P_0$.

The remaining right factor $P_*^{-1}P$ is unipotent. In the action
convention of \eqref{groupaction}, $D_m$ denotes the degree-$m$
component of $\log(P^{-1}P_*)$. Each $D_m$ admits a homogeneous lift to
the ambient Lie algebra by
\cite[Proposition~2.21]{DM} and equivariance for the grading torus.
Exponential and logarithm are polynomial on the finite unipotent
quotient \cite[Proposition~14.32]{Milne}. For a fixed rational Betti
path to $c$ let $x_c,x_c^*$ denote its series at $P,P_*$
respectively. Through length $n$ we have
\[
 x_c=\exp\left(\sum_{m=1}^n L_{D_m,c}\right)x_c^*,\qquad
 b_{c,m}=L_{D_m,c}(1).
\]
Here the extra subscript $c$ in \eqref{lie} specifies the endpoint.
The series $x_c^*$ has constant one. We use only its coefficients,
without choosing a topological path representing that series.

\begin{lemma}[Expansion by length]\label{expansion}
Without \textup{(M)} or \textup{(Z)}, for a word $w$ of length
$1\le l\le n$ and depth $s$, coefficient extraction gives
\begin{equation}\label{tri}
 [w]x_c-[w]b_{c,l}\ \in\ \mathcal A_{s,l-1}.
\end{equation}
More precisely, the difference is a polynomial over $k$ in
$2\pi i$ and shorter coefficients on the same curve, at $c$ and
the auxiliary tangents. The monomials have weight $l$ and total
depth at most $s$. For a rational reference point the polynomial
can be taken over $\Q$.
\end{lemma}
\begin{proof}
Only the action of $D_l$ on the constant one can involve $D_l$.
All other terms use powers of $2\pi i$ from $x_c^*$ and entries
of $b_{c',m}$ with $m<l$, at the given or auxiliary endpoints.
An operation of degree $m$ inserts a coefficient of length $m$.
A substitution replaces $Y_a$ by $[Y_a,b_{a,m}]$ and therefore
retains a copy of $Y_a$. Thus weights add to $l$ and depths of the
inserted coefficients add to at most $s$. Induct simultaneously
at all endpoints, solving \eqref{tri} in smaller lengths for
these entries. At length one the actual coefficients are logarithms
up to a multiple of $2\pi i$ and the error lies in $k\cdot 2\pi i$.
The length-one formula starts the induction. All operations use rational
coefficients except for the entries of the reference point, which
proves the assertion about the ground field.
\end{proof}

\subsection{Linear relations at one weight}
We now use the orbit bound to decide which linear terms vanish.

\begin{proposition}[A linear criterion]\label{linear}
Assume \textup{(M)} and \textup{(Z)}. Let $n\ge2$ and let
$z_1,\ldots,z_h$ be $k$-linear combinations of weight-$n$
coefficients of depth at most $r$. The numbers $z_1,\ldots,z_h$ are
algebraically independent over $W_{n-1}$ if and only if their classes in
the additive quotient $\C/W_{n-1}$ are linearly independent
over $k$.

More precisely, if $\sum_i c_i z_i\in W_{n-1}$ for $c_i\in k$,
the sum belongs to $\mathcal A_{r,n-1}$ and is a $k$-linear
combination of products of total weight $n$ and total depth at
most $r$, each factor of positive weight less than $n$.
\end{proposition}
\begin{proof}
Use the system of Section~\ref{logcomparison} for the coefficients
occurring in the $z_i$. Let $\lambda_i(D)$ be the motion of the combination
$z_i$ on constant series in a degree-$n$ direction $D$.
The graded path representation makes the forms $\lambda_i$ linear over $k$.
If $\sum_i c_i\lambda_i=0$, evaluate at $D_n$ and use \eqref{tri}.
Lemma~\ref{expansion} then gives the asserted smaller-weight
expression for $\sum_i c_i z_i$.

Conversely, if $\sum_i c_i z_i\in W_{n-1}$, include the finite
data of a smaller-weight expression in the torsor. Clear
its denominator, which is nonzero at $P$. The equality persists on
the orbit by Proposition~\ref{orbit}. The degree-$n$ directions fix
the smaller weights and translate $z_i$ by $\lambda_i(D)$, since
only the input constant can contribute. Hence
$\sum_i c_i\lambda_i=0$ on this enlarged system. Applying the
preceding argument in that system gives the expression with
total depth at most $r$.

If the classes are independent, the forms have full rank on
every enlargement. A rank deficiency over $\C$ would already
give one over $k$. For any proposed polynomial relation include
its smaller-weight coefficients in the system. The translations
range over $\C^h$ while fixing the coefficients, which rules out
a nonzero relation. The converse follows by considering linear
polynomials.
\end{proof}

\subsection{Extending independent families to polynomial generators}

\begin{proof}[Proof of Theorem~\ref{structure}]\leavevmode\phantomsection\label{proofstructure}
For $n\ge2$ let $V_{d,n}$ be the $k$-span in $\C/W_{n-1}$ of all
weight-$n$ coefficients of depth at most $d$. The spaces $V_{d,n}$
increase with $d$ and $V_{0,n}=0$. Proposition~\ref{linear} lifts
any independent list of classes to algebraically independent
values over $W_{n-1}$.

We can span $V_{d,n}$ by the classes of absolutely convergent
series with first index at least two, of weight $n$ and depth at
most $d$. In fact, take a basis of the span of these classes
from among the series. A path coefficient outside that span
would lift, together with the basis representatives, to an
algebraically independent family over $W_{n-1}$.
Proposition~\ref{absolute} in Appendix~\ref{analytic} rules out such
independence by expressing the coefficient as a polynomial over
$W_{n-1}$
in these series, each of which is a finite $k$-linear combination
of the basis representatives modulo $W_{n-1}$.

\smallskip
\noindent\textit{Choosing representatives depth by depth.}
For each depth choose a basis of $V_{d,n}/V_{d-1,n}$.
For the first choice in Theorem~\ref{structure}, use only
the spanning series just obtained. For the second, first take
the classes of the prescribed entries of Theorem~\ref{together}
at this depth and weight. The prescribed classes are independent in the quotient.
Otherwise a nontrivial $k$-linear combination of the entries would
belong to $F_{d-1}W_{n-1}$, contrary to that theorem at $r=d-1,N=n$.
All the prescribed series converge absolutely, including those
with first index one because their prefix products have modulus
strictly below one. Extend their classes to a basis from the
spanning set above. Each chosen representative has depth exactly
$d$. Call the set of representatives $\mathcal P_{d,n}$.

By Proposition~\ref{upper} the quotient is zero for $n<2d$,
since the reduction is linear modulo $W_{n-1}$ and
$\lfloor n/2\rfloor\le d-1$.
For $n\ge2d$ its dimension is at least countably infinite by
Theorem~\ref{sharp} and at most countable by the path description.
Set $\mathcal P_{d,1}=\varnothing$. At fixed $n$ the union over
$d$ of the chosen classes is linearly independent. The representatives
are algebraically independent over $W_{n-1}$ by Proposition~\ref{linear}.
Induct on the greatest weight in a finite relation to obtain
independence of their whole union $\mathcal P$ over $L$.

\smallskip
\noindent\textit{Generation by induction on weight.}
Finally take any weight-$n$ coefficient of depth at most $r$.
Subtract a finite $k$-linear combination of the chosen weight-$n$
representatives of depths at most $r$ to put the difference in
$W_{n-1}$. Proposition~\ref{linear} puts the difference in $\mathcal A_{r,n-1}$,
preserving total weight and the upper bound on total depth.
Induction from $\mathcal A_{r,1}=L$ proves the polynomial algebra
identity. The reverse inclusion is by construction. Unbounded
cutoffs follow by unions. The basis extension here is an existence
argument and gives no decision procedure for membership.

\smallskip
\noindent\textit{Total weight and total depth.}
For the assertion over $k$, Lemma~\ref{logs} gives algebraic
independence of $\mathcal L_1$. Clearing denominators in a basis
expansion modulo roots of unity expresses each algebraic logarithm
as a rational combination of the chosen logarithms and $\pi i$.
Thus $L=k(\mathcal L_1)$, and $\mathcal L_1\cup\mathcal P$ is
algebraically independent over $k$.
At weight one the path coefficients are algebraic logarithms or
their sums. At higher weights the preceding induction uses only
$k$-linear combinations at the same weight and products of smaller
weights whose total depth stays within the given bound, by
Proposition~\ref{linear}. Multiplying these expressions proves the
span inclusion for products. Conversely each member of $\mathcal P$
is a signed path coefficient of its stated weight and depth.

The monomials are independent, so each weight component of a relation
vanishes separately. The span identity identifies $\delta(x)$ with
the greatest total depth in the unique polynomial for $x$. The parts
of greatest depth in two nonzero polynomials have nonzero product,
which proves additivity.
\end{proof}

\subsection{Polynomial generators for the ordinary interval}\label{interval}

The base field for ordinary multiple zeta values is $k$, whereas
the path fields contain $\pi$. We first explain how to remove
endpoint divergences without either hypothesis. Use the real
interval from $\tang$ to the tangent $-1$ at one with the letters
$X,Y_1$, possibly also $Y_{-1}$. All coefficients are real and
those of $X$ and $Y_1$ vanish.

Shuffle a single $X$ off a trailing run, then a single $Y_1$ off
a leading run. At either step the product is zero, the target
has multiplicity the length of the run and every other term has
a shorter run. Pure powers of these letters vanish as well.
The second step preserves a nonzero last letter. The remaining
words begin with $X$ or, when allowed, $Y_{-1}$, and end with
a nonzero letter. Both length and depth are preserved. For the
ordinary alphabet Lemma~\ref{words} therefore gives a rational
linear combination of convergent ordinary values.

\begin{lemma}[Descent on the real interval]\label{orddescent}
Assume \textup{(M)} and \textup{(Z)}. Let $r\ge1$ and $n\ge3$.
If a $k$-linear combination $z$ of ordinary multiple zeta values
of weight $n$ and depth at most $r$ belongs to $W_{n-1}$, then $z$ is a
homogeneous polynomial over $k$ of total weight $n$ in ordinary
multiple zeta values of smaller weights, each of depth at most $r$.
\end{lemma}
\begin{proof}
The field $W_{n-1}$ is stable under conjugation. Since the interval
coefficients are real, take real and imaginary parts separately
and assume the scalars are real algebraic. Use the system in Section~\ref{logcomparison},
with the interval itself as the auxiliary path to the tangent at one. Thus in expanding an ordinary
coefficient by \eqref{tri}, the only path coefficients used in
the recursion are on this interval. The degree-$n$ motion of $z$
is zero by the proof of Proposition~\ref{linear}.

Choose a rational reference point. Lemma~\ref{expansion} now
expresses $z$ as a homogeneous
polynomial with real algebraic coefficients in $2\pi i$ and
smaller-weight real interval coefficients of depth at most $r$.
Taking the real part removes all odd powers of $2\pi i$.
The substitution $(2\pi i)^2=-24\zeta(2)$ respects both bounds since
$n\ge3$ and $r\ge1$. The preceding shuffle reduction finishes
the argument.
\end{proof}

\begin{theorem}[The ordinary polynomial algebra]\label{ordtower}
Assume \textup{(M)} and \textup{(Z)}. There are sets $\mathcal Q_{d,n}$
of ordinary multiple zeta values of depth $d$ and weight $n\ge3$,
jointly algebraically independent over $L$, such that for every
$r\ge1,m\ge2$ the $k$-algebra generated by the ordinary values
through depth $r$ and weight $m$ is the polynomial algebra
\[
 k[\zeta(2),\ \mathcal Q_{d,n}\mid 1\le d\le r,\ 3\le n\le m].
\]
The sets can contain all the ordinary entries of
Proposition~\ref{ordprop}. Every extension $M_b/M_a$, $0\le a<b$,
is purely transcendental of countably infinite transcendence degree.
\end{theorem}
\begin{proof}
For each $n\ge3$ take the increasing $k$-spans in $\C/W_{n-1}$
of ordinary classes at weight $n$ through successive depths.
Extend a basis at each step from the values themselves, calling
the new representatives $\mathcal Q_{d,n}$. We can begin each
extension with the indicated entries since their independence
over $F_{d-1}W_{n-1}$ excludes a dependence modulo the preceding
span. Proposition~\ref{linear} gives independence over $W_{n-1}$
at each weight, hence joint independence over $L$ by induction.

Subtracting same-weight representatives from any ordinary value
leaves an element of $W_{n-1}$. Lemma~\ref{orddescent} reduces
that difference to smaller weights without exceeding the depth
bound on any generator. Induct from weight two, where the only
convergent value is $\zeta(2)=\pi^2/6$. The value $\zeta(2)$ is
transcendental over $k$ by Lemma~\ref{logs}. The new variables between
successive
depths are countable and include infinitely many entries of
Proposition~\ref{ordprop} in each positive depth. Passing to
fraction fields proves the final assertion, including $a=0$.
\end{proof}

\section{Ordinary values in the fields of smaller depth}\label{ambdepth}

We compare two ways to bound the depth of an ordinary multiple
zeta value. One allows only ordinary values in the expression.
The other allows all algebraic arguments and arbitrary weights.
Signed sums suffice to test the second bound on the ordinary field.

\begin{notation}[Ordinary and signed values]\label{signed}
The fields $M_{s,m}$ were defined in Section~\ref{ordinarycor}.
For $r\ge0$ let $S_{r,m}$ be the field over
$k(\pi^2)$ generated by all convergent sums
\begin{equation}\label{signseries}
 \sum_{j_1>\cdots>j_e\ge1}
 \frac{\epsilon_1^{j_1}\cdots\epsilon_e^{j_e}}
      {j_1^{a_1}\cdots j_e^{a_e}},\qquad
 \epsilon_i=\pm1,\quad a_i\ge1,\quad e\le r,\quad \sum a_i\le m .
\end{equation}
Infinite bounds give the unions of the corresponding fields.
\end{notation}

\begin{theorem}[Testing depth by signs]\label{signtest}
Without either hypothesis, every ordinary multiple zeta value
of weight $n<3d+2$ or $n=3d+3$, for $d\ge2$, is a polynomial
over $\Q$ in $\pi^2$
and sums \eqref{signseries} of depth at most $d-1$ and weight at
most $n$. Assuming \textup{(M)} and \textup{(Z)} we have
\begin{equation}\label{intersectionordinary}
 M_{s,m}\cap F_r=M_{s,m}\cap S_{r,m}.
\end{equation}
Moreover $M_{s,m}$ and $F_rW_j$ are linearly disjoint over their
intersection for every $j\ge0$.
\end{theorem}

\subsection{Two filtrations on the ordinary Lie algebra}

Recall the level notation of Section~\ref{zeta}. Put
$\mathfrak g=\uu^{(1)}$ and $\mathfrak l=\uu^{(2)}$.
Restriction gives $\mathfrak l\twoheadrightarrow\mathfrak g$
as in \eqref{quot}. The two algebras are free graded Lie algebras
on one generator in each odd degree starting at three and one,
respectively \cite[\S3.1]{D}. For a Lie algebra $\mathfrak a$
write $\Gamma^1\mathfrak a=\mathfrak a$ and
$\Gamma^{h+1}\mathfrak a=[\mathfrak a,\Gamma^h\mathfrak a]$.

Use at both levels the interval from $\tang$ to the tangent $-1$
at one. For a direction $v$ write $b(v)$ for the infinitesimal
motion of the canonical path $1$ at the corresponding level,
as in \eqref{lie}. At level two the letters are $X,Y_1,Y_{-1}$.
Erasing the words containing $Y_{-1}$ gives the ordinary series.
For $\eta=\pm1$ let $[\eta]$ multiply nonzero labels by $\eta$
and fix $X$. Scaling the interval by $\eta$ changes the tangent
at zero by a root of unity. The corresponding Kummer class
vanishes over $\Q$, so the canonical local transport is fixed
\cite[\S5.4]{DG}. By \eqref{lie} and
\cite[(3.4.2)--(3.4.5) and \S3.5]{D} the derivation sends
\[
 Y_\eta\longmapsto[Y_\eta,[\eta]b(v)],\qquad X\longmapsto0 .
\]
At level one use only $\eta=1$. In particular the minimum depth
of $b(v)$ bounds the depth increase of the entire operator from
below. Every generator at either level increases depth by at
least one, including the generator of degree one at level two,
since the endpoint is one.

On $\mathfrak g$ let $D^a\mathfrak g$ consist of directions for
which $b(v)$ has no words of depth less than $a$. The action
gives $[D^a,D^b]\subseteq D^{a+b}$ and
$\Gamma^h\mathfrak g\subseteq D^h\mathfrak g$. Two results
about the interval are essential.
\begin{itemize}
\item At level one $b$ is injective by Brown
\cite[Theorem~1.1 and \S2.3, (2.9)]{Brown}. Reversing the word
order and changing the sign of the form at one preserve depth.
Thus the filtration $D$ is finite in each weight.
\item At level two Deligne \cite[\S3.7 and Corollary~4.11(i)]{D}
identifies the filtration induced by depth in his full Lie
algebra of words with the lower central series. In our notation,
\begin{equation}\label{strictsigned}
 \{v\in\mathfrak l\mid b(v)\text{ vanishes through depth }h\}
      =\Gamma^{h+1}\mathfrak l .
\end{equation}
\end{itemize}
The two filtrations $D$ and $\Gamma$ on $\mathfrak g$ differ
already in weight twelve
\cite[Remark~4.13]{D}.

In each weight choose a rational basis $(v_i)$ of $\mathfrak g$
simultaneously adapted to $D$ and $\Gamma$. To do so, on each
$\Gamma^h/\Gamma^{h+1}$ take a basis respecting the induced
filtration by $D$. Lift a class of depth $a$ from
$\Gamma^h\cap D^a$. These lifts span each $D^a$ using only
vectors in $D^a$, by successive subtraction in the lower central
quotients. The lifts also give bases of the $\Gamma^h$ by construction.
Write $n_i$ for the weight of $v_i$ and $d_i,h_i$ for its greatest
indices in $D,\Gamma$ respectively. Then $h_i\le d_i$. In weight
$n_i$ the dual basis vector $\lambda_i$ kills both $D^{d_i+1}$
and $\Gamma^{h_i+1}$.

\subsection{Ordinary and signed expressions for the same coordinates}

\begin{lemma}[Two expressions for the same coordinates]\label{realcoords}
Without \textup{(M)} or \textup{(Z)} there are real numbers $y_i$
to which we assign weight $n_i$ such that
\begin{equation}\label{ordgenerators}
 \Q[\text{ordinary values of depth }\le s\text{ and weight }\le m]
     =\Q[\pi^2,y_i\mid d_i\le s,\ n_i\le m]
\end{equation}
for every $s\ge1$, $m\ge2$. Each $y_i$ is also a rational
polynomial in $\pi^2$ and signed sums of weight at most $n_i$
and depth at most $h_i$. Both polynomial expressions are homogeneous,
counting $\pi^2$ with weight two.
\end{lemma}
\begin{proof}
Fix $n$ and work in the level-two category, which contains
the level-one path by restriction. Take the tensor subcategory
generated by both intervals through length $n$ and the Tate
line. Start with a rational reference point of Tate entry one
as in Section~\ref{logcomparison}. Adjust the Tate entry to $2\pi i$
by the grading torus. The reference series in both rational
word bases have length-$l$ coefficients in $\Q\cdot(2\pi i)^l$.
Take the comparison logarithm as in Lemma~\ref{expansion}. The
restriction to the finite subcategory induces a graded surjection
on unipotent Lie algebras \cite[Proposition~2.21]{DM}. Lift the
degree-$n$ component to $U_n\in\mathfrak l_n\otimes\C$ and
let $G_n$ be its projection to $\mathfrak g_n\otimes\C$.
The action at $1$ through length $n$ determines this lift.
Indeed a difference of two lifts has zero motion in length $n$,
and by homogeneity its motion has no other lengths. The difference
belongs to $(\Gamma^{n+1}\mathfrak l)_n=0$ by \eqref{strictsigned}.
Here and below the lower central filtration is taken before
passing to a weight component.

For either level let $x_w$ be the actual interval coefficient
and take $V_n=G_n$ or $U_n$ accordingly. For a word of length $n$
the expansion \eqref{tri} in this system gives
\begin{equation}\label{coordinate}
 [w]b(V_n)=x_w+P_w\bigl(2\pi i,(x_v)_{|v|<n}\bigr).
\end{equation}
The polynomial $P_w$ is rational and homogeneous of weight $n$.
The sum of depths of the interval factors of each monomial is at
most the depth of $w$. Indeed the degree-$n$ term acts only on
the constant one. Every other term uses the reference series
and smaller components of the logarithm. Solving recursively for
their coefficients uses only the same interval at that level,
since the substitutions above merely permute the nonzero labels
of the inserted words. The resulting formula involves the actual
smaller coefficients, so reference points chosen for different
$n$ need not be compatible.

Apply the unconditional shuffle reduction of
Section~\ref{interval}. Only the words starting with $Y_{-1}$
still require a convergence argument. The first index is then
one and the outer sign alternates.
For a word of depth $e$ write $H_j$ for its inner sum at outer
index $j$, taking $H_j=1$ for $e=1$. The harmonic bound gives
$H_j=O((1+\log j)^{e-1})$. When $e>1$ the new terms of
$H_{j+1}-H_j$ have second index $j$, hence their sum is
$O((1+\log j)^{e-2}/j)$. Thus $H_j/j$ tends to zero and
its successive differences are $O((1+\log j)^{e-1}/j^2)$.
Summation by parts against $(-1)^j$ gives convergence.
Lemma~\ref{words} therefore applies in every case.

Define $y_i=\operatorname{Re}\lambda_i(G_n)$ for $n_i=n$.
The kernel of the map giving the ordinary coefficients of $b$
through depth $d_i$ is $D^{d_i+1}$ in this weight. By duality
$\lambda_i$ is a rational linear combination of those coefficient
functionals. The pullback of $\lambda_i$ to $\mathfrak l_n$ annihilates
$\Gamma^{h_i+1}$ since restriction preserves brackets. By
\eqref{strictsigned} the pullback is a rational combination of the
level-two coefficient functionals through depth $h_i$. Apply
\eqref{coordinate} to each expression and take real parts.
Taking real parts removes the odd powers of $2\pi i$ and gives both
polynomial representations of $y_i$.

Conversely, an ordinary word functional through depth $s$ kills
$D^{s+1}$. The functional is a combination of the $\lambda_i$ of the same weight
with $d_i\le s$. Solving \eqref{coordinate} for $x_w$ after taking
real parts now reduces the remaining ordinary coefficients to
smaller weights at depth at most $s$. Induction from $\pi^2=6\zeta(2)$
and the vanishing at weight one proves \eqref{ordgenerators}.
\end{proof}
\subsection{The intersection with ordinary values and the rank at each weight}

The next proposition uses the two expressions for the $y_i$ in
different ways. Signed sums give an upper bound on the depth at
algebraic arguments. Brackets of ordinary generators give a
matching lower bound.

\begin{proposition}[Ordinary coordinates over a prescribed field]\label{ordvariables}
Assume \textup{(M)} and \textup{(Z)}. For each $r,j\ge0$ the
$y_i$ with $h_i>r$ and $n_i>j$ are algebraically independent
over $F_rW_j$. We have
\begin{equation}\label{ordinaryintersection}
 M_{s,m}\cap F_rW_j=
 k\bigl(\pi^2,y_i\mid d_i\le s,\ n_i\le m,\
                h_i\le r\ \text{or}\ n_i\le j\bigr),
\end{equation}
where the last alternative is imposed in addition to the
first two bounds.
\end{proposition}
\begin{proof}
It suffices first to prove independence at weight $n>j$ over
$F_rW_{n-1}$. Express each $v_i$ in this weight with $h_i>r$ as
a sum of brackets of at least $r+1$ free generators of $\mathfrak g$.
Lift the generators homogeneously as in \eqref{quot} in any finite
system containing the ordinary path and the proposed coefficient
data. Use the same bracket expressions for the lifts of the $v_i$.
Every constituent has degree at least three. By \eqref{depth} the
lifts fix the data through depth $r$ in arbitrary weight and all
data of weights less than $n$.

On the ordinary side of \eqref{coordinate} we have expressed
$y_l$ of weight $n$ as a rational combination of actual length-$n$
coefficients plus a polynomial in smaller weights and $\pi^2$.
Taking real parts was an operation on the numerical identity.
On the orbit we evaluate the resulting rational polynomial,
without conjugating its parameters. The motion of $y_l$ in the direction
lifting $v_i$ is exactly $\lambda_l(v_i)=\delta_{li}$, since the
smaller weights and $\pi^2$ stay fixed. Proposition~\ref{orbit}
now rules out a nonzero polynomial relation by independent
translation, as in Lemma~\ref{criterion}. Elimination of the
largest weight in a finite relation proves joint independence
over $F_rW_j$.

By \eqref{ordgenerators}, $M_{s,m}$ is generated by $\pi^2$ and
the $y_i$ satisfying the first two bounds. Coordinates with $h_i\le r$
or $n_i\le j$ lie in $F_rW_j$ by Lemma~\ref{realcoords} and
Lemma~\ref{words}. The remaining coordinates are independent over
$F_rW_j$. Adjoining the remaining coordinates gives a rational function
field over
the right side of \eqref{ordinaryintersection} whose variables
remain independent after extending scalars to $F_rW_j$.
Clearing denominators proves the intersection and linear
disjointness. Infinite bounds follow by unions.
\end{proof}

At $j=0$ the right side of \eqref{ordinaryintersection} lies
in $S_{r,m}$ by the signed expression for each $y_i$. Conversely
$S_{r,m}\subseteq F_r$ by Lemma~\ref{words}. This proves
\eqref{intersectionordinary}.

\begin{proof}[Proof of the threshold in Theorem~\ref{ordsharp} and the
reduction in Theorem~\ref{signtest}]\leavevmode\phantomsection\label{proofordsharp}
We first count the coordinates in Lemma~\ref{realcoords},
independently of numerical algebraic independence. The number of
indices $i$ with $(n_i,h_i)=(n,h)$ is the dimension
in weight $n$ of $\Gamma^h\mathfrak g/\Gamma^{h+1}\mathfrak g$.
By freeness this is the component of bracket length $h$ on
the odd generators of weights at least three. The Lyndon basis
\cite[\S\S2.1--2.2]{D} gives exactly $c_{n,h}$. For an explicit
formula, let $C(n,h)$ count all ordered strings of these weights,
including powers. Subtracting three from each entry and dividing
by two gives
\[
 C(n,h)=
 \begin{cases}
 \binom{(n-3h)/2+h-1}{h-1}&n\ge3h,\quad n\equiv h\pmod 2,\\
 0&\text{otherwise}.
 \end{cases}
\]
Removing powers by M\"obius inversion and counting each primitive
rotation class once gives
\[
 c_{n,h}=\frac1h\sum_{a\mid\gcd(n,h)} \mu(a) C(n/a,h/a).
\]

For $h\ge d\ge2$ the least weight of such a class is $3h+2$,
since the string of all threes is a power. Equality gives just
one class, with a single five. Thus all generators in the
homogeneous expression \eqref{ordgenerators} of weight less than
$3d+2$ have $h_i<d$. The same holds for an expression of weight
$3d+3$. A generator of length $d$ has the wrong parity at that
weight, a longer one costs at least $3d+5$, and a factor of
weight $3d+2$ would require a remaining weight of one. The
ordinary algebra has no generator of weight one. Lemma~\ref{realcoords}
gives the claimed rational polynomials in signed sums without
using either hypothesis.

Under (M) and (Z), adjoining $\mathcal V_n$ to $F_rW_{n-1}$
amounts to adjoining $M_{\infty,n}$ since all smaller weights
are present. By \eqref{ordgenerators} and
Proposition~\ref{ordvariables} precisely the variables with
$n_i=n$, $h_i>r$ contribute. This proves pure transcendence and
\eqref{ordinaryrank} for $j=n-1$. Appendix~\ref{smallerbase}
treats arbitrary $j$.
At $r=d-1$, $n=3d+2$ the rank is one. The value in the statement
is \eqref{ordinary} with $m=5$ and is transcendental over the
base by Theorem~\ref{together}. The same zeta value freely generates the
weight-$n$ algebra over $F_{d-1}$ at this first weight. In the
homogeneous expression of Lemma~\ref{realcoords} every smaller
ordinary weight is already in $F_{d-1}$, and the sole new
coordinate has weight $n$. Homogeneity forces the new coordinate to
occur linearly with constant coefficient. For the indicated value that
coefficient
is nonzero by transcendence. Solving for the coordinate proves
generation at the first weight.

At every $n\ge3d+4$, Theorem~\ref{together} supplies a value
transcendental over $F_{d-1}W_{n-1}$. In \eqref{ordinary} take
$Z_{d,n-3d+3}$ if $n\equiv d\bmod2$ and $Z_{d+1,n-3d}$ otherwise.
In both cases the second subscript is odd and at least five.
\end{proof}

\subsection{An exact test for specified ordinary values}

Theorem~\ref{ordsharp} counts all ordinary values of a given
weight together. For a prescribed depth and list of indices,
a different question arises. A bracket of length $d$ can first
appear on the ordinary interval at a depth strictly greater than
$d$. Such a bracket contributes to \eqref{ordinaryrank} for
$r=d-1$ and $j=n-1$, although the motion vanishes on every row of depth exactly $d$.
The next matrix detects precisely the part visible in those rows.

\begin{construction}[Ihara coefficient matrix]\label{coefficientmatrix}
Fix $d\ge2$ and $n\ge d+1$. The rows of $A_{d,n}$ are the tuples
$\bs$ of depth $d$ and weight $n$ with $s_1\ge2$. The columns are
the Lyndon words of length $d$ and weight $n$ on $3<5<7<\cdots$.
In the standard bracketing of a column, replace $m$ by $E_m$
and brackets by \eqref{ihara}. The entry in row $\bs$ is $(-1)^d$
times the coefficient of \eqref{code} with all poles equal to one.
A matrix with no columns has rank zero.
\end{construction}

\begin{theorem}[Ranks of prescribed ordinary multiple zeta values]\label{specified}
For any finite list of $k$-linear combinations of the row values
$\zeta(\bs)$ form the corresponding combinations of rows of
$A_{d,n}$. A zero row gives, unconditionally, a homogeneous
polynomial in $\pi^2$ and signed sums through depth $d-1$ and
weight $n$. The coefficients can be rational for rational input.
Under \textup{(M)} and \textup{(Z)} the rank over $k$ is the
transcendence degree of the list over either $F_{d-1}$ or
$F_{d-1}W_{n-1}$. Any row basis selects free polynomial generators
for the algebra of the list over either field. Such selections for
all $n\ge N$ at fixed $d$ are jointly algebraically independent
over $F_{d-1}W_{N-1}$ for $N\ge2$.
\end{theorem}
\begin{proof}
Choose homogeneous free generators of $\mathfrak g$ normalized
by their depth-one terms $E_m$ as in Section~\ref{zeta}.
The lifts freely generate because their images form a basis
of the abelianization and one can solve for the old generators
by increasing weight. The motion of a row combination defines a
linear functional $\ell$ on $\mathfrak g_n$. The restriction of $\ell$
to the weight-$n$ part of $\Gamma^d\mathfrak g$ is represented by
the proposed row. Indeed longer brackets vanish in depth $d$,
and in a length-$d$ bracket only the depth-one terms contribute.

If the row vanishes, the pullback of $\ell$ to $\mathfrak l_n$
annihilates $\Gamma^d\mathfrak l$ in that weight. Thus
\eqref{strictsigned} expresses this functional in terms of signed
word functionals through depth $d-1$. We must also control the
lower-weight part of \eqref{coordinate} on the ordinary side.

For the ordinary interval the reference series has no nonconstant
pure $X$ term. The length-one $X$ coefficient vanishes, since
the actual coefficient vanishes and $\mathfrak g_1=0$. Shuffle
then gives the same for all pure $X$ powers. Every nonconstant
reference term and every inserted logarithm component therefore
uses at least one nonzero letter. In an exponential term acting on a reference word $v$,
let $u_1,\ldots,u_a$ be the words inserted by the $a$ operators.
A substitution retains the original $Y$, so
\[
  \operatorname{depth}(w)=\operatorname{depth}(v)
              +\sum_{j=1}^a\operatorname{depth}(u_j).
\]
Except for the pure reference term and the isolated motion on $1$,
either $a\ge2$ or $a=1$ and $v$ is nonempty. Every inserted word
then has depth at most $d-1$. Solving recursively by
Lemma~\ref{expansion} preserves this bound. The pure reference
term uses only $2\pi i$.

For real algebraic scalars the selected combination is consequently
$\operatorname{Re}\ell(G_n)$ plus a polynomial in $\pi^2$ and
ordinary values of smaller depths. The signed expression for
$\ell$ and \eqref{coordinate} put the first term in the same
depth bound using signs. Rational input uses only rational linear
systems. For complex algebraic scalars apply the argument separately
to their real and imaginary parts, since the matrix is rational.

Finally choose an invertible minor on a row basis. The corresponding
brackets lift to the ambient Lie algebra and satisfy
Lemma~\ref{criterion} with $r=d-1$, including for several weights.
Every discarded row differs from a combination of the basis rows
by a zero row. The unconditional reduction supplies the upper
bound and proves generation over either field.
\end{proof}

\section{Proofs of the corollaries on generators and special values}\label{corproofs}

\subsection{Depth fields and polynomial algebras}
\begin{proof}[Proof of Corollary~\ref{intersection}]\leavevmode\phantomsection\label{proofintersection}
By Theorem~\ref{structure}, adjoining the common variables leaves
two disjoint sets of indeterminates. The variables of $F_aW_j$
have $n\ge2d$ and satisfy $d\le a$ or $n\le j$.
If $a>b$, take $d=a$ and $n>\max(2a,\ell)$.
If $j>\max(\ell,2b+1)$, take $d=b+1$ and $n=j$.
Each choice gives a variable missing from $F_bW_\ell$.
Conversely, when both inequalities in the criterion hold,
$d>b$ forces $n\ge2b+2$, so every such variable of $F_aW_j$
satisfies $n\le\ell$.
\end{proof}

\subsection{Ordinary indices and double zeta values}
\begin{proof}[Proof of Corollary~\ref{ordpairs}]\leavevmode\phantomsection\label{proofordpairs}
The matrix $A_{d,n}$ in Construction~\ref{coefficientmatrix}
has positive rank exactly in the second case. For a nonempty
column set, parity forces $n\equiv d\pmod2$.
The only candidate at $3d$ is a power, so $n\ge3d+2$.
With no columns every row vanishes, so Theorem~\ref{specified}
gives the unconditional inclusion. For the converse take
$m=n-3(d-1)$ and bracket $E_m$ on the right successively with
$d-1$ copies of $E_3$. Example~\ref{basicihara} gives coefficient
$(-1)^{d-2}(m-3)\ne0$ on $X^{n-d-1}YXY^{d-1}$.
The bracket belongs to the span of the columns. The indicated
row is therefore nonzero. At $n=3d+2$ there is just one column, given by
the unique Lyndon arrangement of one $5$ and $d-1$ copies of $3$.
Theorem~\ref{specified} gives both assertions under (M) and (Z).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{class}]\leavevmode\phantomsection\label{proofclass}
The exceptional cases follow from Theorem~\ref{basis}, its boundary
calculation and \eqref{prod2}. Otherwise, by \eqref{prod2} it suffices
to take $2\le s<n/2$. Let $a=n-4$, $i=s-1$. Then $a$ is even,
$a\ge4$, $1\le i\le a/2$. Use the single direction
$[\sigma_{n-3},\sigma_3]$. In \eqref{alt} take $b=2$ and
$(x_0,x_1,x_2)=(1,t,0)$. The polynomial is
\[
 (1-t)^a t^2-(1-t)^2t^a+t^a-(1-t)^a-t^2+(1-t)^2 .
\]
By \eqref{code}, the motion of $\zeta(n-s,s)$ is its coefficient
at $t^i$. The coefficient equals
\[
 \begin{cases}
 a-2&i=1,\\
 (-1)^i\left(\binom a{i-2}-\binom ai\right)&2\le i\le a/2 .
 \end{cases}
\]
This coefficient is nonzero since $a\ge4$ and the binomial
coefficients increase strictly up to the middle.
Lemma~\ref{criterion} applies with one nonzero entry per selected
weight. Reversing the indices in \eqref{prod2} is an invertible
affine change over $F_1$.
\end{proof}

\subsection{Real values at roots of unity}
\begin{proof}[Proof of Corollary~\ref{real}]\leavevmode\phantomsection\label{proofreal}
For $z=\Li_{\bs}(\bz)$ with $z_j$ roots of unity and $s_j\ge2$,
write $n=|\bs|$ and $E=F_{d-1}$. The unconditional relation
\[
 z-(-1)^{n-d}\overline z\in E
\]
is a case of Panzer's parity theorem
\cite[(1.4)--(1.6), Corollary~1.4]{Panzer}, with both lists reversed.
See also Umezawa \cite[Theorem~5]{Umezawa} for an explicit formula.
We prove the case at hand by a constant term argument, as in
Hirose's treatment of ordinary values \cite[p.~3]{Hirose}.

Let $h$ be a common order of the roots of unity and consider
\[
 T(x)=\sum_{m_1>\cdots>m_d,\ m_j\in\Z}
       \prod_{j=1}^d\frac{z_j^{m_j}}{(m_j+x)^{s_j}} .
\]
This series converges normally off $\Z$, is $h$-periodic and tends
uniformly to zero at both ends of a vertical period strip, since
$\sum_{m\in\Z}|m+x|^{-s}=O(|\operatorname{Im}x|^{1-s})$ there for $s\ge2$.
At zero the terms with $m_j=0$ contribute Laurent coefficients in $E$.
Expanding the other factors gives products of two shorter cyclotomic
sums on the positive and negative indices, with exponents only
increased. Translation by an integer multiplies $T$ by a root of
unity, so all principal parts have coefficients in $E$.

In the coordinate $q=\exp(2\pi i x/h)$ the function is thus rational,
vanishing at zero and infinity, with poles only at $h$-th roots of
unity. The change of local parameter at each pole and its inverse
have coefficients in $E$ since $2\pi i\in E$. Subtracting the principal
parts in $q$ leaves a constant vanishing at infinity. Hence $T\in E(q)$
and its Laurent constant at $x=0$ lies in $E$.

Mixed signs also give products of shorter sums. The all-positive
terms contribute $z$ and the all-negative terms give $(-1)^n\overline z$
with the summation order reversed. Reversal multiplies a sum by
$(-1)^{d-1}$ modulo $E$. To see this, expand
$\prod_{j<d}(1-\mathbf1_{m_j\ge m_{j+1}})$ on positive indices.
Omitting a comparison splits the sum into shorter factors, and ties
merge adjacent indices. This proves the relation, including $d=1$.

Thus at fixed depth the indicated replacement is an invertible
affine change over $F_{d-1}W_{N-1}$. For a finite selection use
Theorem~\ref{full} at its highest depth $d$ with $r=d-1$.
All lower-depth entries, including their real and imaginary parts,
belong to $F_{d-1}$ by complex conjugation of paths. In a putative
relation, each coefficient in the variables of greatest depth must
therefore vanish. Descend in depth with the same $N$ to obtain
independence over the original base.
The one-letter word $(2j)$ gives $\operatorname{Im} A((2j))=\beta(2j)$.
More generally $\operatorname{Im} A(w)=\beta(w)$, and for
$w=(q,\rep{2}{d-1})$ the parities of $n-d$ and $q+d$ agree.
\end{proof}

For the family in the abstract, apply Theorem~\ref{jointcharacters}
with $N=2$. Take the increasing orders for the dense rational sets,
put $m=2j+3$ in \eqref{ordinary}, and use the imaginary parts above
for the multiple beta values. The primitive characters of conductors
one and four give respectively the odd single zeta values and the
even single beta values. Applying the same theorem with the given
cutoff $N$ proves the assertion over $W_{N-1}$.

\subsection{Orders of rational poles}
\begin{proof}[Proof of Corollary~\ref{perms}]\leavevmode\phantomsection\label{proofperms}
For a fixed subset $I$ and weight $n$, let $p=p(I)$. If $Y_p$
is not the first nonzero letter, the word has the form $uX^hY_pv$
with $u$ ending in a nonzero letter. The coefficients of $u$ and
$X^hY_pv$ lie in
$F_{d-1}$ by depth. The shuffle product of the two coefficients contains the concatenation
once. Every other shuffle has fewer nonzero letters before $Y_p$ or,
at equal count, a shorter run of $X$'s just before $Y_p$ since the last
letter of $u$ follows at least one of the $h$ copies of $X$.
All words end in a nonzero letter. Induction on this ordered pair
proves generation unconditionally.

Theorem~\ref{orderedthm} gives independence across all subsets,
orders retained and weights. Count $(d-1)!$ orders per subset
and $\binom{n-1}{d-1}$ compositions at weight $n$, then sum
Pascal's identity. A repeated pole leaves at most $d-1$ distinct
poles. Lemma~\ref{words} puts the corresponding value in the
specified base field.
\end{proof}

\appendix
\section{The comparison orbit for a finite collection of paths}\label{finite}

We adapt the proof of \cite[Proposition~5.1]{Odd} to the finite
direct sum $V$ of Proposition~\ref{orbit}. The cited proposition
concerns the ordinary interval. Here the punctures and endpoints
vary over a number field $E$ containing $i$. We check that the
whole sum admits one presentation for \textup{(M)} and that its
arithmetic group is the full group of tensor automorphisms of the
Betti functor. The second step now involves degree-one extensions
and possibly several independent extensions of the same degree.
For the presentation and suspension with distinct ordinary endpoints
see also Goel \cite[Proposition~3.1 and Lemma~3.2]{Goel}.
The extension and density arguments in the last two subsections
have counterparts in \cite[Lemmas~4.2--4.3 and Proposition~4.4]{Goel}.

\subsection{Distinct ordinary endpoints}
Let $Y=\A^1_E\setminus\Sigma$ with $\Sigma$ a finite set of
$E$-points. First take distinct ordinary endpoints $o,b$ and
$j\ge1$. On $B=Y^j$ set $t_0=o$, $t_{j+1}=b$,
$f_a=t_{a+1}-t_a$ for $0\le a\le j$, and
$D=\bigcup_a\{f_a=0\}$. For these endpoints the normalized Beilinson model gives
\[
 V_j(Y;o,b)\simeq H^j(B,D)
\]
in the three realizations. We check that the cochain argument of
\cite[Proposition~3.2, pp.~8--9]{Odd} applies to $E$ and $\Sigma$.

The full intersection is empty since $o\ne b$. Omitting $s+1$
equalities leaves $s$ free blocks between the endpoints, so the
intersection is $Y^s$ over $E$. Imposing one omitted equality
inserts an endpoint or repeats a coordinate. Thus the closed-cover
resolution uses the same face diagram for every $\Sigma$.
For descent take the proper \v{C}ech nerve of the disjoint union
of the faces over $D$ \cite[Example~5.3.7 and \S8.3]{HodgeIII}.
Restriction to weakly increasing lists of face indices is a
quasi-isomorphism since both resolutions are exact on augmented
stalks, by contraction to the least face through the point.
Normalization removes repeated indices. Augmenting by $B$ gives
the finite relative complex.

Let $J$ be the set of imposed equalities and $p=|J|=j-s$.
Use increasing path-parameter order. Shift the relative cochains
by $[j]$ and multiply the $J$-summand by
$(-1)^{\sum_{a\in J}a+\binom p2}$. An omission $a$ in position
$i$ starting at zero has $a-i$ imposed indices before it.
Thus adding $a$ has sign $(-1)^{j+a-i+a+p}=(-1)^{s+i}$.
The vertical sign becomes $(-1)^{j+p}=(-1)^s$. In column $-s$
the copies of the cochains on $Y^s$ now have identical face maps
with identical signs. Summation followed by projection modulo
degeneracies gives a chain map to the normalized path complex
\cite[Propositions~3.4 and 3.10, \S\S3.11--3.13]{DG}.
To pass from the conventions of \cite[\S\S3.6 and 3.11]{DG},
reverse the $s$ coordinates and multiply cochains of degree $q$
by $(-1)^{qs}$. Reversal exchanges faces $i$ and $s-i$, and
the multiplier transfers the totalization sign from horizontal
to vertical.

Filter by normalized degree. In degree $h$ each copy of the
normalized cochains on $Y^h$ is indexed by a weakly increasing
surjection from the ordered omissions to $\{0,\ldots,h\}$.
A deletion retaining every label acts by the signed identity.
Every other deletion is zero on this quotient. Retain the subcomplex
where $j$ occurs and is the unique omission labelled $h$. On the
quotient by this subcomplex append $j$ with label $h$ if absent,
and take zero otherwise. This contracts the quotient. Deletion of
the appended vertex has sign $+1$, while the other deletions
and the vertical differentials cancel in pairs. For $h>0$ stripping
off the final vertex in the retained subcomplex reduces the problem
to $(j-1,h-1)$ up to shift. For $h=0$ only $\{j\}$ remains.
Thus one copy survives in column $-h$, with omissions
$\{j-h,\ldots,j\}$. Summation there is the identity, proving the
quasi-isomorphism.

Compactify each $Y^s$ separately by $(\PP^1)^s$. Each
boundary has normal crossings, and endpoint insertions, repetitions
and projections extend and preserve the Hodge filtration and the
filtration by logarithmic poles. In column $-s$ use
$W'_m=W_{m-s}$ before applying d\'ecalage after derived global
sections \cite[\S1.5]{DG}. Summation and projection preserve
columns, so the quasi-isomorphism induces an isomorphism of mixed
Hodge structures \cite[Proposition~8.1.20]{HodgeIII}. The
contraction was needed only on the underlying complexes. The reduced
cohomology of $Y$ is concentrated in degree one with a Tate
basis of residues at $\Sigma$. The normalized length-$s$ quotient
is $\Q(-s)\otimes\Q[\Sigma^s]$, giving the weight filtration.
By (Z) the cochain diagrams agree under comparison before
totalization. Thus the comparison is on the path object itself.

\subsection{A smooth affine source}
The divisor $D$ need not be smooth. To obtain an absolute
cohomology group of a smooth affine variety, set
\[
 Z=\{u_a v_a=f_a,\ 0\le a\le j\}\subset B\times\A^{2j+2},\qquad
 e=\prod_{a=0}^j(1-e_a^*),
\]
where $e_a$ resets the pair $(u_a,v_a)$ to $(1,f_a)$.
The retractions $e_a$ commute. Any simultaneous vanishing of differences
gives chains with at most one fixed endpoint each. Successive
elimination of a free end proves independence of the differentials $\dd
f_a$ of the vanishing differences. In the
Jacobian of $Z$ this handles all rows with $u_a=v_a=0$. Each other
row has its own nonzero fiber differential. Thus $Z$ is smooth affine.

Let $Z_D$ lie over $D$ and let $Z^\circ$ be the locus where
every $u_a$ is nonzero. We use the maps
\[
 eH^*(Z)\longleftarrow eH^*(Z,Z_D)\longrightarrow
 eH^*(Z^\circ,Z^\circ\cap Z_D).
\]
The suspension argument of \cite[Lemma~3.3, pp.~9--10]{Odd}
applies to any $\Sigma$. First cover $Z_D$ by the whole inverse
images of the faces $f_a=0$. Every reset preserves every member
of this cover. On an intersection involving face $a$, the reset
$e_a$ is homotopic to the identity because its factor $u_av_a=0$
is contractible. Thus $e$ vanishes on the first page of the
closed-cover spectral sequence. It acts nilpotently on the
abutment since it lowers a finite filtration. As $e^2=e$, it
annihilates $H^*(Z_D)$. The exact sequence of the pair gives
the first isomorphism.

For the second arrow compare the derived direct images of relative
Betti cochains on $B$. Off $D$ the spaces coincide. At a point of
$D$ use the vanishing $f_a$ as part of a coordinate system on a small
polydisk on which the other differences stay nonzero. Contract
those coordinates by $f_a\mapsto s^2 f_a$,
$1\ge s\ge0$, fixing the remaining coordinates. On $Z$ scale both
$u_a,v_a$ by $s$ for these indices. On $Z^\circ$ keep every $u_a$
fixed instead. In all factors with $u_a$ fixed and nonzero set
$v_a=f_a/u_a$ at the new base point. Both homotopies preserve the
respective pairs and end over $D$. Such polydisks form a
neighborhood basis, so both relative direct images have zero stalk
cohomology there. In particular restriction is an isomorphism
even before applying $e$.

For comparison resolve $Z_D$ instead by the individual branches
$u_a=0$ and $v_a=0$. Their intersections are smooth, since locally
we may eliminate the vanishing base coordinates by $f_a=u_av_a$.
Restriction to the open discards the branches $u_a=0$. On that
open the pair is $(B,D)\times\Gm^{j+1}$, and $e_a$ sets $u_a=1$.
Thus $e$ selects the top torus summand, with one $H^1(\Gm)$
from each factor. Include this K\"unneth summand, apply inverse
restriction, then forget the relative condition. All three maps
respect comparison by the finite smooth diagrams over $E$ and
\textup{(Z)}. The Betti calculation identifies the image with
the summand cut out by the algebraic projector $e$ on the smooth
variety $Z$. Consequently
\begin{equation}\label{susp}
 V_j(Y;o,b)\simeq e H^{2j+1}(Z)(j+1).
\end{equation}
Length zero is the tensor unit.
\subsection{Tangents and finite subquotients}
Let $b_*$ be an ordinary auxiliary point distinct from the specified
ordinary endpoints. Composition through $b_*$ is surjective on paths
after trivializing the torsors and gives an injection on coordinate
rings. Composition therefore reduces the case of two tangents to paths
between $b_*$ and a tangent. Inversion is motivic. Loops at the
auxiliary point are obtained by composing a path to another
ordinary point with the inverse of a second such path.

For a path $p$ from $b_*$ to a tangent of scalar $v$ at $a$,
transport of local inertia identifies the quotient by winding
with a closed subscheme of the loop Lie algebra twisted by $\Q(-1)$
\cite[Lemmas~4.5--4.7]{DG}. The missing factor is the Kummer
path on $\Gm$ from $b_*-a$ to $v$ in the coordinate $t-a$
\cite[\S4.8 and Lemma~4.9]{DG}. Coincident Kummer endpoints give
loops. With only one finite puncture the torsor is itself Kummer.

To see why the inertia calculation uses one extra degree, work in
the free de Rham series model with at least two finite punctures.
Write $R$ for the residue generator at $a$ and
$\log p=\sum_{s\ge1}\ell_s$ with $\ell_s$ homogeneous of length $s$.
Expanding the conjugation by $p$ gives
\[
 (p^{-1}Rp)_{s+1}=[R,\ell_s]+P_s(R,\ell_1,\ldots,\ell_{s-1}),
\]
where the subscript denotes length and $P_s$ is a Lie polynomial
with $P_1=0$. Each bracket with $R$ raises length by one.
Thus truncating at length $j\ge1$ makes the entire top degree
central, and the conjugate through length $j$ cannot detect $\ell_j$.
The centralizer of $R$ in the full free Lie algebra is its span
\cite[proof of Lemma~4.6 and Lemma~4.7, p.~31]{DG}. The Kummer
coordinate supplies the coefficient of $R$ in $\ell_1$. We can
therefore solve for $\ell_1,\ldots,\ell_j$ successively from
the conjugate through length $j+1$ by linear inversion on the
image of $\ad R$. On linear coordinates the dual twist $\Q(1)$
lowers weight $2(s+1)$ to $2s$. Thus the recovered path functions
in $V_j$ use products of total weight at most $2j$, counting the
Kummer coordinate with weight two. Composition and inversion
preserve this bound for two tangents \cite[\S4.11]{DG}.

Here is an explicit finite source. Let $I$ be the augmentation
ideal of the loop functions at $b_*$. The continuous Lie dual is
$I/I^2$, so $D_j=W^{\mot}_{2j}((I/I^2)(1))$ is a subquotient
of $V_{j+1}(Y;b_*,b_*)(1)$ by strictness of weights. Pullback by
the Kummer map and inertia transport, followed by multiplication,
gives a surjection
\[
 W^{\mot}_{2j}\left(
 V_j(\Gm;b_*-a,v)\otimes
 \bigoplus_{u=0}^j\operatorname{Sym}^u D_j
 \right)\longrightarrow V_j(Y;b_*,\overrightarrow{v}_a).
\]
Indeed, in graded de Rham coordinates the length-one part of the
transported residue is constant. These weight-zero coordinates
can be omitted in polynomial recovery. Every other linear coordinate
has weight at least two, so at most $j$ factors suffice. This proves
surjectivity after a faithful exact realization. Only the displayed
map needs to be motivic, with no choice of motivic inverse to
$\ad R$. Duals of finite truncations are obtained using exterior
powers and inverse Tate determinants.

The presentations respect the rational mixed Hodge structures,
algebraic de Rham filtrations and arithmetic representations by
\cite[\S\S2.10--2.15 and 4]{DG} and (Z). Use integral Betti
cohomology modulo torsion at the start, then saturated intersections
and quotient lattices. For a lattice $\Lambda$ and a rational
subspace $U$ the quotient $\Lambda/(\Lambda\cap U)$ is free, and
\[
 (\Lambda\cap U)\otimes\Z_2
   =(\Lambda\otimes\Z_2)\cap(U\otimes\Q_2).
\]
Thus the completed intersections and quotients are Galois-stable,
and reduction modulo each $2^a$ preserves the exact sequences.
By \eqref{susp} and the preceding constructions we have a
presentation as required by (M) over a common finite extension of
$E$ for the whole direct sum $V$.

One can also pass the orbit bound directly from the ambient tensor
sum $W$ to $V=U_1/U_0$ for the resulting flag in $W$. Choose
rational Betti and algebraic de Rham bases adapted to the two
corresponding flags. Then $c_V^{-1}$ is the quotient diagonal block
of $c_W^{-1}$. The arithmetic closure on $W$ preserves the Betti
flag and maps onto the closure on $V$, since images of algebraic
group homomorphisms are closed \cite[Theorem~5.39]{Milne}.
The same holds for the identity
components since there are finitely many components. The block
map is rational on the Betti side, so it also maps the descended
connected groups onto one another. Pulling a polynomial back to
this block therefore gives the orbit bound for $V$ from that for $W$.

\subsection{Detection of extensions}
We show that for $n\ge1$ the realization map
\begin{equation}\label{ext}
 \Ext^1_{\CC}(\Q(0),\Q(n))\otimes_\Q\Q_2
       \longrightarrow H^1(E,\Q_2(n))
\end{equation}
is injective. Here $H^1$ denotes continuous Galois cohomology.
Fullness reflects splittings. By \cite[(1.6.11) and \S1.7]{DG}
and change of coefficients \cite[\S11.2.2 and Example~11.2.3]{CD}
we have
\[
 \iota:\Ext^1_{\CC}(\Q(0),\Q(n))\hookrightarrow H^1_{\mot}(E,\Q(n))
       \simeq H^1_{\mot}(E,\Z(n))\otimes_{\Z}\Q .
\]
Fix a finite $\Q$-independent list of extension classes $\xi_j$.
Clearing denominators gives integers $m_j>0$ and integral motivic
classes $c_j$ with $c_j\otimes1=m_j\iota(\xi_j)$. Thus $c_j$
represents the Baer sum of $m_j$ copies of $\xi_j$ after
rationalization. Fix each $c_j$ once and for all. Adding torsion
would leave this rational class unchanged but could change its
finite-coefficient images.

For $n=1$ the integral group is $E^\times$. Choose a finite set
$S$ of places so that all $c_j$ belong to $A=\OO_{E,S}^\times$.
This finitely generated group is saturated in $E^\times$ by
valuations outside $S$. Kummer theory
therefore embeds its quotient modulo $2^a$-th powers in
$H^1(E,\Z/2^a(1))$. For $n\ge2$ write
$B_q^j=H^j_{\mot}(E,\Z(q))$. The coefficient sequence and finite
coefficient comparison give
\begin{equation}\label{finitecoeff}
 B_n^1/2^aB_n^1\hookrightarrow H^1_{\mot}(E,\Z/2^a(n))
                 \simeq H^1(E,\Z/2^a(n)).
\end{equation}
The first arrow comes from the coefficient sequence for multiplication
by $2^a$. For the second, apply \cite[Theorem~6.17, p.~437]{Voe}
to $\operatorname{Spec} E$ with a disjoint base point. The
comparison holds for every positive modulus in degrees $j\le q$
and twist $q\ge0$. In characteristic zero the \'etale complex
with coefficients modulo $2^a$ and twist $n$ identifies with
$\mu_{2^a}^{\otimes n}$ by rigidity and Kummer theory
\cite[Proposition~3.2.3 and Theorem~4.5.2]{CDet},
\cite[(4.2) and Appendix~A]{Odd}. Here $j=1$ and $q=n$.

We check the field dependence of the finite-generation argument
in \cite[proof of Lemma~4.1, p.~12]{Odd}.
The strongly convergent spectral sequence
\cite[Theorem~13.6]{FS} is
\[
 E_2^{a,b}=B_{-b}^{a-b}\ \Longrightarrow\ K_{-a-b}(E).
\]
Levine derives the same formula from the homotopy coniveau tower
\cite[Corollary~2.1.4, Theorem~6.4.2 and Remark~11.3.4]{Levine}.
The term $B_n^1$ is at $(1-n,-n)$. Since $d_s$ has bidegree
$(s,1-s)$, the outgoing target and incoming source on page $s\ge2$
are subquotients of
\[
 B_{n+s-1}^{2s}\qquad\text{and}\qquad B_{n+1-s}^{2-2s},
\]
respectively. Both vanish. Indeed $B_q^j=0$ for $q<0$ or $j>q$
by the cycle complex. Otherwise $B_q^j\otimes\Q$ is an Adams
eigenspace in $K_{2q-j}(E)\otimes\Q$. The two indices $2q-j$
are $2n-2$ and $2n$, both positive and even. These rational
$K$-groups vanish by \cite[Proposition~12.2]{Borel} and
\cite[\S1.1 and (1.6.3)]{DG}.
The $\ell$-torsion of $B_q^j$ is a quotient of motivic cohomology with
$\mathbb F_\ell$ coefficients in degree $j-1$. Comparison in
degree $j-1\le q$ gives zero since this degree is negative or at
least three. Here we use $i\in E$, so that $E$ has no real places
and the higher cohomology in question vanishes at every prime,
including two \cite[Theorem~I.4.10(c), with all places]{ADT}.
Vanishing after rationalization and absence of elements of prime
order give integral vanishing. Thus $B_n^1$ survives and is a
subquotient of $K_{2n-1}(E)$.
By localization and the vanishing of the positive even $K$-groups
of finite fields, the latter group is a quotient of the finitely
generated $K_{2n-1}(\OO_E)$
\cite[\S5, corollary to Theorem~5]{Qloc},
\cite[Theorem~8]{Qfin}, \cite[Theorem~1]{Qint}.

Take $A=B_n^1$ for $n\ge2$. In either case apply (Z) to each
$c_j$ and choose a continuous cocycle $z_j$ representing the
resulting lift of the realization of $m_j\xi_j$ to $H^1(E,\Z_2(n))$.
For every $a\ge1$ the class of $z_j\bmod 2^a$ is the image of
$c_j\bmod 2^aA$ under the injection above, given by Kummer theory
when $n=1$.

It suffices to test the rescaled classes since $m_j\ne0$ in $\Q_2$.
If $\sum b_jz_j$ is a coboundary over $\Q_2$, multiply the relation
by a common power of two to make both the coefficients and the
vector giving the coboundary integral. Write $b_j$ for the scaled
coefficients. Reduction for every $a$ and the injections above give
\[
 \sum_j (b_j\bmod 2^a)c_j=0\qquad\text{in } A/2^aA .
\]
Pass to $A\otimes\Z_2=\varprojlim_a A/2^aA$ and invert two.
Independence survives scalar extension, so all $b_j$ vanish. The
reduction argument proves \eqref{ext} for arbitrary $2$-adic linear
combinations.

\subsection{The arithmetic group}
We use the density argument of \cite[Proposition~4.2]{Odd},
with \eqref{ext} in all positive degrees.
Fix a rational basis of $V_{\B}=\omega_{\B}(V)$. Since $V$ generates
$\CC$, this realizes $H_{\B}=\Aut^\otimes(\omega_{\B}|_{\CC})$
as a closed subgroup of $\mathrm{GL}(V_{\B})$. Use (Z) to transport
the action of $\Gal(k/E)$ to $V_{\B}\otimes_\Q\Q_2$ in this same basis.
Its Zariski closure $D$ lies in $H_{\B,\Q_2}$ by tensor compatibility.
Comparison on the cochain diagrams and naturality under the
subquotients in Sections~A.1--A.3 give exactly the Betti marking
of (M) over the common field of presentation.

The cyclotomic character has infinite image, so the Tate
character maps $H_{\B}$ onto $\Gm$. The kernel
$U_{\B}$ of the Tate character acts trivially on graded pieces and is
unipotent. In characteristic zero $U_{\B}$ is geometrically
connected, as is $H_{\B}$.
Choose a rational Levi splitting $s$, with $t\in\Gm$ acting
as $t$ on $\Q(1)$. The action of the torus on
$\Lie U_{\B}$ has positive Tate degrees by strict weight lowering.
We use \cite[(A.13.1)]{DG} in the form
\begin{equation}\label{forms}
 \Ext^1_{\CC}(\Q(0),\Q(n))=
 \Hom_{\Gm}(U_{\B}^{\ab},\Q(n)).
\end{equation}
Indeed, on a torus-invariant lift of $1$ the displacement by a
unipotent element is additive and equivariant. Conversely such
a form $\lambda$ gives the extension on the torus-split sum.
Writing the Galois image as $\rho(\sigma)=u_\sigma s(t_\sigma)$,
the cocycle on this lift is $\sigma\mapsto\lambda(\bar u_\sigma)$,
where the bar denotes abelianization. Changing the lift adds a
coboundary. Taking weight spaces for a split torus commutes with
extension to $\Q_2$, so every homogeneous $2$-adic form gives
precisely the corresponding linear combination in \eqref{ext}.

The group $D$ maps onto $\Gm$. The
image of $D\cap U_{\B,\Q_2}$ in the abelianization
is a torus-stable vector subspace since inner conjugation by
$U_{\B}$ acts trivially there. A proper subspace would have a
nonzero homogeneous $2$-adic annihilator. The extension given by
this form in \eqref{forms} would be trivial on the kernel of
$D\to\Gm$, hence split on $D$ by semisimplicity of torus
representations. The resulting Galois extension class would vanish, contrary to \eqref{ext}.

Thus $\Lie(D\cap U_{\B,\Q_2})$ surjects onto the abelianization
of $\mathfrak n=\Lie U_{\B,\Q_2}$. The length-$h$ brackets
of any lifts of a spanning set span
$\Gamma^h\mathfrak n/\Gamma^{h+1}\mathfrak n$ by multilinearity.
Nilpotence now gives the entire Lie algebra. By the unipotent Lie
correspondence \cite[Theorem~14.37]{Milne}, $D$ contains the
unipotent kernel and hence equals $H_{\B,\Q_2}$.
Density persists under every finite extension of $E$, since
finitely many translates of a proper closed subgroup cannot
cover a geometrically connected algebraic group.

\begin{proof}[Conclusion of the proof of Proposition~\ref{orbit}]
Over the common field of presentation the connected arithmetic
closure is still $D$. Thus the rational group $G$ of (M) satisfies
\[
 G_{\Q_2}=D=H_{\B,\Q_2}
       \quad\text{inside }\mathrm{GL}(V_{\B}\otimes_\Q\Q_2).
\]
Faithful scalar extension gives $G=H_{\B}$ in the fixed Betti
basis. Use a rational basis of $\omega(V)$ for the de Rham side
via \cite[Proposition~2.10]{DG}. In these bases $c^{-1}=P$ and
\[
 H_{\B}(\C)P=T(\C)=P\Aut^\otimes(\omega|_{\CC})(\C).
\]
The tensor generator $V$ embeds the torsor as a closed subscheme
of the space of invertible matrices
\cite[Theorems~2.11 and 3.2, Proposition~2.21]{DM}.
Clear a determinant power in a regular function vanishing at $P$.
By (M) the resulting polynomial vanishes on the whole orbit. Smoothness of the torsor
then gives zero in $k[T]$.
\end{proof}

\section{Absolute convergence with both bounds preserved}\label{analytic}
Absolutely convergent series generate the path algebras even at
tangential endpoints. The proof uses neither \textup{(M)} nor
\textup{(Z)}.

\begin{proposition}[Generation by series]\label{absolute}
For $r,n\ge0$ the algebra $\mathcal A_{r,n}$ of Theorem~\ref{structure}
is generated over $L$ by absolutely convergent series \eqref{series}
with
\[
 1\le d\le r,\qquad |\bs|\le n,\qquad s_1\ge2,\qquad
 z_j\in k^\times,\qquad |z_1\cdots z_j|\le1\quad(1\le j\le d).
\]
In particular $F_r=K_r$ for every $r$.
\end{proposition}

\subsection{Taking constant terms of functional identities}
For nonzero algebraic arguments put $a_0=1$ and
$a_j=(z_1\cdots z_j)^{-1}$. Write $P(\bs;\bz)$ for $(-1)^d$ times
the path coefficient \eqref{code} to one, with a chosen branch
and a tangent at one if needed. The path coefficient exists even where
\eqref{series} diverges. We need an endpoint estimate to apply
identities of functions to these coefficients.

\begin{lemma}[A common angular deformation]\label{angular}
Let $c_1,\ldots,c_d$ be nonzero integers of the same sign and put
$z_j(t)=z_j\exp(i c_j t)$ as $t\downarrow0$.
Write $w=|\bs|$. On the branch given by the straight path to one
for $t>0$ the multiple polylogarithm has an expansion
\begin{equation}\label{angle}
 \sum_{h=0}^w b_h(\log t)^h+
 O\bigl(\sqrt t\,(1+|\log t|)^C\bigr),
 \qquad b_h\in\mathcal A_{d,w},
\end{equation}
for some constant $C$. If $w>d$, then
$b_0-P(\bs;\bz)\in\mathcal A_{d,w-1}$.
\end{lemma}
\begin{proof}
The moving poles are $a_j\exp(-i C_jt)$ with
$C_j=c_1+\cdots+c_j$. At any interior collision on the real
segment all approaching poles lie on one side. Make fixed
small detours on the opposite side, preserving the path class.
Split the final straight part at $1-\sqrt t$ and use composition.

\noindent\textbf{Step 1. Estimate the integral away from the endpoint.} On the first part replace all moving
poles by their limits. Near zero split off a fixed short segment
inside all pole radii. All nonempty words integrated on that
initial segment are suffixes of \eqref{code}, so they end in a
nonzero letter. The geometric expansion is analytic in the moving
poles there. Away from the endpoints the error in each form is
$O(t)$. Near one its $L^1$ norm is bounded by
$O(t\int_{\sqrt t}^1 u^{-2}\,\dd u)=O(\sqrt t)$.
Each individual form on the remaining segment has norm
$O(1+|\log t|)$. Telescoping products bounds the iterated integral
error by a sum of products of one error norm and the other
individual norms. The resulting bound gives the remainder in \eqref{angle}.
The resulting fixed path has a polynomial expansion in
$\log\sqrt t$ with constant given by the tangent $-1$ at one.
The remainder has the same bound, by integrating the residue
form $\dd u/u$ and the regular forms successively.

\smallskip
\noindent\textbf{Step 2. Rescale near the endpoint.} On the last part each letter except a
pole tending to one has norm $O(\sqrt t)$. For the remaining
letters set $u=(1-x)/t$ in the integration coordinate $x$.
The forms of the remaining letters become
\[
 \frac{\dd u}{u-i C_j+O(t)},\qquad t^{-1/2}\ \longrightarrow\ 0 .
\]
Replacing the denominator by $u-i C_j$ costs $O(t)$ in $L^1$
because $C_j\ne0$ and $\int_0^\infty(1+u^2)^{-1}\dd u$ is finite.
The norms of the forms are $O(1+|\log t|)$. Split at $u=1$ and set $v=1/u$
on the unbounded piece. The forms there become
$\dd v/(v-1/(i C_j))-\dd v/v$.
The expansion at zero on this piece and reversal of the bounded
piece now use only algebraic labels and tangents. Coefficients
from a final word of length $l$ have weight and depth bounded
by $l$. Only nonzero letters from the original word contributed
to this piece, so the depth bound survives. The logarithm degree
is at most the length on each piece.

If $w>d$, the word contains $X$. Every nonempty final piece
contributing to the constant is therefore a proper part of the
word. The corresponding products lie in $\mathcal A_{d,w-1}$.
The empty final piece gives the limiting tangential coefficient
with the detours chosen above. A change of branch or tangent
costs a letter in a local exponential, as in the proof of
Proposition~\ref{upper}. All remaining path factors have smaller
weight and depth at most $d$. This proves the last assertion.
\end{proof}

\subsection{Reduction to the radial convergence region}
\begin{proof}[Proof of Proposition~\ref{absolute}]
Write $\mathcal S_{r,n}$ for the indicated algebra of series.
The numerator in \eqref{series} is a product of prefix products
raised to positive gaps, so has absolute value at most one.
The inner harmonic sums at outer index $m$ are
$O((1+\log m)^{d-1})$. Thus $s_1\ge2$ suffices for absolute
convergence. Lemma~\ref{words} gives one inclusion.

For the converse induct on the weight $n$ and then on the depth
$d$ of a word at that weight. We prove membership in
$\mathcal S_{d,n}$ for this word, so the induction at smaller
weights keeps their individual depth bounds. Weight one and pure $X$ words are
in $L$. At the induction step put
\[
 D=L[\mathcal A_{d,n-1},\mathcal A_{d-1,n}]\subseteq\mathcal S_{d,n}.
\]
All congruences below are modulo the additive subgroup $D$.
We use only addition and rational scalar multiplication of such
congruences.

\noindent\textbf{Step 1. Normalize the word and the path.} We reduce to words of the form
\eqref{code} with $n>d$. By the path-change calculation in
the proof of Proposition~\ref{upper}, changing a branch or
tangent adds an element of $\mathcal A_{d,n-1}\subseteq D$.
A path ending at a tangent at zero
is a loop followed by local transport, so the same argument
covers that endpoint.
Scale a nonzero endpoint to one. If $n=d$, translate a pole
occurring in the word to zero. Factor the translated path
through the unit tangent there, using an inverse path for the first
part. Explicitly, with $\gamma_0,\gamma_1$ from the new tangent
to the translated start and end, a series for the composite is
$x_{\gamma_1}x_{\gamma_0}^{-1}$. The length-$n$ terms from a
single factor use the translated word or its reversal up to sign.
Both contain $X$ at every occurrence of the chosen pole, since
there was no $X$ before translation. All other terms are products
of factors of smaller length. Both types are covered by induction. Any ordinary
endpoint at a missing puncture may be treated tangentially since
the original forms are regular there.

Now take $n>d$. To eliminate a trailing run of $h>0$ copies of
$X$, shuffle one $X$ with the word with its last letter removed.
The product is in $D$, the target appears $h$ times, and the other
shuffles have shorter trailing runs. We reach \eqref{code}.

\smallskip
\noindent\textbf{Step 2. Bound the full product by inversion.} Set all $c_j=1$ in Lemma~\ref{angular}. For small
$t>0$ every nonempty subset product avoids the positive real ray,
since a product of $a$ variables acquires the factor $\exp(iat)$.
Only on this common open set do we apply Panzer's inversion formula
\cite[Theorem~1.3, (1.8)--(1.10) and (2.9)]{Panzer}, reversing
both arguments and indices to pass to our order. The inversion formula
expresses the difference of the function and $(-1)^{n-d}$ times its
value
at componentwise reciprocals by products of logarithms, Tate
periods and polylogarithms of total depth $<d$ and weight at most
$n$. In \cite[(2.9), Theorem~2.5]{Panzer} the arguments of each
lower-depth factor are products over disjoint consecutive blocks.
There may be gaps between blocks, so a prefix product can skip
variables. Our subset condition ensures that every such factor
admits the straight path.

The cut domain in \cite[(1.10)]{Panzer} need not be connected.
We explain why the proof of \cite[Theorem~2.5]{Panzer} applies
on each component of our open set. In Panzer's order fix
$z_2,\ldots,z_d$ and replace $z_1$ by $\rho z_1$ for $\rho>0$.
The subset condition persists along this ray and under deletion
or merger of adjacent arguments. Induct on weight and, at equal
weight, on depth. Equations (2.20)--(2.21) and Lemma~2.2 of
\cite{Panzer} give a primitive of the derivative in $z_1$ of depth
at most $d-1$. The difference between the inversion expression and
this primitive is constant along the ray. By (2.15) and (2.9)
it is a polynomial in $\log(-\rho z_1\cdots z_d)$ up to $o(1)$ as
$\rho\downarrow0$, since direct polylogarithm factors involving
$\rho z_1$ are $O(\rho)$. The logarithm equals
$\log\rho+\log(-z_1\cdots z_d)$, so the polynomial is constant.
Its constant coefficient involves only the remaining variables,
and reciprocal terms of unchanged weight in (2.15) have smaller
depth. This determines the integration constant on the same ray.

Returning to our deformation, in the depth-$d$ reciprocal
term all factors are $\exp(-it)$. Thus each occurrence satisfies
the same-sign condition of Lemma~\ref{angular}. The lemma puts every
expansion coefficient of a lower-depth factor in $D$,
even if its weight equals its depth. We use the stronger assertion
about $b_0$ only for the two terms of depth $d$, where $n>d$.
The remainder in \eqref{angle} is $o(1)$ even after multiplication
by any fixed power of $\log t$. Hence constant terms respect products.
The logarithms of signed products have constant terms in $L$,
since the limiting products are nonzero and algebraic.
We get
\[
 P(\bs;\bz)\equiv(-1)^{n-d}P(\bs;\bz^{-1})\pmod D .
\]
We may now take $|z_1\cdots z_d|\le1$.

\smallskip
\noindent\textbf{Step 3. Bound all prefix products.}
Consider the paired letters $(s_j,z_j)$. For any split of this
list into nonempty consecutive parts $U,V$, let
$\operatorname{Sh}(U,V)$ be their order-preserving interleavings
with multiplicities. We have
\begin{equation}\label{stuff}
 \sum_{\sigma\in\operatorname{Sh}(U,V)} P(\sigma)\equiv0\pmod D ,
\end{equation}
where $P(\sigma)$ uses the two lists read from the paired letters.
Indeed multiply the two deformed series, first scaling each
variable by a small common positive radius. Sorting the summation
indices gives the interleavings and terms with ties, in which
exponents add and arguments multiply. Continue the radius to one.
No pole crosses the integration segment since each relevant product
avoids the positive ray. Both original factors and all terms with
ties have smaller depth. Each surviving interleaving has the
same weight $n>d$ and undergoes a deformation of the type in
Lemma~\ref{angular}. Taking constant terms proves \eqref{stuff}.

Let $p_0=1$, $p_j=|z_1\cdots z_j|$. If $M=\max_j p_j>1$, split
immediately after the last occurrence of $M$. The split is
interior since $p_0,p_d\le1$. Every nonempty prefix of $V$ has
modulus product strictly below one. In any interleaving, once
a letter of $V$ appears the running product is strictly below $M$,
since the part from $U$ is at most $M$. Every interleaving other
than the concatenation therefore has smaller maximum, or the same
maximum attained fewer times. In particular the concatenation
occurs only once. Descent on the finite set of permutations via
\eqref{stuff} leaves only orders with all $p_j\le1$.

\smallskip
\noindent\textbf{Step 4. Ensure absolute convergence.}
All poles now have modulus at least one. If the word begins with
nonzero letters, write it as $uXv$ with $u$ the whole initial
nonzero run. Shuffle $u$ with $Xv$. The product is in $D$ by
smaller weight. The concatenation appears once and all other
terms have shorter initial nonzero run. The words still end in
a nonzero letter and the pole moduli have not changed. Iteration
leaves words beginning with $X$. The radial values of the remaining words are precisely
the absolutely convergent series in the proposition, up to the
sign in Lemma~\ref{words}. The induction on weight and depth is complete.

Taking fraction fields and then the union over weights proves
$F_r\subseteq K_r$. Lemma~\ref{words} gives the converse for
all convergent series in the definition of $K_r$.
\end{proof}

\section{Independent families over prescribed fields of labels}\label{labelbounds}

For $K\subseteq k$ a subfield let $\Phi(K)$ be generated over $L$
by the coefficients of paths whose punctures, endpoint and tangent
scalars lie in $K$. For a collection $\mathcal K$ of such fields put
$B(\mathcal K)$ equal to the compositum of the $\Phi(K)$ with
$K\in\mathcal K$, with $B(\varnothing)=L$. The restriction is
on each path separately. We show how to fix all these additional
paths while varying the values in Theorems~\ref{cyclo} and~\ref{orderedthm}.

\subsection{Separating cyclotomic values by their fields of definition}\label{fieldslabels}
We return to the two cyclotomic families in \eqref{AB}. For an
integer $l\ge2$ put $D_l=\Q(\sqrt{2})$ for odd $l$ and
$D_l=\Q(\sqrt{-2})$ for even $l$.

\begin{proposition}[Cyclotomic values over prescribed fields]\label{higherfields}
Assume \textup{(M)} and \textup{(Z)}. Fix $r\ge0$, $N\ge2$ and a
collection $\mathcal K$ of subfields of $k$. From the
cyclotomic entries of Theorem~\ref{cyclo} with $d>r$ and $n\ge N$
retain the following.
\begin{enumerate}
\item Keep the $A(w)$ if $i\notin K$ for every $K\in\mathcal K$.
\item Keep $B(v)$ if for each $K\in\mathcal K$ some letter $(l,-)$
of $v$ satisfies $D_l\not\subseteq K$.
\end{enumerate}
The retained entries are jointly algebraically independent over
$B(\mathcal K)F_rW_{N-1}$. The real replacements of
Corollary~\ref{real} are also allowed.
\end{proposition}
\begin{proof}
Take a finite Galois extension $E/\Q$ containing $\xi$ and all
labels in the proposed relation. Invert a sufficiently large
Galois-stable finite set of places. By \cite[\S2.17]{DG} the
group $G=\Gal(E/\Q)$ acts on the rational graded Lie algebra by
relabeling, compatibly with restriction to levels four and eight.
Extend this action complex linearly. Suppose a class in the
abelianization at one of these levels transforms by a quadratic
character $\chi$ of $G$. Choose a homogeneous lift $D$ by
\eqref{quot}. The average
\[
             D_\chi=|G|^{-1}\sum_{g\in G}\chi(g)\,gD
\]
still lifts the class and satisfies $gD_\chi=\chi(g)D_\chi$.

For a base path whose labels generate $K_0\subseteq E\cap K$,
$K\in\mathcal K$, the group $\Gal(E/K_0)$ acts trivially on
its graded fiber by \cite[Proposition~2.18]{DG}. If the quadratic
field of $\chi$ is missing from $K$, some $g$ in this subgroup
satisfies $\chi(g)=-1$. The two directions $D_\chi$ and $gD_\chi$
act identically on this path and are negatives of each other.
Thus $D_\chi$ vanishes on the entire path object for every branch.

For $A(w)$ use the path to $i$ with pole one. At level four the
abelianization in each degree $l\ge2$ has one generator. Put
$u=2^{l-1}$. In the notation of \eqref{table} its two components
are $(E_{l,+},0)$ for even $l$ and
$((1-u)E_{l,+},2u^2 E_{l,+})$ for odd $l$. We use
\cite[(3.10.5), \S3.11 and Lemma~4.3]{D} to fix the normalization.
Indeed the projected coordinates are $x_{-i}$ and $x_1$. For odd
$l$ take $x_i=x_{-i}=1-u$. Distribution gives
\[
 x_{-1}=u(x_i+x_{-i})=2u(1-u),\qquad
 (1-u)x_1=u x_{-1},\qquad x_1=2u^2 .
\]
The coefficient $2u^2$ differs from the odd-degree second entry printed
in \cite[Table~4.8, $N=4$, $M=1$]{D}. The proof uses only the evenness
of $x_1$.
Inversion of the root of unity multiplies the first coordinate
by $(-1)^{l-1}$ by \cite[Theorem~6.8(ii), (6.8.1)]{DG}.
For every even letter take the lift for the character of $\Q(i)$.
Each selected word contains such a letter. Modulo two the first
components are $E_{l,+}$ and the second components vanish.
Thus the Lyndon calculation in Theorem~\ref{cyclo} gives an
invertible matrix directly on the uncolored rows.

For $B(v)$ use the difference of the two classes in
\eqref{table} for each minus letter, in the order minus then plus.
The automorphism $\xi\mapsto-\xi$ interchanges the coordinates,
and inversion multiplies both by $(-1)^{l-1}$ by the same parity
formula. The difference has eigenvalues $-1,(-1)^{l-1}$, the
signs on $\xi+\xi^{-1}=\sqrt{2}$ for odd $l$ and on
$\xi-\xi^{-1}=\sqrt{-2}$ for even $l$. Use the corresponding
lift. Plus letters need no projection. The leading calculation
\eqref{diff} is unchanged since commutators at these levels raise
depth by at least two. The triangular matrix remains invertible
on the matching subset of rows and columns.

For each base path, one factor in every retained bracket acts
by zero on the whole path object. The bracket therefore vanishes
on the same object. Lemma~\ref{criterion} proves independence
for each family. For the colored rows, adjoining $\Q(i)$ to
$\mathcal K$ preserves the hypothesis because $\Q(i)$ contains
neither quadratic field. The enlarged base contains every
$A(w)$, so independence of the colored rows over the enlarged
base gives joint independence over the original base.
For real replacements the descent in the proof of
Corollary~\ref{real} keeps $B(\mathcal K)$ in the base throughout.
\end{proof}

\subsection{Dense arguments over a number field}\label{numberfields}
For a number field $K\subseteq k$ define
\[
 B_K=B\bigl(\{J\subseteq k\text{ a subfield}\mid K\not\subseteq J\}\bigr).
\]
In particular $B_\Q=L$. We seek many values defined over $K$ that
remain independent over $B_K$. Let $P$ be the normal closure of
$K$ and put $G=\Gal(P/\Q)$.
For a finite extension $E/D$ let $c(E/D)$ be $[E:D]-1$,
except that for an abelian extension we take the minimum number
of generators of $\Gal(E/D)$.

\begin{theorem}[Separation by the field of the poles]\label{densefields}
Assume \textup{(M)} and \textup{(Z)}. There is a countable list
of distinct poles in $K$, dense in $(1,\infty)$ for $K\subseteq\mathbb R$
and in $\{z\in\C:|z|>1\}$ otherwise. Every real conjugate of a pole
is greater than one and every other conjugate has modulus greater
than one.

\emph{Weight bounds.} For any tower $\Q=K_0\subsetneq\cdots\subsetneq K_a=K$ take
\[
 t=\sum_{j=1}^a c(K_j/K_{j-1}).
\]
In particular $t=[K:\Q]-1$ always suffices, and for abelian
$K/\Q$ we may take the minimum number of generators of $G$.
For solvable Galois $K/\Q$ we may take
$t=\lfloor\log_2[K:\Q]\rfloor$.

\emph{Orders of the poles.} Fix $r\ge0$, $N\ge2$. Prescribe one first pole in each nonempty
finite subset. For subsets of size $d>r$ take all orders
$\ba=(a_1,\ldots,a_d)$ with this first pole. The values
\[
 \Li_{\bs}(1/a_1,a_1/a_2,\ldots,a_{d-1}/a_d),\qquad
 \bs\in\Z_{>0}^d,\qquad |\bs|\ge\max(N,2d,t),
\]
are jointly algebraically independent over $B_K F_rW_{N-1}C_{N-1}$.
For $|\bs|\ge\max(N,2d,t+1)$ one may also take all the lists obtained by
applying the automorphisms of $K/\Q$, transporting the prescribed
first poles. If $B_K$ is replaced by the compositum of $b$ specified
fields $\Phi(J)$ with $K\not\subseteq J$, one may use $t=b$.

\emph{Several number fields.} For any set $\mathcal K$ of distinct number fields, take one such
family for each $K\in\mathcal K$, using its bound $t$ for $B_K$ and
the same $r,N$. The families, including the automorphic lists
in the indicated weights, are jointly algebraically independent
over $B(\mathcal J)F_rW_{N-1}C_{N-1}$ whenever no
$J\in\mathcal J$ contains any $K\in\mathcal K$.
Thus at depth $d$ the original lists for all fields of degree
at most $2d+1$ can be used together from weight $\max(N,2d)$.
All cyclic fields, including their automorphic lists, can be
used together from the same weight.

\emph{Dense argument tuples.} For each $d\ge1$ there is a
countable set $\mathcal D_d(K)\subset K^d$ dense in $(0,1)^d$
if $K\subseteq\mathbb R$ and in the open unit polydisc otherwise.
Let $t$ be a bound for the full field $B_K$.
For each $n\ge1$ consider the family
\[
 \Li_{\bs}(\bz),\qquad \bz\in\mathcal D_d(K),\quad
 \bs\in\Z_{>0}^d,\quad |\bs|=n.
\]
The family is algebraically independent over $B_KF_{d-1}W_{n-1}$
whenever $n\ge\max(2d,t)$.
If $t\le2d$, the rank of the displayed family over
$B_KF_{d-1}W_{n-1}$ is zero for $1\le n<2d$ and $\aleph_0$
for every $n\ge2d$.
\end{theorem}
\begin{proof}
\noindent\textbf{Step 1. Separate conjugate differences.}
For a finite segment let $e$ run over the differences up to sign
between $0,1$ and the poles, omitting $1-0$. Write $\iota$ for
the chosen inclusion of $K$ into $P$. For every $e$ we require
a rational linear combination $\nu_e$ of finite valuations on
$P$ with
\begin{equation}\label{dualemb}
 \nu_e(\sigma e')=\mathbf 1_{e=e'}\,\mathbf 1_{\sigma=\iota}
 \qquad(\sigma:K\hookrightarrow P).
\end{equation}
The functionals may depend on the segment.

To construct the list we need arbitrarily large rational primes
$p$ with a prime of $P$ at which a prescribed finite list reduces
into $\mathbb F_p$. Choose an integral primitive element $\theta$
of $P$ with minimal polynomial $f$. Infinitely many primes divide
the nonzero integers $f(c)$, $c\in\Z$. Otherwise, with $M$ the
product of the finitely many possible primes, the integer
$f(c+M f(c)v)/f(c)$ would be $1$ modulo $M$ and have absolute
value greater than one for large $v$, a contradiction. At a new
prime divisor of $f(c)$ some conjugate of $\theta$ reduces to $c$.
Conjugate the prime of $P$ so that $\theta$ itself does so.
Writing the specified elements as rational polynomials in $\theta$
now proves the claim upon excluding denominator primes. We can
also exclude the primes below the zeros and poles of any finite
list of nonzero elements.

Take an integral primitive element $\alpha$ of $K$ and put
$u=[K:\Q]$. For every old position $v$, including $0,1$, take a
different prime $p_v$ as above with a chosen prime $\mathfrak p_v$
of $P$. Keep the conjugates of $\alpha$ distinct modulo each prime
and preserve all inequalities between distinct old positions and
their conjugates. Seek
\[
 a=D^{-1}\sum_{j=0}^{u-1}m_j\alpha^j,\qquad
 D\equiv1\pmod{\prod_v p_v}.
\]
At $\mathfrak p_v$ prescribe $a\equiv v$ and prescribe every
$\sigma(a)$ for $\sigma\ne\iota$ to avoid all old residues.
The primes can be chosen larger than the number of forbidden
residues. Interpolation at the $u$ distinct residues of
$\sigma(\alpha)$ determines the $m_j$ modulo $p_v$. The Chinese
remainder theorem combines the conditions. Thus $\mathfrak p_v$
detects the difference $a-v$ alone among the differences and
their conjugates introduced so far. Indeed $a\ne v$ already
follows by reducing at $\mathfrak p_w$ for any old $w\ne v$.
If $g\in G$ extends $\sigma$, then $g\mathfrak p_v$ detects
$\sigma(a-v)$ alone, by applying $g^{-1}$ to all the differences.
Ordering by stage gives a triangular
valuation matrix with nonzero diagonal, proving \eqref{dualemb}.

The powers of $\alpha$ form a real basis after taking all real
embeddings and one from each conjugate complex pair, by the
Vandermonde determinant on all embeddings. Increasing $D$ in
the indicated progression makes the mesh of each $m_j/D$ tend to
zero. We can therefore meet the stated open conditions in every
embedding, avoid earlier moduli and visit a countable basis of
open sets in the chosen embedding. For a nonreal inclusion take that inclusion as the representative
of its conjugate pair. The construction gives a dense list.

\smallskip
\noindent\textbf{Step 2. Fix the base paths.}
A composition series of a finite solvable group has cyclic
factors of prime order. Its fixed fields give the logarithmic
bound since each step costs one and has degree at least two.

Take a finite relation and a Galois number field $E$ containing
$P$, $i$ and all the data. Put $\Gamma_j=\Gal(P/K_j)$, so
$\Gamma_0=G$ and $\Gamma_a=\Gal(P/K)$. Use the degree-one functionals
\[
 \lambda_{e,g}(x)=[E:P]^{-1}\nu_e(gN_{E/P}x),\qquad g\in G.
\]
By \eqref{dualemb}, $\lambda_{e,g}(e')$ is one if $e'=e$
and $g\in \Gamma_a$, and zero otherwise.

For a selected path from $\Phi(J)$ with $K\not\subseteq J$,
let $J_0$ be the field generated by its labels.
Since $K\not\subseteq J_0$, some $\tau\in\Gal(E/J_0)$
restricts to $u\in G\setminus \Gamma_a$. For $x\in J_0^\times$,
\[
 uN_{E/P}x=N_{E/P}(\tau x)=N_{E/P}x .
\]
Thus $\lambda_{e,gu}=\lambda_{e,g}$ on $J_0^\times$ for every $g$.
For $b$ specified fields, group the selected labels in each field
into one $J_0$ and use one choice $\lambda_{e,1}-\lambda_{e,u}$
per field. Each choice is dual to $e$ on the target differences.

For the full base $B_K$, group the paths by the unique step
$j$ with $u\in \Gamma_{j-1}\setminus \Gamma_j$. For $g\in \Gamma_{j-1}$ put
\[
 M_{e,g}=\frac1{|\Gamma_a|}\sum_{h\in \Gamma_j}\lambda_{e,hg}.
\]
The average depends only on $\Gamma_j g$ and equals $M_{e,gu}$ on $J_0^\times$.
On a target difference $e'$ its value is one if $e'=e$ and
$g\in \Gamma_j$, and zero otherwise, since exactly $|\Gamma_a|$ terms
survive when $g\in \Gamma_j$ and $e'=e$.
Take $M_{e,1}-M_{e,g}$ for one representative of each coset
other than $\Gamma_j$. These $[K_j:K_{j-1}]-1$ choices are dual to
$e$, and the one for $\Gamma_j u$ vanishes on $J_0^\times$.

For an abelian step use instead $c(K_j/K_{j-1})$ characters
$\chi$ of $A=\Gamma_{j-1}/\Gamma_j$ with trivial common kernel, one
faithful character on each cyclic factor in an invariant factor
decomposition. The sum
\[
 \sum_{\bar g\in A}\chi(\bar g)M_{e,g}
\]
is dual to $e$ by the identity term. Some $\chi$ is nontrivial
on $\bar u$, so translation by $\bar u$ shows that its sum
vanishes on $J_0^\times$. To obtain a rational functional, apply
$[F:\Q]^{-1}\operatorname{Tr}_{F/\Q}$ to the coefficients of
each sum, where $F=\Q(\chi)$ is the field of character values.
This fixes the target values zero and one and preserves vanishing
on $J_0^\times$. Thus for each selected path with labels in an
allowed $J$, one of the $t$ choices acts by zero on its entire
module by \eqref{kummer}, uniformly in $e$. For $K=\Q$ there
are no such $J$ and the empty tower gives $t=0$.

\smallskip
\noindent\textbf{Step 3. Preserve the target matrix.}
The construction in the proof of Theorem~\ref{orderedthm} uses
only the functionals dual to the differences to determine the
action on the prescribed paths. No order on the poles or on the
ground field enters the bracket calculation. At endpoint one use
the same directions at weight $n=|\bs|$, expanding each linear combination, including $H_*$, into Lie
monomials in the duals of differences. Each monomial has $n$
degree-one entries and $d$ disjoint degree-two brackets.
Assign the $t$ choices above to different occurrences, using the
appropriate dual $e$ at each occurrence, and use $\lambda_{e,1}$
elsewhere. By \eqref{kummer} the actions on the entire chosen
list are unchanged. For each path in Step~2 at least one entry
acts by zero, so the whole monomial does too. Different paths can
use different vanishing entries.

For the list transformed by $\rho\in\Aut(K/\Q)$, extend $\rho$
to $\tilde\rho\in G$. Start Step~2 with
$\nu_e\circ\tilde\rho^{-1}$ as the dual for $\rho e$. Explicitly,
\[
 \lambda^\rho_{e,g}(x)=[E:P]^{-1}
       \nu_e\bigl(\tilde\rho^{-1}gN_{E/P}x\bigr).
\]
Since $\tilde\rho$ normalizes $\Gamma_a$, the value of
$\lambda^\rho_{e,g}$ on $\rho e'$ is
$\mathbf 1_{e=e'}\mathbf 1_{g\in \Gamma_a}$. The equality for $gu$ and
$g$ on $J_0^\times$ still holds with the same $u$. Thus all
averages can be formed with the original tower. For $n\ge t+1$
a spare occurrence of $\lambda^\rho_{e,1}$ kills every other
automorphic list by \eqref{dualemb}. The matrices for different
lists therefore form separate diagonal
blocks. The original prescribed-order rank calculation applies
to each block. The prefix products are $1/a_j$, so the series
are absolutely convergent and Lemma~\ref{words} applies.

The $d$ disjoint brackets fix $F_r$ by \eqref{depth}. On a
standard cyclotomic path every degree-one operator raises depth
by at least one, so the $n$ entries fix $C_{N-1}$. Weight fixes
$W_{N-1}$. Lemma~\ref{criterion} completes the proof.

For the joint assertion choose a maximal field $K$ under inclusion
among the finitely many fields in a proposed relation.
Since $B_K$ contains $B(\mathcal J)$ and the entries from every
other participating field, the single-field assertion and induction
on the number of fields give the result.

To obtain $\mathcal D_d(K)$, prescribe a pole of least modulus
first and retain the tuples with strictly increasing moduli.
For every point $\bz$ of the cube or polydisc with nonzero
coordinates, $a_j=(z_1\cdots z_j)^{-1}$ gives $1<|a_1|<\cdots<|a_d|$.
Approximating each $a_j$ by a pole therefore gives argument
tuples arbitrarily close to $\bz$. Such points $\bz$ are dense.
Take $r=d-1$ and $N=n$ for independence. The family is countably
infinite in these weights, and Theorem~\ref{sharp} gives rank zero
below $2d$.
\end{proof}

\section{Changing the base field for ordinary values}\label{baseproofs}
The following proofs use the ordinary coordinates of
Lemma~\ref{realcoords} and the independence statement of
Proposition~\ref{ordvariables}.

\subsection{The rank of all ordinary values of one weight}\label{smallerbase}
\begin{proof}[Proof of the rank formula and pure transcendence in Theorem~\ref{ordsharp}]\leavevmode\phantomsection\label{proofordinaryrank}
We can raise a coordinate of weight $m<n$ to weight $n$ by
multiplying it by an ordinary value of weight $n-m$ whenever
$n-m\ge2$. Recovering generators from these products requires
a separate argument when $\zeta(3)$ is absent from the base field.

Fix $n\ge3$, $r,j\ge0$ and put $B=F_rW_j$.
Let $I_n=\{m\in\Z:3\le m\le n,\ m\ne n-1\}$.
Let $\mathcal Y$ consist of the $y_i$ with $n_i\in I_n$,
$n_i>j$ and $h_i>r$. By Proposition~\ref{ordvariables} these
variables are independent over $B$. The homogeneous expressions
of Lemma~\ref{realcoords} give
\[
 B(\mathcal V_n)\subseteq B(\mathcal Y).
\]
Indeed, all coordinates of weight at most $j$ or length at most
$r$ are already in $B$, and a variable of weight $n-1$ would
need a factor of weight one.

A product of convergent ordinary values of total weight $n$
lies in the rational span of $\mathcal V_n$. Order the summation
indices of the factors, adding exponents at equal indices.
Absolute convergence justifies the partition and each leading
exponent is at least two. Since $\pi^2=6\zeta(2)$, the converse
expressions of Lemma~\ref{realcoords} show that $y_i$ of weight
$n$ already lies in the span of $\mathcal V_n$. For $m=n_i<n$,
we can use the same argument with a factor of weight $n-m$.
For even $n-m$ multiplication by $\zeta(2)^{(n-m)/2}$ raises the weight
to $n$ and division by the same nonzero element of $B$ recovers $y_i$.
An odd difference $n-m$ is at least three. In the odd case
\[
             \zeta(3)y_i\in B(\mathcal V_n)
\]
by inserting the remaining power of $\zeta(2)$. Thus equality
of the fields follows whenever $\zeta(3)\in B$, in particular
if $r\ge1$ or $j\ge3$. For odd $n$, multiplying $\zeta(3)$ by
$\zeta(2)^{(n-3)/2}$ recovers $\zeta(3)$ in $B(\mathcal V_n)$
as well. For $n=4$ the set $I_n$ contains only $4$.

It remains to treat even $n\ge6$ with $r=0$ and $j\le2$.
Here the weight-$n$ products recover pairs of odd-weight
coordinates. The single coordinate
of weight three can be rescaled to $z=\zeta(3)$ by homogeneity
and $\zeta(3)\ne0$. Let $\mathcal Y_e$ and $\mathcal Y_o$ be the
remaining variables of even and odd weights. The preceding products
give the inclusion from right to left in
\[
 B(\mathcal V_n)
    =B\bigl(\mathcal Y_e\cup\{z^2\}\cup\{zy:y\in\mathcal Y_o\}\bigr).
\]
The product $z^2\zeta(2)^{(n-6)/2}$ of weight $n$ supplies $z^2$ after
division in $B$. Conversely every monomial of weight $n$
has an even number of odd-weight factors. Each pair $y,y'$ of
such factors can be recovered as $(zy)(zy')/z^2$, also when one
is $z$. The pairwise products prove the reverse inclusion. Adjoining $z$
gives an algebraic extension equal to $B(\mathcal Y)$. Thus the
displayed field has
transcendence degree $|\mathcal Y|$ and exactly $|\mathcal Y|$
displayed generators, which must be independent. The degree of this adjunction
is exactly two, as simultaneously negating all odd variables
fixes the displayed field and moves $z$. Counting $\mathcal Y$
now gives \eqref{ordinaryrank} in every case.
\end{proof}

\subsection{Ordinary depth and depth at arbitrary algebraic arguments}
\begin{proof}[Proof of Corollary~\ref{firstgap}]\leavevmode\phantomsection\label{prooffirstgap}
Theorem~\ref{signtest} with $d=3$, $n=3d+3$ expresses
$z=\zeta(2,8,1,1)$ as a rational polynomial in $\pi^2$ and the
signed sums generating $S_{2,12}$, without either hypothesis.
The remainder of the proof assumes (M) and (Z).
By \eqref{ordinaryintersection}, $H_r$ uses $\pi^2$ and the
variables with $h_i\le r$, while $M_r$ uses those with $d_i\le r$.
The part of bracket length one has one generator
in each odd weight at least three, with nonzero depth-one motion.
The length-one and depth-one coordinates therefore generate the same
field $H_1=M_1$. At an even weight $n\ge6$ the length-two
part counts unordered pairs of distinct odd weights at least
three summing to $n$. There are $\lfloor(n-4)/4\rfloor$ such
pairs. The depth-two image of the length-two part has dimension
$\lfloor(n-2)/6\rfloor$ by Lemma~\ref{alternants}. Longer
brackets have zero image there. The difference counts exactly
the variables with $h_i=2$ and $d_i>2$. Counting the remaining
independent coordinates proves \eqref{difference} and pure
transcendence.

To identify the missing variable use Brown's weight-twelve
calculation \cite[Examples~8.4--8.5, pp.~560--561]{Brown}.
In his normalization the direction
\[
 [\sigma_3,\sigma_9]-3[\sigma_5,\sigma_7]
\]
has ordinary depth at least four. By \cite[(8.8)]{Brown}
its depth-four term is $691/144$ times the exceptional element
whose coefficient of $x_3^7x_4$ is one. In Brown's polynomial
notation this monomial has exponents $(0,0,7,1)$, corresponding
to the indices $(1,1,8,2)$. Reversing the word gives the indices
$(2,8,1,1)$ in our convention. Changing the sign of
the form at one four times has no effect. Thus this direction
has nonzero motion on $z$. The lifted direction fixes $W_{11}$ by weight and
all ordinary coefficients through depth three by the ordinary
action. Proposition~\ref{orbit} gives transcendence over $M_3W_{11}$.

At weight twelve the only Lie directions have length two.
Indeed odd lengths have the wrong parity and a bracket of four
threes vanishes. The two length-two directions are detected by
$z$ and $\zeta(10,2)$, since the latter has nonzero depth-two
motion by Theorem~\ref{basis} and is fixed by the direction just
used. By \eqref{coordinate}, the two values are invertible linear
combinations of the two weight-twelve coordinates up to polynomials
in lower ordinary weights and $\pi^2$. Both coordinates are
independent over $F_1W_{11}$ by Proposition~\ref{ordvariables}.
The two zeta values therefore generate the weight-twelve algebra
freely over $F_1W_{11}$.

For the cutoff at twelve we must include weight eleven.
Through weight ten all ordinary values lie in $F_2$, hence
$M_{\infty,10}=M_{2,10}$ by \eqref{difference}. Weight eleven
has one length-one coordinate and one length-three coordinate
from the letters $3,3,5$. The single value $\zeta(11)$ detects
the length-one coordinate. The proof of Corollary~\ref{ordpairs}
gives nonzero motion on $\zeta(8,2,1)$ in the length-three
direction. Solving \eqref{coordinate} at eleven
and then twelve gives the asserted formula for $M_{\infty,12}$.
Since $M_{2,12}(z)\subseteq F_2$ and $\zeta(8,2,1)$ is
transcendental over $F_2$, intersecting with $F_2$ removes
precisely this last variable.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{allgaps}]\leavevmode\phantomsection\label{proofallgaps}
The summand in \eqref{difference} at $n=12a$ equals $a$.
Choose a nonzero homogeneous Lie polynomial $P_a$ of pure bracket
length two in the kernel of the depth-two map. The ordinary depth of
$P_a$ is at least four by parity in even weight
\cite[Proposition~4.3]{Brown}. Fix a free generating system
throughout. For $q\ge1$, $a\ge2$, put
\[
 Q_a=(\ad P_1)^{q-1}P_a .
\]
For $r=2q$ the element $Q_a$ has ordinary depth at least $4q$. For
$r=2q+1$ the bracket $[\sigma_3,Q_a]$ has ordinary depth at least
$4q+1$.

Both brackets are nonzero in the free Lie algebra. Indeed in the
free associative algebra on the odd generators, the least words
of $P_1$ and $P_a$ are distinct blocks of length two, since
their weights differ. In the expansion of $Q_a$, products with
the second block in different positions have distinct least
words. The least word survives and contains a letter other than three by
weight. Prefixing and suffixing three give distinct words, so the
bracket of odd length also survives.
In either case the resulting Lie polynomial is of pure length
$r$ and nonzero modulo $\Gamma^{r+1}$.

The simultaneous basis therefore has a vector with $h_i=r$
and $d_i\ge b_r$ in each of these distinct weights. The corresponding
coordinate $y_i$ belongs to $H_r$. By Proposition~\ref{ordvariables} all
variables
with $h_i\ge r$ are independent over $F_{r-1}$. Adjoining
$M_{b_r-1}$ adds only those among them with $d_i<b_r$.
Thus the indicated $y_i$ remain independent over the compositum.
The same description by subsets of variables proves pure
transcendence for both extensions. Countability completes the proof.
\end{proof}

\section*{Acknowledgments}
The author used Codex (GPT-6.3 Astra) to develop and
check proofs, compute the ranks of Ihara bracket matrices in low
weights, check citations against the original sources, and draft
and revise the manuscript.

\end{document}